\documentclass[11pt,a4paper]{article}

\usepackage[margin=20mm,headheight=14pt]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm,mathtools,mathrsfs,enumitem,booktabs,array,longtable,xcolor}
\usepackage[unicode,colorlinks=true,linkcolor=blue!45!black,citecolor=blue!45!black,urlcolor=blue!45!black]{hyperref}
\usepackage{fancyhdr}
\usepackage{microtype}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}

\newcommand{\Z}{\mathbb Z}\newcommand{\Q}{\mathbb Q}\newcommand{\R}{\mathbb R}\newcommand{\C}{\mathbb C}
\newcommand{\A}{\mathbb A}\newcommand{\Sph}{\mathbb S}\newcommand{\F}{\mathbb F}
\newcommand{\cS}{\mathcal S}\newcommand{\cD}{\mathcal D}\newcommand{\cL}{\mathcal L}
\DeclareMathOperator{\Perf}{Perf}\DeclareMathOperator{\Mod}{Mod}
\DeclareMathOperator{\Tr}{Tr}\DeclareMathOperator{\cofib}{cofib}
\DeclareMathOperator{\Map}{Map}\DeclareMathOperator{\ord}{ord}
\DeclareMathOperator{\Tot}{Tot}
\DeclareMathOperator{\Spec}{Spec}\DeclareMathOperator{\Res}{Res}
\DeclareMathOperator{\Sp}{Sp}
\DeclareMathOperator{\Hom}{Hom}
\DeclareMathOperator{\supp}{supp}\DeclareMathOperator{\Nm}{N}\DeclareMathOperator{\coker}{coker}
\DeclareMathOperator{\Sym}{Sym}\DeclareMathOperator{\Ann}{Ann}

\newcommand{\eps}{\varepsilon}
\DeclareMathOperator{\covol}{covol}\DeclareMathOperator{\rank}{rank}
\DeclareMathOperator{\vol}{vol}\DeclareMathOperator{\Disc}{Disc}

\setlist{itemsep=2pt,topsep=4pt}
\newcommand{\doiurl}[1]{\href{https://doi.org/#1}{doi:\nolinkurl{#1}}}
\hypersetup{pdftitle={Arithmetic Winding Curves with Motivic Coefficients},pdfauthor={SeungJu Lee},bookmarksnumbered=true}
\allowdisplaybreaks[2]
\title{Arithmetic Winding Curves with Motivic Coefficients}
\author{SeungJu Lee}
\date{}
\begin{document}
\ifdefined\pdfmapfile\pdfmapfile{+rsfs.map}\fi
\maketitle
\begin{abstract}
At a finite place with residue field of size $q$, the return times
on an arithmetic winding curve are the nonzero integer multiples
of $\log q$. We express the finite terms of the explicit formula
for an $L$-function over a number field as a sum over these returns.
The weights are determined by traces of powers of Frobenius.
For tensor products we compute the additional terms arising from
inertia and monodromy.

For the scalar and cuspidal Poisson summation relations considered
here, the quotient of the test functions embeds in first sheaf
cohomology. The cup product of two classes in this image vanishes.
We form a cover of the square of the curve by identifying the
fibres of a cyclic cover over the two points. On this space the
exterior product embeds the algebraic tensor product of two
Poisson quotients in second cohomology. Its pullback to the
diagonal is zero.

On a fixed character component, under the stated analytic hypotheses,
the quotient records the first $m$ Taylor coefficients of a Mellin
transform at each zero of order $m$ of the completed $L$-function. We use the trace of multiplication on these quotients to
define a degree on the image of the exterior product. We compute
the degree by the explicit formula. For the Riemann zeta function
we multiply the terms at $\pm n\log p$ by bounded weights
$\lambda_n$ and $\overline{\lambda_n}$, respectively, keeping
the other terms fixed. The resulting pairing depends only on the
quotient classes if and only if every $\lambda_n$ equals one. Under analytic and local bounds, the exponential growth
rates of singular values of matrices formed from prime coefficients
measure the distances of zeros from the critical line.
\end{abstract}

\begingroup
\small
\makeatletter
\renewcommand*\l@section{\@dottedtocline{1}{0em}{2.2em}}
\makeatother
\tableofcontents
\endgroup
\clearpage

\section{Introduction}\label{intro}
Let $K$ be a number field and let $v$ be a finite place above $p$.
Write $q_v=p^{d_v}$ for the size of its residue field and
$\ell_v=\log q_v$. A return at $v$ on the arithmetic winding
curve $Y_K$ takes time $\ell_v$. For the Dedekind zeta function
the weight of the $k$th return, $k\ne0$, is
$\ell_v q_v^{-|k|/2}$. In \emph{Arithmetic Winding Curves in $\F_1$ Geometry}
\cite[Prop.~22.4, (77)--(79)]{AWC2026} this weight is $d_v$
times the contact between two cyclotomic levels whose indices
differ by $d_v k$.
For an elliptic curve $E$ with good reduction at $v$, the
first positive return has the additional factor
\[
             \frac{q_v+1-\#E(\F_{q_v})}{\sqrt{q_v}} .
\]
The period depends only on the place, while the weight also
depends on the curve.

This distinction raises two questions. What data on each orbit
give the correct weights under tensor products and extensions
of the ground field? How can these weights be read from a
product of cohomology classes when the relevant cup product
on $Y_K$ vanishes? We address the first question using local
realizations and the second on a finite cover of $Y_K\times Y_K$.

\subsection{Local realizations and returns}
A motivic coefficient in this paper consists of realization data
at the places of $K$. A pure motive with chosen realizations
provides the principal example. The local calculations apply
also to linear data. Where a construction requires an integral
lattice, an algebraic projector or an automorphic realization,
we specify it as part of the input.

At a finite place let $(V_v,r_v,\mathsf N)$ be the
Weil--Deligne representation, $I_v$ the inertia group and
$\Phi_v$ a geometric Frobenius lift. In weight $w$ use
\[
 D_v=(\ker\mathsf N)^{I_v},\qquad
 A_v=q_v^{-w/2}r_v(\Phi_v)|_{D_v},\qquad
 a_v(k)=\Tr(A_v^k)\quad(k\ge1).
\]
The local factor in the variable $s$ is
$\det(1-q_v^{-s}A_v)^{-1}$. The corresponding arithmetic
variable is $s+w/2$. Proposition~\ref{geom:decorated} gives
the weight $\ell_v q_v^{-k/2}a_v(k)$ for $k>0$ and its
complex conjugate for the opposite direction.

The inclusion $D_v(V)\otimes D_v(W)\to D_v(V\otimes W)$ can
be strict even when the inertia group acts trivially. For example,
the tensor square of a single monodromy block of length two has a
two-dimensional monodromy kernel. The tensor square of its kernel
has dimension one. Theorem~\ref{fin:blocktensor} computes the
additional summands for general blocks. In a tempered tensor
square with the dual, Theorem~\ref{fin:rspositive} expresses their
power traces by a variance over inertia and a sum of squares
from monodromy. Section~\ref{fin:elliptic} works this out for
the symmetric powers of a non-CM elliptic curve at a prime of
multiplicative reduction.

\subsection{The quotient and its trace}
The scalar spectral realization for Hecke $L$-functions is given in
\cite[Thms.~5.8 and 5.11]{Meyer}. For higher rank coefficients admitting
a unitary cuspidal automorphic realization, we use the Poisson
summation theorem on the ideles in \cite[Thm.~4.7]{ArchJL2023}. Fix a character $\chi$ of the
compact group of norm-one idele classes. On this component the
remaining variable is $x=\log|c|$ for an idele class $c$.
The test space $\mathcal S_\infty$ consists of smooth functions
of $x$ decreasing, with every derivative, faster than every
exponential in both directions. Write
\[
 F_f(z)=\int_\R f(x)e^{zx}\,dx,\qquad z=s-1/2 .
\]
The quotient $Q_{\pi,\chi}^{\exp}$ is obtained by dividing out
the closed subspace generated by the projected Poisson relations
of the representation $\pi$.

Let $\Lambda(s)$ denote the corresponding completed function.
For a zero $\rho$ of order $m_\rho$ the relevant data of $f$
are the residue class of $F_f(\rho-1/2+\eps)$ modulo
$\eps^{m_\rho}$. We call this class the jet at the zero.
Theorem~\ref{thm:aut-zero-jets} treats every finite collection of
such classes. For an infinite collection there is a constraint
from nearby zeros. For example, if two simple zeros are very close,
the difference of their values is controlled by a derivative.
In Theorem~\ref{syn:trace} zeros in a bounded height interval are
therefore considered together. The norm of the data in that
interval is the infimum of the uniform norms of holomorphic
functions realizing them on a surrounding rectangle. The quotient
consists exactly of sequences decreasing faster than any power of
height in these norms.

The following trace identity links the representations to the
geometry. Let $u,g$ be smooth compactly supported tests,
$\widetilde g(x)=\overline{g(-x)}$, and $h=u*\widetilde g$.
Let $\mathcal C_v(h)$ at a finite place denote the right side of
\eqref{geom:prime}, and let $P_\Lambda(h)$ be the sum of
$F_h(\beta-1/2)$ over the poles $\beta$ counted with their orders.
Use $\mathfrak c$ for the conductor parameter in
\eqref{glob:completion}.

\begin{theorem}\label{intro:trace}
On a component of Proposition~\ref{glob:orders} satisfying
\eqref{glob:completion} with $D\ge1$, convolution by $h$ on
$Q_{\pi,\chi}^{\exp}$ is nuclear. For gamma factors of the Hodge
type in Section~\ref{arch:hod}, its trace satisfies
\begin{equation}\label{intro:equality}
 P_\Lambda(h)-\Tr_{Q_{\pi,\chi}^{\exp}}\rho(h)
  =\sum_{v\nmid\infty}\mathcal C_v(h)
    +\sum_{v\mid\infty} I_{\infty,M_v}(u,g)
    -(\log\mathfrak c)h(0).
\end{equation}
Here $M_v$ denotes the local Hodge realization. The second sum
uses the regularized Green pairings of
Theorem~\ref{thm:arch-green-complete}. For general shifts use
$-\sum_\nu\mathcal A_{\mu_\nu}(h)$ from \eqref{glob:arch}
in place of the second sum.
\end{theorem}
\begin{proof}
Proposition~\ref{glob:orders} and Corollary~\ref{syn:matching}
identify the projected relations by their common orders of
vanishing. Theorem~\ref{syn:trace} gives the trace as the zero sum
with full multiplicities. Apply Theorem~\ref{glob:explicit-theorem}
and Proposition~\ref{geom:decorated}. The identification at
infinity follows from \eqref{glob:green} and
\eqref{eq:arch-green-finitepart}.
\end{proof}

Theorem~\ref{thm:aut-sheaf} embeds the full uncentered Poisson
quotient $Q=Q_{\pi,u}$ in ordinary first sheaf cohomology.
Multiplying the action of $a$ by $|a|^{-1/2}$ gives the centered
action used on each character component. Proposition~\ref{glob:pointed}
gives a retraction onto the invariant component under an
invertibility condition. The exterior product below requires only
the injection.

\subsection{The square of the winding curve}
Write $C_L=\Z/L\Z$. On a finite chart the valuation changes
by one unit when a uniformizer acts. The winding cover
$P_L=W_{K,L}$ records this change as $d_v$ steps in $C_L$.
Over two points of $Y_K$ choose a $C_L$-equivariant identification
of the two fibres of $P_L$. All such choices form the space
\[
 \mathcal X_L=(P_L\times P_L)/\Delta C_L
          \simeq Y_K\times_{BC_L}Y_K .
\]
Here $BC_L$ classifies $C_L$-torsors
as in Proposition~\ref{geom:relativeframes}. At $L=1$ this is
the ordinary square. For every $L$ there are two projections
$p_i:\mathcal X_L\to Y_K$ and a diagonal $\delta_L$ using
the identity of each fibre.

Write $\iota:Q\to H^1(Y_K,\mathscr F)$ for the map above.
The cup product of two image classes vanishes by
Corollary~\ref{glob:cup}. On the square we can use different
projections for the two factors. Theorem~\ref{out:split}
gives an injection
\[
 \begin{aligned}
 Q\otimes_\C\bar Q &\longrightarrow
 H^2(\mathcal X_L,p_1^{-1}\mathscr F\otimes
                       p_2^{-1}\overline{\mathscr F}),\\
 x\otimes\bar y &\longmapsto
 p_1^*\iota(x)\smile p_2^*\overline{\iota(y)} .
 \end{aligned}
\]
The product of two nonzero classes here is nonzero, although
its restriction along $\delta_L$ vanishes. We prove injectivity
by restricting to a product of compact spaces built from one
finite chart and one infinite chart. Normalized transfer relates
the maps at different levels.

The degree uses the coefficients of this product. On a fixed
character component choose Mellin representatives
$F_u$ and $F_g$. Reflect the second transform by
$F_g^\sharp(z)=\overline{F_g(-\bar z)}$ and multiply.
Theorem~\ref{res:trace} computes the trace of multiplication by
the class of $F_uF_g^\sharp$ using residues on the coefficient
diagonal. We define the degree to be the negative of this trace
on the image of the exterior product. Theorem~\ref{sq:degree}
expresses it in terms of the finite returns, the gamma factors,
the conductor and the poles.

A return at $v$ at time $k\ell_v$ selects one relative frame
label $kd_v\bmod L$ by Proposition~\ref{out:hit}. Summing over
all labels counts this return once. Theorem~\ref{sq:weights}
explains the constraint imposed on a different choice of
weights by requiring the value to depend only on the quotient
classes. In particular the unit coefficient over $\Q$ already
forces the common weights for the full pairing to be one.

\subsection{The location of the zeros}
On compactly supported tests whose transforms vanish at the centered
poles, the negative index of the form defined by the sum over zeros
equals the number of two-point orbits of distinct zeros under
$\rho\mapsto1-\bar\rho$ (Theorem~\ref{det:indices}).
At a multiple zero the higher Taylor coefficients lie in the
radical of this form. They are detected by the residue pairing
in Section~\ref{res:section}.

Theorems~\ref{det:rates} and~\ref{det:sing} give quantitative
tests for the real parts of zeros. The first uses multipliers
determined by the gamma factors. The second uses finite matrices
formed from first power traces at good places of residue degree
one. Under the hypotheses of Section~\ref{det:prime}, their
largest singular value $s_1(T)$ satisfies
\[
 \lim_{T\to\infty} T^{-1}\log(1+s_1(T))
        =\sup_{\Lambda(\rho)=0}|\Re\rho-1/2|,
\]
with value zero if there are no zeros. Thus the critical-line
assertion for this component is equivalent to subexponential
growth of $s_1(T)$.

\section{The winding space and its coefficient systems}\label{geom:atlas}

A finite place \(v\) over \(p\) has residue field \(k_v\) of
cardinality \(q_v=p^{d_v}\), where \(d_v=[k_v:\F_p]\).
One return at \(v\) has length \(\log q_v=d_v\log p\). A cover
counting local turns and a cover counting steps of length \(\log p\)
have integer monodromies \(1\) and \(d_v\), respectively.
Their relation determines
the spacing of the indices in the contact formula of
Proposition~\ref{geom:decorated}.

\subsection{Charts, frames and lattice tests}

Let \(K\) be a number field with adele ring \(\A_K\) and idele class
group \(C_K=\A_K^\times/K^\times\). Write \(C_K^1\) for the kernel of
the idele norm. We take \(|\varpi_v|_v=q_v^{-1}\) at finite places,
the ordinary absolute value at real places and its square at complex
places. Denote by \(j_v:K_v^\times\to C_K\) the single-place map.
Put
\[
 N_v=(C_K\times K_v)/K_v^\times,\qquad
 (c,z)h=(cj_v(h),h^{-1}z).
\]
Glue the open sets \(z\ne0\) in all the \(N_v\) by the maps
\([c,z]\mapsto cj_v(z)\). Write \(Y_K\) for the resulting space,
\(C_K\) for the common open set and \(Z_v=C_K/j_v(K_v^\times)\)
for the orbit with \(z=0\). The action of \(C_K\) is multiplication
in the first coordinate. We use sheaves on the ordinary open-set site
of \(Y_K\). In particular, any two distinct charts meet in \(C_K\).
The charts are locally compact Hausdorff and the orbits \(Z_v\) are
compact \cite[Definition~5.1 and Proposition~5.2]{AWC2026}. The
map to \(\A_K/K^\times\) multiplies the \(v\)-component of a
representative of \(c\) by \(z\), leaving the other components fixed.
The open cover just described specifies the topology used here.

At a finite place write \(U_v=\mathcal O_v^\times\). The torsor \(Q_v\)
on \(Y_K\) is \((C_K\times K_v)/U_v\) on \(N_v\), with deck action
\[
 [c,z]+n=[cj_v(\varpi_v^n),\varpi_v^{-n}z].
\]
On the other charts it is the trivial \(\Z\)-torsor. The gluing frame
on the punctured chart is
\begin{equation}\label{geom:frame}
 [c,z]\longmapsto \big(cj_v(z),-\ord_v z\big).
\end{equation}
The second coordinate increases by \(n\) under this action. Local
triviality follows by restricting \(\log |c|\) on the cover to
intervals shorter than \(\ell_v=\log q_v\), since the translates of
each such interval are disjoint. This is the cover of
\cite[Definition~5.3 and Theorem~5.4]{AWC2026}. We use
\((q+n,x)\sim(q,n\cdot x)\) for the associated object, with
\(n\cdot x\) denoting the given action of \(n\). The action of \(C_K\) lifts by
multiplication in the first coordinate and acts trivially on the
integer in \eqref{geom:frame}.

One can start with a cyclic irreducible marked return in the sense of
\cite[Definition~4.1 and Propositions~4.2--4.3]{AWC2026}.
Here a based self-map of a connected finite graph induces an
endomorphism \(U\) of its first integral homology, with irreducible
characteristic polynomial over \(\Q\) and a marked element \(e\)
giving the basis \(e,Ue,\ldots,U^{n-1}e\).
The map \(g(U)e\mapsto g(U)\) identifies the homology lattice
with \(\Z[U]\subset K=\Q[U]\). If \(D\) is the absolute
discriminant of this order, then
\[
 D\Z[U]\subset D\mathcal O_K\subset\Z[U].
\]
Indeed the trace dual of the order contains \(\mathcal O_K\) and
multiplication by \(D\) clears the inverse trace matrix. Every
multiplier of an intermediate lattice is integral by its action
on a free abelian group. The lattice \(D\mathcal O_K\) therefore
realizes the maximal multiplier ring. The intermediate \(U\)-stable
lattices give finite abelian graph covers by inverse image under
abelianization. The further quotients \(D\mathcal O_K/kD\mathcal O_K\)
give the congruence system, with ring structure transported by
multiplication by \(D\) from \(\mathcal O_K/k\mathcal O_K\).

The passage to fields respects polynomial maps of marked returns
\cite[Definition~4.4 and Proposition~4.5]{AWC2026}. Indeed, if an
integral injection \(J\) takes \(e\) to \(e'\) and satisfies
\(JU=r(U')J\) for \(r\in\Z[x]\), then the characteristic polynomial
of \(U\), evaluated at \(r(U')\), annihilates \(e'\). Since \(e'\)
corresponds to the unit of the second field, substitution defines a
unital field embedding \(K\hookrightarrow K'\). It preserves
integrality and induces maps on all congruence completions. The
norms below go from the larger field to the smaller one.

Here is the lattice convention with coefficients. For a
finite-dimensional \(K\)-space \(V\) and a full \(\Z\)-lattice
\(\Lambda\subset V\), put
\[
 \widehat\Lambda=\Lambda\otimes_\Z\widehat\Z,\qquad
 \Lambda^{\rm tr}=\{\xi\in V^*:\Tr_{K/\Q}\xi(\Lambda)\subset\Z\},
 \qquad V^*=\Hom_K(V,K).
\]
With the trace character induced from the standard character of
\(\A_\Q/\Q\) and dual Haar measures on the finite adelic spaces of \(V\) and \(V^*\),
\begin{equation}\label{geom:fourier}
 \mathcal F_f(1_{\widehat\Lambda})=
     \vol(\widehat\Lambda)\,1_{\widehat{\Lambda^{\rm tr}}}.
\end{equation}
Indeed a basis of \(\Lambda\) and its rational trace-dual basis
identify the annihilator condition at a rational prime \(p\) with
integrality of the dual coordinates over \(\Z_p\). Integration of
the character over a compact group gives \eqref{geom:fourier}.
For \(\Lambda'\subset\Lambda\) of finite index, the volume of
\(\widehat{\Lambda'}\) is \(\vol(\widehat\Lambda)/[\Lambda:\Lambda']\).
This extends the scalar test of
\cite[Definition~4.6 and Proposition~4.7]{AWC2026}. For an
\(\mathcal O_K\)-lattice the trace dual is
\(\Hom_{\mathcal O_K}(\Lambda,\mathfrak d_K^{-1})\), where
\(\mathfrak d_K^{-1}\) is the inverse different. Indeed one may
test the trace on \(a\lambda\) for every \(a\in\mathcal O_K\).

\subsection{Periods under norms}\label{geom:periods}

Write \(C_L=\Z/L\Z\), \(Q_{v,L}=Q_v/L\Z\).
An integer \(a\) acts on a \(\Z\)-torsor \(Q\) by extension of
structure group, denoted by \(aQ\). Sums of torsors use addition
on their structure groups. Define \(W_K\) on the finite chart
\(N_v\) by \(d_vQ_v|_{N_v}\), on infinite charts by the trivial
torsor, and on overlaps by the indicated frames on \(C_K\).
This definition uses one transition at a time. Set
\(W_{K,L}=W_K/L\Z\).

\begin{proposition}\label{geom:degree}
For a finite extension \(E/K\) the map \(N:Y_E\to Y_K\) given on
the chart at \(w\mid v\) by \([c,z]\mapsto[N_{E/K}c,N_{E_w/K_v}z]\)
satisfies, for each finite \(v\) and residue degrees \(f(w/v)\),
\[
 N^*Q_{K,v}\simeq\sum_{w\mid v}f(w/v)Q_{E,w},
 \qquad N^*W_K\simeq W_E .
\]
These identifications are compatible with towers and with every
finite period. Among chartwise integer multiples with the specified
punctured frames, norm compatibility and multiplicity one at each
rational prime force the multiplicities \(d_v\).

On the boundary circle \(B_v=C_K^1\backslash Z_v\) orient the
generator by deck label \(+1\) on \(Q_v\). The induced cover from
\(W_{K,L}\) has \(\gcd(L,d_v)\) components of degree
\(L/\gcd(L,d_v)\), each of logarithmic length
\(\ell_v L/\gcd(L,d_v)\).
\end{proposition}

\begin{proof}
The norm respects the chart relation because \(N j_w=j_vN_{E_w/K_v}\).
On the common open set every chart map is the idele-class norm.
For integral \(z\ne0\), the cokernel of multiplication by \(z\)
on \(\mathcal O_w\) has \(\mathcal O_v\)-length \(f(w/v)\ord_w z\).
The determinant computes \(\ord_v N z\), and taking quotients gives
\(\ord_v N z=f(w/v)\ord_w z\) for all \(z\ne0\).

On the covers the same formula \([c,z]\mapsto[Nc,Nz]\) is defined
even at \(z=0\), since norms send units to units. It intertwines
deck shift \(n\) with shift \(f(w/v)n\), so it induces an isomorphism
from the extended torsor to the pullback over \(N_w\). The other
summands on that chart have their trivial frames. On punctures
the integer labels agree by the valuation formula, proving the first
identity as in \cite[Theorem~5.7]{AWC2026}. The formula
\(d_v f(w/v)=d_w\) gives the second. All identifications use the
same norm maps, so composition and reduction preserve them.

In the norm quotient the boundary cover from \(Q_v\) is
\(\R_{>0}\to\R_{>0}/q_v^\Z\) with deck action
\(r\cdot n=rq_v^{-n}\) \cite[Proposition~5.6]{AWC2026}.
The norm to \(\Q\) induces the degree-\(d_v\) map
\[
 B_v=\R/\ell_v\Z\longrightarrow B_p=\R/(\log p)\Z,\qquad
 [x]\longmapsto[x],\qquad x=-\log r .
\]
Indeed the normalized idele norm is preserved and
\(\ell_v=d_v\log p\). Thus a generator above maps to \(d_v\)
turns below. A frame-preserving identification commutes with the
norm-one action, since it does so on the dense puncture and the
deck labels are discrete. A chart multiplicity \(a\) has integer
monodromy \(a\) on this circle, so multiplicity one below forces
\(a=d_v\). Reduction gives the permutation \(j\mapsto j+d_v\)
on \(C_L\), whose orbits give the stated components.
\end{proof}

The fibre of \(B_v\to B_p\) is a single orbit of length \(L=d_v\)
under one rational prime step. Pulling the level-\(d_v\) cover
of \(B_p\) back to \(B_v\) gives \(d_v\) components of degree one.
At level \(d_v r\) a chosen component gives the degree-\(r\) local
boundary cover. The torsor \(Q_{v,L}\) itself always gives a connected cover of
\(B_v\) of length \(L\ell_v\). For \(q_v=8\) the original orbit
has three prime steps, the level-six cover from \(W_K\) has three
components of length \(6\log 2\), and \(k_v^\times\) has order seven.
The last number belongs to the unit action.

\subsection{The space of relative frames}\label{geom:relsec}

A frame is a choice of a point in a torsor fibre. To compare two
winding covers we retain the relative position of frames, up to
simultaneous translation. For principal right
\(C_L\)-covers \(P_i\to X_i\) write
\[
 \mathcal R_L(P_1,P_2)=(P_1\times P_2)/\Delta C_L,
 \qquad (e_1,e_2)+a=(e_1+a,e_2+a).
\]
The projection to \(X_1\times X_2\) is a principal \(C_L\)-cover
under translation in the second entry. A point over \((x_1,x_2)\)
will be called a relative frame.

\begin{proposition}\label{geom:relativeframes}
For a space \(T\) and maps \(f_i:T\to X_i\), lifts of
\((f_1,f_2)\) to \(\mathcal R_L(P_1,P_2)\) are naturally in
bijection with equivariant isomorphisms \(f_1^*P_1\to f_2^*P_2\)
over \(T\). Equivalently this cover represents the fibre product
over the classifying stack \(B C_L\) for the two classifying
maps of the torsors.

Write \(R_L=\Sph[C_L]\) for the sphere group algebra. On
\(X_1\times X_2\), writing the same letters for pulled-back
torsors, the free permutation spectra satisfy
\begin{equation}\label{geom:relative}
 \Sph[\mathcal R_L(P_1,P_2)]\simeq
 \underline{\operatorname{Hom}}_{R_L}
            (\Sph[P_1],\Sph[P_2]).
\end{equation}
The right side denotes the internal mapping spectrum of module
sheaves over the constant ring spectrum. Since \(\Sph[P_1]\) is
locally free of rank one, this spectrum is also
\(\Sph[P_1]^\vee_{R_L}\otimes_{R_L}\Sph[P_2]\).
The equivalence carries composition of relative frames to
composition of maps.
\end{proposition}
\begin{proof}
The pair \((e_1,e_2)\) represents the map \(e_1+j\mapsto e_2+j\).
Simultaneous translation preserves this map and any two pairs
representing it differ by such a translation. Given an isomorphism
on \(T\), choose a local section of the first torsor and pair it
with its image. The resulting classes agree on overlaps. Conversely
the displayed rule applied to local representatives of a lift
defines an isomorphism, and both operations commute with pullback.
This is also the defining description of the fibre product over
the stack of principal \(C_L\)-covers on spaces with open covers.
With the two maps to the spaces fixed, the isomorphism is the only
extra datum and has no further automorphisms.

Applying the free permutation spectrum functor to each isomorphism
gives the map in \eqref{geom:relative}. In local frames both modules
on the right are free of rank one. The \(L\) isomorphisms act by
multiplication by the \(L\) group elements, the summand inclusions
of the underlying wedge of spheres in \(R_L\). Thus the map is
locally an equivalence and hence is an equivalence of sheaves.

On \(X_1\times X_2\times X_3\) let \(\mathcal R_{ij}\) be the
pullback of the corresponding cover. Over this base the map
\[
 \mathcal R_{12}\times_{X_1\times X_2\times X_3}\mathcal R_{23}
       \longrightarrow \mathcal R_{13},
 \qquad ([e_1,e_2],[e_2,e_3])\longmapsto[e_1,e_3]
\]
is defined by choosing the same middle frame. Such a choice is
always possible and unique up to translating the three frames
together. In local coordinates the map adds the two displacements.
It is associative and its linearization composes the corresponding
multiplication maps on the free modules. This proves compatibility.
\end{proof}

For the winding covers \(P_i=W_{K_i,L}\), reduction from \(hL\)
to \(L\) is a cover of degree \(h\) on relative frames, since
locally it reduces the displacement modulo \(L\). It respects
composition. In the case \(K_1=K_2=K\) write
\begin{equation}\label{geom:selfproduct}
 \begin{gathered}
 P_L=W_{K,L},\qquad \mathcal X_L=\mathcal R_L(P_L,P_L),\qquad
 r_L=(p_1,p_2):\mathcal X_L\to Y_K\times Y_K,\\
 \delta_L:Y_K\longrightarrow\mathcal X_L,\qquad
 x\longmapsto[e,e]\quad(e\in (P_L)_x).
 \end{gathered}
\end{equation}
The map \(\delta_L\) represents the identity isomorphism over the
diagonal. We write \(r_{hL,L}:\mathcal X_{hL}\to\mathcal X_L\)
for reduction. The two lifted idele class actions commute with
simultaneous deck translations. They therefore define an action of
\(C_K\times C_K\) on \(\mathcal X_L\), with \(\delta_L\) equivariant
for the diagonal subgroup. At \(L=1\) one has the ordinary product.
For every \(L\), the frames over \(C_K\) give the trivialization
\(r_L^{-1}(C_K^2)\simeq C_K^2\times C_L\).

Over \(Y_K^2\) the inverse limit of the \(\mathcal X_L\) under
reduction is a locally trivial \(\widehat\Z\)-torsor. Indeed,
local frames of the two copies of the integer torsor \(W_K\)
give compatible frames at every finite level, and the limit
of the displacement groups is \(\widehat\Z\). The levels \(n!\)
are cofinal for divisibility.

\begin{corollary}\label{geom:frameboundary}
Let \(v,w\) be finite places of \(K_1,K_2\), respectively.
On the product of boundary circles \(B_v\times B_w\), the cover
of relative frames induced by the two norm quotients has monodromy
\[
 (a,b):j\longmapsto j+d_w b-d_v a
       \quad\text{in } C_L .
\]
It has \(g=\gcd(L,d_v,d_w)\) connected components, each of degree
\(L/g\). A component has period lattice
\[
 \{(a\ell_v,b\ell_w):a,b\in\Z,\quad d_w b-d_v a\equiv0\pmod L\}
 \subset\R^2.
\]
\end{corollary}
\begin{proof}
Quotienting both boundary covers by the two norm-one groups commutes
with the simultaneous translation quotient. In chosen frames the
coordinate is the second label minus the first. Apply
Proposition~\ref{geom:degree} to each factor. The image of
\(\Z^2\) in \(C_L\) is the subgroup generated by \(g\). Its orbits
index the components. The kernel of the monodromy homomorphism
specifies the periods of the universal covering plane over each
component.
\end{proof}

A different count arises if two cyclic orbits of lengths \(m,n\)
come with translation-equivariant maps to a common orbit of length
\(L\). Their ordinary fibre product has \(mn/L\) elements. Simultaneous
translation has orbit length \(\operatorname{lcm}(m,n)\), giving
\(\gcd(m,n)/L\) orbits as in \cite[Definition~3.5]{AWC2026}.

\subsection{The transfer, the normal coordinate and the residue action}

Set \(R=\Sph[\Z]\) with generator \(t\). Write
\(F_k=\Z\times\{1,\dots,k\}\) with translation in the first
coordinate. A graph cospan
\(F_a\to\widetilde Y\leftarrow F_b\) has a free \(\Z\)-graph with
finite quotient in the middle and equivariant boundary maps.
Composition sews graphs by homotopy pushout over their common
boundary. Write \(P(\widetilde Y)=\Sigma^\infty_+\widetilde Y\)
with its translation action. The finitely many cell orbits give a
perfect \(R\)-module. Sewing along \(F_k\) gives
\[
 P(\widetilde Y\cup^h_{F_k}\widetilde Z)\simeq
 \cofib\!\left(R^{\oplus k}\xrightarrow{(i_*,-j_*)}
                P(\widetilde Y)\oplus P(\widetilde Z)\right),
\]
since suspension spectra preserve homotopy pushouts. For two
vertex orbits joined by edges of displacements \(0\) and \(L>0\),
contract the zero-displacement edges. The remaining attaching
map is \(t^L-1\), and every component of the graph is contractible.
Its components form \(C_L\), giving
\(\cofib(t^L-1:R\to R)\simeq R_L\)
\cite[Definitions~3.1, 3.3 and Proposition~3.4]{AWC2026}.

The notation \(\F_{1^L}\) in \cite[Definition~3.7]{AWC2026}
specifies the orbit, its group algebra and module category, and
the primitive object at this level. We retain the maps throughout
the system indexed by divisibility.

For \(L\mid hL\) the quotient \(\pi\) and additive transfer
\(\pi^!\) on permutation modules have the formulas
\[
 \pi e_i=e_{i\bmod L},\qquad
 \pi^! e_j=\sum_{i\equiv j\bmod L}e_i .
\]
On spectra the transfer is the dual of the quotient under finite-set
duality. The equality \(\pi\pi^!=h\) holds on the underlying spectra
and on the equivariant ordinary linearizations
\cite[Definition~3.5]{AWC2026}. For instance, over
\(A=\Z[t,t^{-1}]\) use the complexes
\(D_L=[A\xrightarrow{t^L-1}A]\) in degrees \(-1,0\).
With \(N=\sum_{i=0}^{h-1}t^{iL}\) the quotient and transfer are
the chain maps \((N,1):D_{hL}\to D_L\) and
\((1,N):D_L\to D_{hL}\). The composite on \(D_L\) has homotopy
\((N-h)/(t^L-1)\) to \(h\) times the identity
\cite[Lemma~3.8]{AWC2026}.

The preceding orbit and transfer calculations have a finite
field interpretation. Fix a prime power $q$. Let
$\widehat\Z$ act on $\overline{\F}_q$ by arithmetic Frobenius
and on $O_L=\Z/L\Z$ by translation. For a finite continuous
$\widehat\Z$-set $U$ put
\[
 A_q(U)=\operatorname{Map}_{\widehat\Z}(U,\overline{\F}_q)
\]
with pointwise ring operations. This is the finite \'etale
algebra corresponding to $U$ by Galois descent
\cite[Tag 03QR]{Stacks}. Evaluation at $0$ identifies $A_q(O_L)$
with $\F_{q^L}$ since the value $b$ there satisfies $b^{q^L}=b$
and determines the other values $b^{q^i}$ at $i$. Thus $O_L$
indexes embeddings. In particular $q=p$ and $L=d_v$ give a
field isomorphic to $k_v$.

For $O_{hL}\to O_L$ use reduction as the map of marked orbits.
Pullback of functions gives the field inclusion. Summing and
multiplying over a fibre give the trace and norm, respectively,
since at $0$ their values on $b\in\F_{q^{hL}}$ are
\[
 \sum_{j=0}^{h-1}b^{q^{jL}},\qquad
 \prod_{j=0}^{h-1}b^{q^{jL}} .
\]
On coordinate vectors the sum has matrix $\pi$ and pullback
has matrix $\pi^!$. For $L\mid m,n$, the orbit count above gives
\[
 \F_{q^m}\otimes_{\F_{q^L}}\F_{q^n}
      \simeq\prod_{i=1}^{\gcd(m,n)/L}\F_{q^{\operatorname{lcm}(m,n)}}.
\]
Indeed a geometric point on the left is a pair of embeddings
agreeing on $\F_{q^L}$. The orbit decomposition determines the
factors, with an identification of each factor obtained by
choosing an orbit representative.

The primitive object \(U_{\ell^a}\)
at a prime power is the cofiber of transfer from \(\ell^{a-1}\).
Use \(U_1=\Sph\) and external products at coprime periods. The
marked action gives
\[
 U_m\simeq\cofib(\Phi_m(t):R\to R),\qquad
 T_{m,n}=U_m\otimes_R U_n
\]
by \cite[Definition~3.6, Proposition~3.9 and Definition~3.10]{AWC2026}.
Here \(\Phi_m\) is the cyclotomic polynomial. In particular applying
an exact functor \(E\mapsto E\otimes_R X\) transports the sewing and
primitive cofibers to any stable \(R\)-linear category with these
tensors. For a \(C_L\)-torsor \(P_i\) the corresponding primitive
object is \(\Sph[P_i]\otimes_{R_L}U_L\), with \(U_L\) viewed as a
constant module sheaf. Indeed, in a local frame the transfer
cofibers defining the object are the ones above. A relative frame
transports these objects by \eqref{geom:relative}, since translations
commute with reduction and the corresponding fibre sums.

To describe the normal coordinate, take the balls \(b_j=1_{\varpi_v^j
\mathcal O_v}\) and the shells \(b_j-b_{j+1}\). Translation raises
the index by one. In the sphere-valued version the two bases give
the puncture sequence \(R\xrightarrow{1-t}R\to\Sph_{\rm aug}\),
where \(t\) acts trivially on the last term
\cite[Theorem~6.2]{AWC2026}. In the ball basis the product of
characteristic functions is \(b_i b_j=b_{\max(i,j)}\).
The group algebra describes the translation action on this basis.
Write \(\Delta\) for the constant sheaf functor and
\(\cL_v=\Sph[Q_v]\) for the locally free right \(\Delta R\)-module
of rank one.
For a left \(\Delta R\)-module sheaf \(E\) the sequence on \(Y_K\) is
\begin{equation}\label{geom:normal}
 \cL_v\otimes_{\Delta R}E
 \xrightarrow{1-t}\cL_v\otimes_{\Delta R}E
 \longrightarrow \Delta\Sph_{\rm aug}\otimes_{\Delta R}E .
\end{equation}
In each frame this is the shell inclusion in the ball module,
tensored with \(E\). The change of frame acts by \(t^n\) in both
bases and trivially on the quotient. The crossed-product description
and its two lifts give this same comparison
\cite[Theorems~6.8 and~6.10]{AWC2026}. Tensor products in
\eqref{geom:normal} are derived. For instance on an ordinary
module in degree zero with invertible action \(F\), the cofiber
of \(1-F\) has the kernel in cohomological degree \(-1\) as well
as the cokernel in degree zero.

The units have their own covers. For an open subgroup
\(H\subset U_v\), replace \(U_v\) by \(H\) in the chart for
\(Q_v\), and the second coordinate of \eqref{geom:frame} by
\([z]^{-1}\in K_v^\times/H\). Glue to the trivial
\(K_v^\times/H\)-torsor on the other charts, obtaining \(Q_{v,H}\).
The valuation map gives \(Q_{v,H}\to Q_v\), a finite
\(U_v/H\)-torsor. A generator of \(k_v^\times\) and a surjection
\((1+\mathfrak m_v)/(1+\mathfrak m_v^2)\to C_p\) mark the cyclic
refinement \(C_{mp}\to C_m\), \(m=q_v-1\)
\cite[Definitions~7.1, 7.3 and Propositions~7.2, 7.4]{AWC2026}.
Indeed, quotient the principal units by the kernel of the chosen
surjection, viewed in \(1+\mathfrak m_v\) by inverse image. The
Teichm\"uller lifts split the reduction of units, so the resulting
quotient of \(U_v\) is \(k_v^\times\times C_p\). The marked
generator paired with \(1\in C_p\) has order \(mp\).
Locally choose compatible origins in the two torsors over \(Q_v\).
Their primitive contact then has fibre \(T_{m,mp}\), with the
\(C_m\)-action retained on the first factor. Moving the upper
origin by \(j\) acts on this tensor by \(t^j\otimes t^j=t^{2j}\).
Conjugation therefore fixes every \(C_m\)-equivariant degree-zero
endomorphism. The marked generator selects a factor of this
endomorphism ring, equal to \(k_v\) for odd \(p\) and to
\(W_2(k_v)=W(k_v)/4W(k_v)\) for \(p=2\). For the \(p\)-completion
of \(U_m\) itself the corresponding factor is the unramified
Witt ring \(W(k_v)\)
\cite[Theorem~3.14, Proposition~3.16, Lemma~7.6, Theorem~7.7 and
Proposition~7.9]{AWC2026}.

More explicitly, before selecting a factor the endomorphism ring
is \(D_p[t]/(\Phi_m(t))\), with \(D_p=\F_p\) for odd \(p\)
and \(D_2=\Z/4\Z\) \cite[Theorem~3.14]{AWC2026}. Evaluation
modulo \(p\) at the marked generator picks its irreducible factor.
For \(m>1\) the orbit of the generator under the \(p\)-power map
has length \(d_v\), since \(0<p^a-1<p^{d_v}-1\) for \(0<a<d_v\).
When \(m=1\), the residue field is \(\F_2\) and the whole ring
is \(\Z/4\Z\). For \(m=p^d-1\mid M=p^e-1\), \(d\mid e\), the
subgroup inclusion induces \(t\mapsto t^{M/m}\) on the rings
\cite[Proposition~3.15]{AWC2026}. Choosing the smaller generator
as this power of the larger one realizes the residue field inclusion
after reduction. On the resulting extension of fields the trace
and determinant of scalar multiplication give the field trace
and norm.

The automorphism \(t\mapsto t^p\) on the tame group induces
\(b\mapsto b^p\) on \(k_v\). A simultaneous lift acting
trivially on the wild quotient has exponent \(p\bmod m\) and \(1\bmod p\).
Under a finite extension the valuation label is multiplied by
\(f(w/v)\), and on residue units the norm induces
\(b\mapsto N_{k_w/k_v}(b)^{e(w/v)}\). For the latter formula filter
\(\mathcal O_w/\varpi_v\mathcal O_w\) by powers of
\(\mathfrak m_w\). Its \(e(w/v)\) quotients are copies of \(k_w\),
on which multiplication induces the same residue action. This
also explains why the two local degrees enter different maps
\cite[Propositions~7.10--7.11 and Theorem~7.12]{AWC2026}.
More generally, choose open subgroups \(H_w,H_v\) of the local units
with \(N_{E_w/K_v}(H_w)\subset H_v\), and let \(\nu_w\) be the induced
map on the quotients of multiplicative groups. The same chart
maps as in Proposition~\ref{geom:degree} identify
\[
 N^*Q_{K,v,H_v}\simeq
      \sum_{w\mid v}(\nu_w)_*Q_{E,w,H_w}.
\]
Indeed the punctured label \([z]^{-1}\) maps to \([Nz]^{-1}\), and
all summands other than the one on the current chart have their
trivial frames. This argument also proves compatibility with
refinement of the unit subgroups and with towers of norms.

The preceding \(p\)-power action is arithmetic Frobenius over
\(\F_p\). The lift of geometric Frobenius over \(k_v\) in
Definition~\ref{fin:wddef} acts on a separately supplied realization.

\subsection{Descent after adjoining coefficients}\label{geom:descent}

There are two descent operations. The first identifies the boundary
modules of the local charts. The second recovers a boundary module
from its extensions to a convolution algebra. We describe the
coefficient changes available in each.

Let \(S\) be a finite set of finite places and set \(R_S=\Sph[\Z^S]\).
To specify the two lifts in \eqref{geom:normal}, write \(\mathcal A\)
for the sphere algebra of locally constant functions on the ordered
compactification \(\Z\cup\{-\infty,+\infty\}\). It is the filtered
colimit of products of spheres over finite clopen partitions, with
diagonal maps under refinement. On this compactification
\(b_j\) is the characteristic function of the tail \([j,+\infty]\).
Let \(\sigma\) translate functions by one, so
\(\sigma(b_j)=b_{j+1}\). Put
\(\mathcal B=\mathcal A\rtimes_\sigma\Z\), with generator \(U\)
satisfying \(UfU^{-1}=\sigma(f)\). The two maps
\[
 R\xrightarrow{\iota}\mathcal B\xrightarrow{q_+}R,\qquad
 \iota(t)=U^{-1},\quad q_+(fU^j)=f(+\infty)t^{-j}
\]
have composite the identity. Conjugation by \(U^n\) under changes
of winding frame descends the algebra to a sheaf \(\mathcal B_v\)
and preserves both maps. The right module of functions vanishing at
\(-\infty\) has action \(d\cdot(fU^j)=\sigma^{-j}(df)\).
In particular \(d\cdot\iota(t)=\sigma(d)\).
In the ball basis it descends to \(\cL_v\) on restriction along
\(\iota\), as in \cite[Definitions~6.3, 6.7, 6.9 and
Theorems~6.8, 6.10]{AWC2026}.

For a commutative ring spectrum \(P\), put
\[
 R_{S,P}=\Delta(R_S\otimes P),\qquad
 \mathcal B_{v,S,P}=\mathcal B_v\otimes
                \Delta(\Sph[\Z^{S\setminus\{v\}}]\otimes P).
\]
Use the same letters \(\iota,q_+\) after adjoining the other
variables and \(P\). Over an open set of \(Y_K\) take a sheaf
\(F\) of \(R_{S,P}\)-modules, sheaves \(M_v\) of left
\(\mathcal B_{v,S,P}\)-modules and equivalences
\[
 R_{S,P}\otimes_{\mathcal B_{v,S,P},q_+}M_v\simeq F
 \quad(v\in S).
\]
This category is the homotopy pullback of the product of the
boundary functors and the diagonal on the common module category.
It satisfies descent on open covers because limits commute with
the descent limits for the sheaves of modules.

Two canonical choices of \(M_v\) are induction of \(F\) along \(\iota\)
and restriction of \(F\) along \(q_+\). The first has boundary \(F\)
by the composite identity. For the second one uses
\(\mathcal B_v\to\Delta R\) and the equivalence
\(\Delta R\otimes_{\mathcal B_v}\Delta R\simeq\Delta R\)
of \cite[Proposition~6.6 and Theorem~6.10]{AWC2026}.
To see the role of the two endpoints, let \(q\) evaluate at both
of them before descent, so that \(q:\mathcal B\to R\times R\).
Its fibre has matrix units
\(E_{ij}=(b_i-b_{i+1})U^{i-j}\). The crossed product law gives
\(E_{ij}E_{kl}=\delta_{jk}E_{il}\), and the shell basis identifies
the fibre with the direct sum of these copies of the sphere.
For \(e=E_{00}\), multiplication therefore identifies
\(\mathcal B e\otimes_{\Sph}e\mathcal B\) with the fibre as a
bimodule \cite[Proposition~6.4]{AWC2026}. After tensoring over
\(\mathcal B\) with the endpoint module \(R\times R\) this fibre
vanishes, since \(e\) acts by zero. This proves the tensor identity
for both endpoints together. Projection to the positive factor
gives the identity for \(q_+\), which descends by locality.

This equivalence survives adjoining the other variables and \(P\),
since extension of scalars commutes with the bar construction.
Hence the second choice is fully faithful on the common boundary
category. Applying the normal right module to the natural map from
the first choice to the second gives the last arrow of
\eqref{geom:normal} with the other variables and \(P\) retained.
This proves the coefficient version of
\cite[Definition~6.11 and Proposition~6.12]{AWC2026}. Here
the external coefficient \(P\) is central. Conjugation by
\(\iota(t)\) acts on the function algebra by \(\sigma^{-1}\),
so imposing a period on the common boundary is a separate operation.

For descent of this common boundary set \(h_v=j_v(\varpi_v)\). Let
\(B_C=\C[C_K^{\rm disc}]\), let \(\mathscr D_K\) consist of
compactly supported Bruhat densities on \(C_K\), and form the
convolution algebra \(\mathscr A_K=B_C\oplus\mathscr D_K\).
To identify the corresponding graphs, write \(\gamma_c\) for
multiplication by \(c\) on \(Y_K\). A point mass \(\delta_c\)
corresponds to the span
\(Y_K\xleftarrow{\rm id}Y_K\xrightarrow{\gamma_c}Y_K\).
Composition agrees with \(\delta_c*\delta_d=\delta_{cd}\).
More generally, on Bruhat tests one has
\[
 (\rho(\mu)u)(x)=\int_{C_K}u(c^{-1}x)\,d\mu(c),\qquad
 \rho(\mu*\nu)=\rho(\mu)\rho(\nu)
\]
by Fubini. This action is faithful since evaluation at \(x=1\)
tests the measure against every inverted Bruhat function. These
functions determine compactly supported measures, by approximation
on Lie quotients. Smooth densities form a convolution ideal and
are nonatomic because the norm maps onto \(\R_{>0}\). Hence
projection onto the atomic summand is an algebra map split by the
inclusion of point masses \cite[Proposition~8.2]{AWC2026}.
Write \(H\) for the Eilenberg--Mac Lane functor in the next formula.
The commutative ring spectrum
\[
 \mathscr A_K^{\rm sph}
 =\Sph[C_K^{\rm disc}]
       \mathop{\times}_{HB_C} H\mathscr A_K
\]
is the pullback of \cite[Definitions~8.1 and~8.3]{AWC2026}.
The atomic section gives the map from \(R_S\) taking \(t_v\)
to \(\delta_{h_v}\).

\begin{proposition}\label{geom:amat}
Let \(R'\) be a commutative \(R_S\)-algebra, put
\(A'=R'\otimes_{R_S}\mathscr A_K^{\rm sph}\), and let
\(\mathcal C\) be a presentable stable \(R'\)-linear category.
There is an equivalence
\[
 \mathcal C\simeq
 \Tot_{[j]\in\Delta}\Mod_{\mathcal C}
       \big((A')^{\otimes_{R'}(j+1)}\big).
\]
The augmented Amitsur diagram for each \(X\in\mathcal C\) has
totalization \(X\). In particular the mapping spectra are recovered
with their descent data. If \(\mathcal C\) has a compatible symmetric
monoidal structure with tensor product preserving colimits in each
variable, the equivalence respects duality for dualizable objects.
\end{proposition}

\begin{proof}
The homomorphism \(\Z^S\to C_K\) given by the \(h_v\) is injective.
An idele representing a relation would be a diagonal element with
component one outside \(S\), hence the identity. Project the
pullback to the sphere group algebra, then project onto the summand
of the identity coset of \(\Z^S\) in \(C_K^{\rm disc}\).
Both projections are \(R_S\)-linear. This gives the retraction
of \cite[Lemma~8.4 and Theorem~8.5]{AWC2026}. Base change gives
an \(R'\)-module retraction of the unit \(R'\to A'\).
Consequently the thick tensor ideal generated by \(A'\) contains
the unit. The descent criterion for linear categories
\cite[Definition~3.18 and Corollary~3.42]{Mathew} gives the
equivalence. In the comparison, \(X\) maps to the modules
\((A')^{\otimes_{R'}(j+1)}\otimes_{R'}X\). Applying the forgetful
functors and totalizing is right adjoint to this comparison,
by the free-module adjunction degree by degree. This gives the
object assertion. In the monoidal case scalar extension takes
the evaluation and coevaluation to the corresponding maps, and
the comparison recovers the two triangle identities.
\end{proof}

The retraction survives the imposition of separate finite periods
at the places of \(S\). For ordinary module spectra over \(R'\),
perfectness can be checked after this extension of scalars by
\cite[Proposition~3.28]{Mathew}. In particular, for one place,
extending scalars on the graph cospans takes them to cospans in
\(\Perf(\mathscr A_K^{\rm sph})\) and preserves their composition.
Indeed scalar extension preserves finite cell constructions,
retracts and homotopy pushouts.

For sheaves on an open set \(U\subset Y_K\) the corresponding
operation on the boundary data is
\[
 (F,(M_v),(\eta_v))\longmapsto
   \Delta_U(\mathscr A_K^{\rm sph}\otimes P)
                  \otimes_{R_{S,P}|_U}F ,
\]
where \(\eta_v\) are the specified equivalences to \(F\) and
\(\Delta_U\) denotes the constant sheaf functor on \(U\). This
operation commutes with restriction. On either of the two lifts
above it gives the same scalar extension of \(F\), extending
\cite[Proposition~8.6]{AWC2026}. Descent recovers the common
boundary with its maps from the cosimplicial diagram. The
normal modules \(M_v\) still depend on the lift.

\section{Sections and integral modifications}\label{geom:sections}

\subsection{Multiplication at finite period}

Let \(A=\Z[t,t^{-1}]\) and \(A_L=A/(t^L-1)\).
A coefficient lattice \(\Lambda_M\) is a specified finite free
abelian group. One may take the underlying abelian group of a finite
projective lattice over a number ring. All integral constructions
below require such a lattice and the stated maps on it. Complex
realizations can be used directly for the vector space and metric
constructions.

For \(a\ge0\) let \(\mathscr L_v^{[a]}\) be the line over the
constant sheaf of \(A\) with change of frame \(t^{an}\) under a
change of frame of \(Q_v\) by \(n\). Thus \(\mathscr L_v^{[0]}\) is
the trivial line and \(\mathscr L_v^{[1]}\) is the ordinary integral
realization of \(\cL_v\). Put
\[
 \mathscr S_v(M)_a=\mathscr L_v^{[a]}\otimes_\Z\Lambda_M,\qquad
 \mathscr S_{v,L}(M)_a=A_L\otimes_A\mathscr S_v(M)_a .
\]
The coefficient \(M\) and the degree \(a\) can be varied independently.
In particular a product of sections uses a specified integral map
\(b:\Lambda_M\otimes_\Z\Lambda_N\to\Lambda_P\). Without any
extra map one takes the tensor product as the target.

\begin{proposition}\label{geom:periodproduct}
The rule \((f\otimes u)(g\otimes v)=fg\otimes b(u\otimes v)\)
descends from degree \(a\) and degree \(a'\) to degree \(a+a'\),
including at finite period. For \(L\mid hL\), let \(\pi\) be the
quotient from period \(hL\) to \(L\) and write \(T=\pi^!\).
With \(x,y\) at period \(L\) and \(z\) at period \(hL\),
\[
 \pi T x=h x,\qquad T(x)\,z=T(x\,\pi z),\qquad
 T(x)\,T(y)=h\,T(xy).
\]
After inverting \(h\), \(T/h\) preserves products and is a section of
\(\pi\). Its value on the scalar unit is the averaging idempotent.

For Hermitian coefficient spaces and the induced complex product map,
put
\begin{equation}\label{geom:deckmetric}
 \bigg\|\sum_{i\bmod L}t^i u_i\bigg\|_{L,a}^{\,2}
       =e^{-2a\eta}L\sum_{i\bmod L}\|u_i\|^2,\qquad \eta\in\R.
\end{equation}
The quotient is contractive, \(T/h\) is isometric and
\(\|xy\|_{L,a+a'}\le\|b\|\,\|x\|_{L,a}\|y\|_{L,a'}\), using
the Hilbert tensor norm on the domain of \(b\).
\end{proposition}

\begin{proof}
The scalar transitions multiply to \(t^{(a+a')n}\).
In \(A_{hL}\) the element \(D=1+t^L+\cdots+t^{(h-1)L}\) satisfies
\(D(t^L-1)=0\) and \(D^2=hD\). Thus multiplication of a lift by
\(D\) gives the transfer, and the three formulas follow before
applying \(b\). The maps commute with the frame changes. Quotients
compose in towers and transfers compose in the reverse order, by
partitioning their fibres.

Each frame change permutes coefficients. The inequality for the sum
of \(h\) vectors over each fibre gives the contraction of \(\pi\),
and repetition of coefficients multiplies the norm by \(h\).
For the product take the scalar sequences of lengths \(\|u_i\|\)
and \(\|v_j\|\). Their cyclic convolution dominates the lengths of
the output coefficients after multiplication by \(\|b\|\).
The \(\ell^1\) norm of the first sequence is at most \(\sqrt L\)
times its \(\ell^2\) norm. Young's inequality now gives the assertion.
\end{proof}

These formulas extend \cite[Propositions~13.2, 13.4 and~13.5]{AWC2026}.
The scalar cone of nonnegative coefficients is preserved by the same
maps. A corresponding assertion for vectors requires chosen cones
preserved by \(b\). An internal product on coefficients requires
a multiplication map on the coefficient itself. These formulas
also control composition on \eqref{geom:relative} after integral
linearization. In three local frames it is the convolution
\(t^i\circ t^j=t^{i+j}\). Translating the middle frame changes
the two indices by opposite amounts. Thus the transfer of the
composite times \(h\) equals the composite of the two transfers,
independently of all three frames.

After taking the norm-one quotient on the boundary, the cohomology
of the degree-\(a\) local system on \(B_v\) is computed by the
cellular complex in degrees \(0,1\)
\[
 A_L\otimes\Lambda_M\xrightarrow{t^a-1}A_L\otimes\Lambda_M .
\]
For the torsor \(W_K\) the exponent becomes \(ad_v\).
More generally suppose a coefficient local system on this circle
has monodromy \(F\in\operatorname{Aut}(\Lambda_M)\).
Write \(u=a\) or \(ad_v\), \(g=\gcd(u,L)\) and \(r=L/g\).
The differential is then \(t^u\otimes F-1\). Both the kernel and
the cokernel reduce to \(g\) copies of those of \(F^r-1\) on
\(\Lambda_M\). Indeed around each orbit an invariant vector is
determined by its initial component, which must be fixed by \(F^r\).
In the cokernel each component can be moved to the initial one
using the relations, with sole remaining relation \(F^r-1\).
This proves the assertion also for \(u=0\). At \(F=1\) the
cohomology ranks are \(g\rank\Lambda_M\), recovering the scalar
calculation of \cite[Proposition~13.6]{AWC2026}. In the basis
\(1,t,\ldots,t^{L-1}\), the monodromy is \(\sigma_L^u\otimes F\)
in the notation of Proposition~\ref{fin:cycle}. An endomorphism of
a lattice which becomes invertible only over \(\Q\) gives such
monodromy on its rationalization. The integral matrix still gives
a two-term complex and can be used in the modifications below.

\subsection{Divisor sections and integral jets}\label{geom:divisor}

The projective line \(X=\mathbf P^1_\Z\) with marked coordinate
\(t\) compactifies the coefficient coordinate. Write
\[
 D=a[0]+b[\infty]+\sum_i n_i Z(P_i),\qquad
 F_D=\prod_i P_i^{n_i},\qquad
 n(D)=a+b+\sum_i n_i\deg P_i ,
\]
where \(P_i\) are distinct cyclotomic polynomials with \(P_i(1)\ne0\)
and \(a,b,n_i\) are integers. Here \(Z(P_i)\) is the horizontal
zero divisor. The numerator map \(\nu_D(f)=t^aF_D f\) identifies
\begin{equation}\label{geom:num}
 S(D;\Lambda)=H^0(X,\mathcal O_X(D))\otimes_\Z\Lambda
       \simeq \Lambda[t]_{\le n(D)}.
\end{equation}
The right side is zero for \(n(D)<0\). This follows by computing
\(\operatorname{div}(t^aF_D)=D-n(D)[\infty]\).
Under the change \(f\mapsto t^k f\), \(D\mapsto D-k\operatorname{div}(t)\),
the numerator stays fixed. In degree \(m\) one uses \(k=mn_{ij}\)
on overlaps with frame displacement \(n_{ij}\). Thus a compatible
family of local marked divisors transports its section lattices
under changes of frame. The numerator of a product is the product
of the numerators followed by the coefficient map \(b\).

Use the coordinate \(x=t-1\) at the marked point. For \(r\ge1\) put
\[
 J_r=\Z[x]/(x^r),\qquad B_r(\Lambda)=J_r\otimes_\Z\Lambda,\qquad
 j_r f=f(1+x)\bmod x^r .
\]
The last expression is defined over \(\Q\) on \eqref{geom:num}
since all denominator factors are nonzero at 1. For \(r\ge2\)
the map \(j_r\) on \(A\) cannot factor through any \(A_L\), since
\((1+x)^L-1\equiv Lx\bmod x^2\). We therefore impose integrality
before reducing the period. Define
\[
 S_r(D;\Lambda)=\{f\in S(D;\Lambda):j_r f\in B_r(\Lambda)\}.
\]
The scalar versions \(S(D)\), \(S_r(D)\) are the lattices of
\cite[Definitions~13.7 and~13.9]{AWC2026}.

\begin{proposition}\label{geom:constant}
For a rank \(h\) lattice \(\Lambda\) one has
\[
 S_r(D;\Lambda)=S_r(D)\otimes_\Z\Lambda,\qquad
 [S(D;\Lambda):S_r(D;\Lambda)]=[S(D):S_r(D)]^h .
\]
The lattices decrease with \(r\), are preserved by frame changes
and admit products for integral coefficient maps. Substitution
\(t\mapsto t^k\), for \(k\ge1\), maps them into the lattices for the
pulled-back divisor. Multiplication by a nonzero scalar section
with integral jet is injective on the coefficient lattices.
\end{proposition}

\begin{proof}
In a basis the condition is imposed one coordinate at a time.
Finite index follows by clearing the denominators of the finitely
many jets of a basis. Truncation is integral, and every power of
\(1+x\) is an integral jet unit. The power substitution acts by
\(x\mapsto(1+x)^k-1\), which preserves \((x^r)\). Products follow
from multiplication in the truncated ring. The scalar injection
can be checked in the vector space over \(\Q(t)\).
\end{proof}

A constant lattice therefore enters the index through its rank.
For example, let \(m\ge2\), \(D_0=2Z(\Phi_2)-3Z(\Phi_4)+Z(\Phi_8)\) and
\(D_m^\pm=(m-1)[\infty]\pm mD_0\). The equal logarithmic indices of
the two signs are at least
\[
 h\left(\frac{m^2}{8}-O(m\log m)\right)\log 2
\]
at jet length \(m\), by \cite[Corollary~13.12 and Theorem~A.2]{AWC2026}.
Their growth with the coefficient rank does not distinguish
endomorphisms of the same lattice.

This example also separates the determinant on the truncated
vector space from the determinant over the truncated ring.
Set \(R(t)=\Phi_2(t)^2\Phi_8(t)/\Phi_4(t)^3\).
For \(m\ge3\) one has
\[
 R(1+x)^m=1+\tfrac{3m}{4}x^2\bmod x^3 .
\]
In fact the three factors before taking powers are \(2+x\),
\(2+4x+6x^2\bmod x^3\) and \(2+2x+x^2\). Multiplication by
\(R(1+x)^m\) on \(\Q[x]/(x^m)\) has determinant one over
\(\Q\) by triangularity. Its value as a unit over the truncated
ring gives a nonconstant trivialization along \(m[1]\), as in the
\(2\)-adic calculation of \cite[Proposition~16.2]{AWC2026}. Indeed two
trivializations of the trivial line on \(\mathbf P^1_\Q\) along
this subscheme differ by a unit there, and an automorphism of
the line over the projective curve can change it only by a scalar.
The matrix condition below can detect a change of trivialization
with determinant one even over the truncated ring.

\subsection{A matrix condition at the marked point}

For a lattice \(\Lambda\) let \(V=\Lambda\otimes_\Z\Q\).
A rational matrix \(G(t)\) on \(V\) regular and invertible at 1
has a truncated action \(T_r=G(1+x)\bmod x^r\).
Write \(B=B_r(\Lambda)\). For a numerator polynomial \(p(t)\)
the condition is
\[
                T_r j_r p\in B.
\]
For example, requiring an integral jet of \(H(t)f(t)\) for a rational
matrix \(H\) regular and invertible at \(1\) on the sections
\eqref{geom:num} gives
\(G=Ht^{-a}F_D^{-1}\). Scalar factors commute with the matrix.
If the numerator degree bound is \(r-1\), the change from powers of \(t\)
to powers of \(x\) is unimodular. The numerator lattice with this
condition then identifies with
\begin{equation}\label{geom:matrix}
                  L_r(G)=B\cap T_r^{-1}B .
\end{equation}

The dual coefficient lattice is \(\Lambda^\vee=\Hom_\Z(\Lambda,\Z)\).
Use the perfect pairing
\[
 B_r(\Lambda)\times B_r(\Lambda^\vee)\longrightarrow\Z,\qquad
 (a,b)\longmapsto [x^{r-1}]\,b(x)(a(x)).
\]
Pairing a basis with the reversed jet basis and the dual coefficient
basis proves unimodularity. For a lattice in either rational space
let \(L^\vee\) denote its dual in the other space under this pairing.
The adjoint \(T_r^\dagger\) is multiplication by the transpose
matrix series on the dual. No Hermitian conjugation occurs.

\begin{theorem}\label{geom:matrixindex}
The finite quotient \(B/L_r(G)\) is naturally isomorphic to
\(T_rB/(T_rB\cap B)\). There are identities
\begin{align}
 L_r(G)^\vee&=B^\vee+T_r^\dagger B^\vee,\label{geom:dual}\\
 \det_\Q T_r&=\det_\Q(G(1))^r .\label{geom:det}
\end{align}
At a prime \(p\), let \(p^{a_{p,i}}\) be the elementary divisors of
\(T_r\) relative to \(B\otimes\Z_p\), allowing negative exponents.
Then
\begin{align}
 \log[B:L_r(G)]
     &=\sum_p\sum_i\max(0,-a_{p,i})\log p,\label{geom:index}\\
 \log\left[L_r(G)^\vee:B^\vee\cap T_r^\dagger B^\vee\right]
     &=\sum_p\sum_i|a_{p,i}|\log p.\label{geom:defect}
\end{align}
In particular, if \(|\det_\Q G(1)|=1\), the second logarithmic index
is twice the first.
\end{theorem}

\begin{proof}
The rational matrices \(T_r,T_r^{-1}\) have common denominators,
so the lattices are commensurable. Multiplication by \(T_r\) gives
the quotient isomorphism. In the jet filtration the diagonal
blocks of \(T_r\) are \(G(1)\), proving \eqref{geom:det}.

Work over \(\Z_p\) and diagonalize by left and right unimodular
changes of basis after clearing denominators. In the domain the
condition in the \(i\)-th coordinate is membership in
\(p^{\max(0,-a_{p,i})}\Z_p\). Its dual is
\(p^{\min(0,a_{p,i})}\Z_p\), the sum of the two dual lattices
in that coordinate. Their intersection is
\(p^{\max(0,a_{p,i})}\Z_p\). The adjoint uses the corresponding
dual bases, giving \eqref{geom:dual} locally and both local indices.
The lattices agree at all but finitely many primes, so the identities
hold over \(\Z\). For a rational determinant of absolute value
one the sum of the exponents at each prime is zero.
\end{proof}

For a numerator degree bound \(n\ne r-1\) consider the
rational map \(C:p\mapsto T_r j_r p\) on
\(V_n=\Lambda[t]_{\le n}\otimes\Q\). Write \(B_n'=\Lambda[t]_{\le n}\)
and \(L=B_n'\cap C^{-1}B\). Then
\begin{equation}\label{geom:rect}
 L^\vee=(B_n')^\vee+C^*(B^\vee)\quad\text{in }V_n^* .
\end{equation}
Indeed choose \(D>0\) with \(DC(B_n')\subset B\). The quotient
\(B_n'/L\) embeds into \(D^{-1}B/B\), and each of its characters
into \(\Q/\Z\) extends to this finite group by elementary divisor
decomposition. The extending characters are represented by
\(B^\vee\). Pullback gives all classes in \(L^\vee/(B_n')^\vee\),
as claimed. This also works for a rectangular matrix of coefficients.
For ordinary scalar sections the formula specializes to
\cite[Proposition~13.13]{AWC2026}.

Unimodular changes of basis on either side of \(T_r\) preserve the
indices. In particular the scalar frame units \((1+x)^k\)
preserve them. The matrix condition is compatible with a given
product \(b\) whenever the truncated matrices satisfy
\[
 T_{r,P}\, b=b\,(T_{r,M}\otimes_{J_r\otimes\Q}T_{r,N})
\]
on the rational jets with the coefficient map extended over the
jet ring. Applying this equation to two admissible jets proves the
assertion. For three independently chosen modifications there is
no general product rule.

\begin{example}\label{geom:shear}
For \(\Lambda=\Z^2\) take
\(G(t)=\left(\begin{smallmatrix}1&p^{-a}\\0&1\end{smallmatrix}\right)\)
with \(p\) prime and \(a\ge1\). Each coefficient of the second component of a jet
must be divisible by \(p^a\), so the index is \(p^{ar}\).
The identity has the same determinant and index one.
\end{example}

\section{Metrics, duality and measured contacts}\label{geom:contacts}

\subsection{Theta differences for modified lattices}

For a Euclidean lattice \(L\) write \(L^*\) for its metric
dual in its real span with inner product \((\, ,\, )\). Define
\[
 \Theta_L(y)=\sum_{u\in L}e^{-\pi y\|u\|^2},\qquad
 h_\theta(L)=\log\Theta_L(1),\qquad y>0.
\]
The inner product identifies the lattice
\(\Hom_\Z(L,\Z)\) inside the real dual space with \(L^*\). A residue pairing, such as the coefficient pairing in
\eqref{geom:dual}, separately identifies the algebraic dual in
the specified rational dual space. These identifications have
different roles.

\begin{proposition}\label{geom:theta}
Suppose \(L\subset B\) are full lattices in the same Euclidean space.
Then
\begin{equation}\label{geom:poisson}
 h_\theta(L^*)-h_\theta(B^*)=
 \log[B:L]+h_\theta(L)-h_\theta(B).
\end{equation}
For \(L=L_r(G)\) the logarithmic term is \eqref{geom:index} and
the dual on the left corresponds to the sum in \eqref{geom:dual}.
If \(B=\bigoplus_{j=0}^{r-1} w_j\Lambda\) orthogonally for a fixed
Euclidean coefficient lattice and \(w_j=e^{\alpha j}(1+j)^s\)
with \(\alpha>0\), \(s>1/2\), then the last two terms on the right
lie in a fixed bounded interval independent of \(r\) and \(G\).
\end{proposition}

\begin{proof}
The Gaussian with parameter \(y\) in dimension \(n\) has Fourier
transform \(y^{-n/2}e^{-\pi\|\xi\|^2/y}\) for the character with
factor \(2\pi\). Integrating its periodization over a fundamental
domain gives the Fourier coefficients on the dual lattice, hence
\[
 \Theta_L(y)=\covol(L)^{-1}y^{-n/2}\Theta_{L^*}(1/y).
\]
Apply this at \(y=1\) to both lattices and use the ratio of
covolumes. The correction is between \(-h_\theta(B)\) and zero.
If \(m>0\) is the least nonzero length of \(\Lambda\), then
\(\Theta_\Lambda(w^2)-1\le
 e^{-\pi(w^2-1)m^2}(\Theta_\Lambda(1)-1)\) for \(w\ge1\).
Thus \(\sum_j\log\Theta_\Lambda(w_j^2)\) converges, proving the bound.
The zero lattice has zero logarithmic theta size.
\end{proof}

The opposite modification \(L_r((G^{\mathsf t})^{-1})\)
on \(\Lambda^\vee\) is \(B^\vee\cap T_r^\dagger B^\vee\). The
index of this intersection in \(L_r(G)^\vee\) is given by
\eqref{geom:defect}. This extends the scalar lattice comparison
of \cite[Proposition~13.14]{AWC2026}.

\subsection{Polynomial and Laurent metrics}

For a Hermitian space \(V\) use the metric
\[
 \bigg\|\sum_{j=0}^n v_j t^j\bigg\|_{B,n}^2
      =\sum_{j=0}^n\binom nj^{-1}\|v_j\|^2 .
\]
Transport it to sections by \(\nu_D\). It is invariant under
the simultaneous change of section and divisor in
\eqref{geom:num}. The scalar normalization agrees with the
Fubini--Study integral in \cite[Proposition~17.1]{AWC2026}, with
factor \(n+1\) on the squared section norm.

\begin{proposition}\label{geom:bombieri}
For \(f\in V[t]_{\le n}\) and \(g\in W[t]_{\le m}\) the product
with coefficients in the Hilbert tensor product \(V\otimes W\)
satisfies
\[
 \|fg\|_{B,n+m}\le\|f\|_{B,n}\|g\|_{B,m}.
\]
Applying \(b\) to the coefficients multiplies the bound by
\(\|b\|\). For a fixed Euclidean lattice
\(\Lambda\) of rank \(h\) the full numerator lattice
\(B_n=\Lambda[t]_{\le n}\) in this metric satisfies
\[
 \begin{split}
 0\le\ &h_\theta(B_n)+(n+1)\log\covol(\Lambda)
          -\frac h2\sum_{j=0}^n\log\binom nj\\
 \le\ &(n+1)h_\theta(\Lambda^*).
 \end{split}
\]
In particular \(h_\theta(B_n)=hn^2/4+O_\Lambda(n\log(n+2))\)
as \(n\to\infty\).
\end{proposition}

\begin{proof}
Homogenize in two variables. In the symmetric tensors of degree
\(n\) on \(\C^2\) a monomial is the average of \(\binom nj\)
orthonormal words. The indicated metric is exactly the induced
tensor metric. Multiplication takes a tensor to its orthogonal
symmetrization on the word factors. Permuting the two coefficient
factors past the word factors is unitary, so the same contraction
holds for vectors. For a nonzero integral scalar section of norm at most
one this gives an injection on integral sections, when their jet
conditions are respected, taking each summand of the source
theta series to one of at least the same size.

The orthogonal blocks of \(B_n\) have scale
\(\binom nj^{-1/2}\) on \(\Lambda\). The dual blocks have scale
\(\binom nj^{1/2}\ge1\) on \(\Lambda^*\), so their total logarithmic
theta size lies between zero and the upper bound in the statement.
The covolume formula in the preceding proof gives the inequalities.
Finally \(\sum_{j=0}^n\log\binom nj=(n+1)\log(n!)-2\sum_{j=0}^n\log(j!)\)
is \(n^2/2+O(n\log(n+2))\) by Stirling's formula.
\end{proof}

For \(\Lambda=\mathcal O_K\) use the sum of squared lengths at
all embeddings, counting both members of each complex conjugate
pair. The embedding matrix of an integral basis then has Gram
determinant \(|\Disc K|\), by the trace formula for the discriminant
and permutation of its conjugate rows. Thus
\[
 \log\covol(B_n)=\frac{n+1}{2}\log|\Disc K|
                 -\frac{[K:\Q]}2\sum_{j=0}^n\log\binom nj .
\]
Multiplication remains contractive, by the estimate at each
embedding and \(\sum_\sigma a_\sigma b_\sigma
\le (\sum_\sigma a_\sigma)(\sum_\sigma b_\sigma)\) for
nonnegative entries. This is the number field case of
\cite[Proposition~17.2 and (56)]{AWC2026}.

A second choice of metric realizes both finite periods and jets
of arbitrary order on the unit circle. Fix \(\alpha>0\), \(s>1/2\),
and write \(w_j=e^{\alpha |j|}(1+|j|)^s\) for \(j\in\Z\).
For a finite-dimensional Hermitian space \(V\), use the completion
\[
 \mathcal H_{\alpha,s}(V)=
 \left\{\sum_{j\in\Z}v_jt^j:
                 \sum_{j\in\Z} w_j^2\|v_j\|^2<\infty\right\}.
\]
The series converges uniformly on the closed annulus
\(e^{-\alpha}\le|t|\le e^\alpha\) by Cauchy--Schwarz.
The product bound into tensor coefficients is
\[
 2\max(1,2^{s-1})
       \left(\sum_{j\in\Z}(1+|j|)^{-2s}\right)^{1/2}.
\]
Indeed the exponential weight is submultiplicative and the
polynomial weight at \(i+j\) is bounded by
\(\max(1,2^{s-1})((1+|i|)^s+(1+|j|)^s)\).
Apply the \(\ell^1*\ell^2\) inequality to each of these terms
and then Cauchy--Schwarz as for \eqref{geom:deckmetric}.
Integral coefficients in a fixed lattice force finite support.
Their theta sum is finite by the product estimate in the proof
of Proposition~\ref{geom:theta}, now over both tails.
Translation of a frame by \(k\) transports the weight at \(j\)
to that at \(j+k\). With the weight centred at the translated
origin it is an isometry.

For a monic \(P\) with all roots on the unit circle, the kernel
of the full list of derivative evaluations through orders
\(r\operatorname{mult}_\zeta(P)-1\) at each root \(\zeta\) is
\(P^r\mathcal H_{\alpha,s}(V)\). This follows in an orthonormal
basis from the bounded scalar division theorem
\cite[Lemma~18.3 and Theorem~18.4]{AWC2026}. Joint evaluation
is onto by polynomial interpolation. In particular for \(P=t^L-1\)
and \(r=1\), the quotient map is collection of coefficients
\(b_i=\sum_{j\equiv i\bmod L}v_j\). Its minimum squared lift norm is
\[
 \sum_{i\bmod L}\frac{\|b_i\|^2}{\beta_i},\qquad
 \beta_i=\sum_{j\equiv i\bmod L} w_j^{-2}.
\]
The minimizing lift in class \(i\) has \(v_j=w_j^{-2}b_i/\beta_i\).
Averaging the squared norm over the deck group and multiplying by
\(L/(L^{-1}\sum_i\beta_i^{-1})\) recovers \eqref{geom:deckmetric}
at \(\eta=0\), as in \cite[Proposition~18.6]{AWC2026}.
For \(k\ge1\) the substitution \(t\mapsto t^k\), with \(\alpha\)
replaced by \(\alpha/k\) in the target, gives a bounded pullback of norm at most \(k^s\), with contractive
left inverse collecting \(v_{kj}\) as the new \(j\)-th coefficient.
These statements follow directly from the weights. They relate
the metrics on the covers to the analytic jet quotients. The
integral intersection \eqref{geom:matrix} is still imposed over
the lattice before taking complex coefficients.

\subsection{Cyclotomic contacts with integral coefficients}

Let \(P=\Phi_\mu\), \(Q=\Phi_\nu\), \(\mu\ne\nu\), and \(r,s\ge1\).
Write \(D=r\deg P\), \(E=s\deg Q\), \(B=\Z[t]/P^r\) and
\(L=Q^s B\). Both constant terms are units, so passage to the
Laurent ring \(A\) leaves the quotient unchanged. On tensoring
two specialized coefficient lines there is a natural equivalence
\begin{equation}\label{geom:specialization}
 \begin{split}
 &\big(\mathscr S_v(M)_a\otimes_A A/(P^r)\big)
        \otimes_A^{\mathbb L}
   \big(\mathscr S_v(N)_{a'}\otimes_A A/(Q^s)\big)\\
 &\hspace{14mm}\simeq
  \mathscr L_v^{[a+a']}\otimes_A A/(P^r,Q^s)
                 \otimes_\Z(\Lambda_M\otimes_\Z\Lambda_N).
 \end{split}
\end{equation}
Here \(v\) is a fixed finite place. To see the equivalence,
observe that \(B\) is free over \(\Z\), and \(Q^s\) acts invertibly over
\(\Q\) by coprimality. The two-term resolution for \(Q^s\) tensored
with \(B\) thus gives exactly \(B/L\) in degree zero. The other
factors are locally free. The construction is compatible with
changes of winding frame since the powers of \(t\) add.
This extends \cite[Proposition~13.17 and Theorem~14.2]{AWC2026}.

For any free coefficient lattice \(\Lambda\) the contact has the
following presentation. Denote its first map by \(A_{P^r,Q^s,\Lambda}\).
\[
 0\longrightarrow \Lambda[t]_{<E}\oplus\Lambda[t]_{<D}
 \xrightarrow{(f,g)\mapsto P^rf+Q^sg}
 \Lambda[t]_{<D+E}\longrightarrow(B/L)\otimes\Lambda
 \longrightarrow0 .
\]
Reduction modulo \(P^r\) gives a unique remainder of degree
less than \(D\). A remainder in the image of \(Q^s\) is represented
by \(Q^sg\) with \(\deg g<D\), and the remaining multiple of
\(P^r\) has quotient of degree less than \(E\). These facts prove
exactness at the middle term. Injectivity follows by coprimality
over \(\Q\). The determinant, or multiplication by \(Q^s\) on
\(B\), gives
\begin{equation}\label{geom:length}
       \log\#((B/L)\otimes\Lambda)=
       (\rank\Lambda)rs\log|\Res(P,Q)|.
\end{equation}
The same map arises on the marked projective line. Homogenize
\(P^r,Q^s\) and denote the intersection by \(Z\). Monicity
excludes infinity and the unit constant terms exclude zero.
The Koszul resolution of \(\mathcal O_Z\) has terms
\[
 \mathcal O(-D-E)\longrightarrow
 \mathcal O(-D)\oplus\mathcal O(-E)\longrightarrow\mathcal O .
\]
It is exact before the last term by the same nonzerodivisor
calculation as in \eqref{geom:specialization}. Twist by
\(\mathcal O(D+E-1)\) and tensor with \(\Lambda\). Global sections
give the displayed presentation, since \(\mathcal O(-1)\) has
zero cohomology, the other line bundles have no higher cohomology,
and the affine coordinate trivializes the twist on \(Z\).
Thus \eqref{geom:length} is the sum of the local lengths on the
base weighted by \(\log p\), including the coefficient rank.

There is also a determinant formula in the polynomial metric.
Equip \(\Lambda\) with a Euclidean metric and use the norms of
Proposition~\ref{geom:bombieri} on the three polynomial lattices,
with the orthogonal sum on the source. Put \(h=\rank\Lambda\),
\(n=D+E\) and \(G(b)=-\sum_{j=0}^b\log\binom bj\).
Then
\begin{align}
 \log\|\det A_{P^r,Q^s,\Lambda}\|
 &=hrs\log|\Res(P,Q)|
    +\tfrac h2\big(G(n-1)-G(D-1)-G(E-1)\big)\notag\\
 &\le \frac{hn}{2}
   \log\big(\|P^r\|_{B,D}^2+\|Q^s\|_{B,E}^2\big).
 \label{geom:contactnorm}
\end{align}
Indeed the determinant norm equals the index multiplied by
the target covolume divided by the source covolume. Both covolumes
contain \(\covol(\Lambda)^n\), which cancels. The binomial weights
give the remaining terms. The product estimate bounds the operator
norm by the square root of the sum in parentheses, and the
determinant is bounded by the \(hn\)-th power of that norm. For
rank one this specializes to \cite[(57)--(58)]{AWC2026}.

To retain the support, take the class of the contact in the
Grothendieck group of perfect complexes supported on \(Z\) in
\(\Spec A\). The Koszul complex
of \(P^r,Q^s\) has homology only in degree zero. The filtrations
by the two powers give \(rs\) copies of \(A/(P,Q)\) in the
associated successive quotients, since each polynomial is a
nonzerodivisor modulo powers of the other. After tensoring with
\(\Lambda\), the class with support is multiplied by its rank.
Forgetting support sends the alternating class to zero by the
free resolution \cite[Proposition~16.1]{AWC2026}.

For the finite duality let \(\tau\) extract the coefficient of
\(t^{D-1}\) from the unique remainder. On \(B\) the integral pairing
\(\tau(fg)\) has an anti-triangular matrix with ones on the opposite
diagonal. On the two coefficient contacts for \(\Lambda\) and
\(\Lambda^\vee\) the rule
\[
  (\bar f,\bar g)\longmapsto
      \tau\big(g(f)/Q^s\big)\bmod\Z
\]
defines a perfect pairing into \(\Q/\Z\), with division performed
in \(B\otimes\Q\). Changing a lift contributes an integer.
If the pairing vanishes against every \(g\), the perfect integral
pairing implies \(f/Q^s\in B\otimes\Lambda\), proving injectivity.
Equality of orders then proves perfection, extending
\cite[Proposition~15.2]{AWC2026}.

Give \(B\) the orthonormal basis \(t^jP^k\),
\(0\le j<\deg P,\ 0\le k<r\), integral by monic division.
For a Euclidean \(\Lambda\) use the tensor metric on \(B\otimes\Lambda\),
and set \(L_\Lambda=L\otimes\Lambda\). Poisson summation gives
\begin{equation}\label{geom:contacttheta}
 h_\theta(L_\Lambda^*)-h_\theta(L_\Lambda)
   =(\rank\Lambda)rs\log|\Res(P,Q)|
                          +D\log\covol(\Lambda).
\end{equation}
Also \(0\le h_\theta(L_\Lambda)\le D h_\theta(\Lambda)\).
Thus at \(r=s\) the quadratic term comes from the contact and the
fixed coefficient metric contributes at most linearly in \(r\).
This is the vector form of \cite[Theorem~15.1]{AWC2026}.
Under simultaneous substitution \(P(t^k),Q(t^k)\) for \(k\ge1\),
the residue classes of exponents modulo \(k\) give \(k\)
orthogonal copies of the two lattices in the substituted basis.
Both logarithmic theta sizes and the logarithm of the index
are multiplied by \(k\).

\subsection{Characteristic divisors and return operators}

Let \(\mathcal O\) be the ring of integers of a number field and
\(F\) an endomorphism of a finite projective \(\mathcal O\)-module
of constant rank \(h>0\).
The determinant form \(\det(YI-XF)\) cuts out a divisor
\(\mathcal D_F\) on \(\mathbf P^1_{\mathcal O}\). It misses \(X=0\)
and is finite flat of degree \(h\), because in \(u=Y/X\) the defining
equation \(f(u)=\det(uI-F)\) is monic. In \(t=X/Y\) the equation
is the Euler polynomial \(P_F(t)=\det(I-tF)\).
For nonunit determinant the point \(u=0\) in a special fibre can
contribute at \(t=\infty\).

\begin{proposition}\label{geom:resultant}
For another such endomorphism \(G\) write \(g(u)=\det(uI-G)\).
Assume \(f,g\) are coprime over the fraction field and \(r,s\)
are positive integers. The intersection
of \(r\mathcal D_F\) and \(s\mathcal D_G\) has coordinate module
\(\mathcal O[u]/(f^r,g^s)\), with zeroth Fitting ideal
\((\Res_u(f,g)^{rs})\). Its length at the base prime \(\mathfrak p\)
is \(rs\,\ord_{\mathfrak p}\Res_u(f,g)\).
\end{proposition}

\begin{proof}
On the free module \(\mathcal O[u]/(f^r)\) use multiplication by
\(g^s\). It is invertible over the fraction field by coprimality
and thus injective over \(\mathcal O\). Over a splitting field
the determinant is the
product of the values of \(g^s\) on the roots of \(f^r\), counted
with multiplicity, by triangularizing multiplication by \(u\).
It equals the displayed resultant power. The cokernel presentation
gives the Fitting ideal. Elementary divisors over
\(\mathcal O_{\mathfrak p}\) give its length.
\end{proof}

The cellular differential on a boundary circle also gives a
matrix presentation on this chart. Let \(\Lambda_F\) denote
the projective module of \(F\). Introduce a unit parameter \(a\),
set \(R_0=\mathcal O[a^{\pm1}]\), \(S=R_0[u]\), and put
\(V_0=\Lambda_F\otimes_{\mathcal O}R_0\). For \(j\ge1\) define
\[
 B_j(u,a)=uI-aF^j,\qquad
 \mathcal M_j=\coker\big(B_j:V_0[u]\longrightarrow V_0[u]\big).
\]
Where \(F\) and \(t\) are invertible, the differential for
monodromy \(taF^j\) is \(taF^j-I=-tB_j(t^{-1},a)\).
The polynomial presentation extends to \(u=0\) and also makes
sense for an endomorphism of the lattice. At \(a=1\) and \(j=1\)
its determinant is the equation of \(\mathcal D_F\).

Division by the monic matrix \(B_j\) gives a unique constant
remainder. Indeed the leading term of \(B_j z\) has the same
coefficient as that of \(z\) and degree one higher for \(z\ne0\).
This also proves injectivity. Thus \(\mathcal M_j\) is \(V_0\)
as an \(R_0\)-module, with \(u\) acting by \(aF^j\). For any
\(b\in R_0\) the presentation gives the derived restriction
\[
 \mathcal M_j\otimes_S^{\mathbb L}S/(u-b)
    \simeq [V_0\xrightarrow{bI-aF^j}V_0]
\]
in degrees \(-1,0\), since both terms of the resolution are
projective over \(S\).

\begin{proposition}\label{geom:matrixtransfer}
For positive integers \(j,m,n\), put
\[
 H_{j,m}(u,a)=\sum_{i=0}^{m-1}u^{m-1-i}(aF^j)^i .
\]
Then
\[
 \begin{aligned}
 B_{jm}(u^m,a^m)&=B_j(u,a)H_{j,m}(u,a),\\
 H_{j,mn}(u,a)&=H_{j,m}(u,a)H_{jm,n}(u^m,a^m).
 \end{aligned}
\]
There is an exact sequence of \(S\)-modules
\[
 0\longrightarrow\coker H_{j,m}
 \xrightarrow{B_j}\coker B_{jm}(u^m,a^m)
 \longrightarrow\mathcal M_j\longrightarrow0
\]
in which \(\coker H_{j,m}\) is projective of rank \((m-1)h\)
over \(R_0\).
\end{proposition}
\begin{proof}
The first identity follows by telescoping, and the second by
writing each index in the sum for \(mn\) as \(i+mk\) with
\(0\le i<m\), \(0\le k<n\). The map on cokernels induced by \(B_j\) is injective because
\(B_j\) is injective on \(V_0[u]\). Its image is the kernel of
the natural surjection onto \(\mathcal M_j\). Division by \(H_{j,m}\),
whose leading coefficient is the identity, identifies its
cokernel over \(R_0\) with \(V_0^{\oplus(m-1)}\).
\end{proof}

For \(F=I\) and \(a=1\), the matrix \(H_{j,m}\) is the scalar
transfer sum \(1+u+\cdots+u^{m-1}\) times the identity. Modulo
a prime \(p\) the identity
\((X^p-Y^p)/(X-Y)=(X-Y)^{p-1}\) in the polynomial ring gives
\(H_{j,p}=B_j^{p-1}\). Over \(R_0\), substituting \(aF^j\) for
\(u\) in the commuting matrix polynomial \(H_{j,p}\) gives
\(p(aF^j)^{p-1}\).

\subsection{The arithmetic weight of a return}\label{geom:measured}

We now use the scalar lattice in \eqref{geom:contacttheta} to
measure a contact, and a separate operator to measure its coefficient.
The distinction matters because a finite contact group tensored
over \(\Z\) with a complex realization is zero.

For positive integers \(i\ne j\) put
\[
 B_i=\Z[t]/(\Phi_{p^i}),\qquad
 L_{ij}=\Phi_{p^j} B_i,\qquad
 C_p(i,j)=\frac{h_\theta(L_{ij}^*)-h_\theta(L_{ij})}
                 {\sqrt{\varphi(p^i)\varphi(p^j)}} .
\]
Give \(B_i\) its orthonormal monomial basis. By the cyclotomic
resultant formula \cite[Theorem~9, arXiv version]{BHM} and
\eqref{geom:contacttheta},
\[
 C_p(i,j)=(\log p)p^{-|i-j|/2}.
\]
Indeed for \(i<j\) the resultant has absolute value
\(p^{\varphi(p^i)}\), and
\(\varphi(p^j)/\varphi(p^i)=p^{j-i}\). In this special case one
can also evaluate \(\Phi_{p^j}\) at a primitive \(p^i\)-th root.
Each of its \(p\) terms has value one. The requirement \(i,j\ge1\)
is used in the totient ratio.

Let \(A_v\) act on a finite-dimensional complex Euler space \(D_v\)
in the normalization \(L_v(s)=\det(1-q_v^{-s}A_v)^{-1}\).
For a pure coefficient these will be the normalized operator
and Euler kernel in \eqref{fin:normal}. The integral constructions
with \(F\) above apply when a stable lattice is supplied. The
normalization need not preserve that lattice.
For \(k\ge1\) define \(a_v(k)=\Tr(A_v^k\mid D_v)\) and
\(a_v(-k)=\overline{a_v(k)}\). The negative index uses the
conjugate coefficient on the reflected side. We use this convention
for a Hermitian explicit formula. If a different dual coefficient
is specified, its traces must be inserted on that side.

\begin{proposition}\label{geom:decorated}
For \(u,w\in C_c^\infty(\R)\) put
\(H(x)=\int_\R u(y+x)\overline{w(y)}\,dy\).
Choose an integer \(N\) large enough that \(N+d_v n\ge1\) for
every \(n\) for which either test at \(s+n\ell_v\) can be nonzero
for \(0\le s<\ell_v\). Then
\begin{align}
 &d_v\int_0^{\ell_v}\sum_{n\ne m}
       C_p(N+d_v n,N+d_v m)\,a_v(n-m)
       u(s+n\ell_v)\overline{w(s+m\ell_v)}\,ds\notag\\
 &\hspace{25mm}=\ell_v\sum_{k\ge1} q_v^{-k/2}
       \big(a_v(k)H(k\ell_v)+\overline{a_v(k)}H(-k\ell_v)\big).
       \label{geom:prime}
\end{align}
The sum on the left uses the indicated finite sets of indices.
The result is independent of \(N\) and only finitely many places
contribute. On a right half-plane the coefficients on the positive
side are those of \(-L_v'/L_v\) at \(s=1/2+z\) in powers of
\(e^{-\ell_v z}\).
\end{proposition}

\begin{proof}
For \(n\ne m\) the normalized scalar contact is
\[
 d_v C_p(N+d_v n,N+d_v m)=\ell_v q_v^{-|n-m|/2}.
\]
Fix \(k=n-m\) and put \(y=s+m\ell_v\). The translated intervals
partition \(\R\), giving \(H(k\ell_v)\). Compact support bounds
\(|k|\ell_v\), and there are only finitely many prime ideals of
bounded norm. Finally, taking the logarithmic derivative of the
finite determinant gives
\[
 -\frac{L_v'}{L_v}(1/2+z)
  =\ell_v\sum_{k\ge1}a_v(k)q_v^{-k/2}e^{-k\ell_v z}
\]
in its region of absolute convergence.
\end{proof}

For \(A_v=1\) on a line this is
\cite[Proposition~22.4, (77)--(79)]{AWC2026}. With coefficients,
\eqref{geom:prime} pairs the integral contact measurement with a
trace on the supplied Euler space. The winding cover fixes the
spacing \(d_v\) of the two indices. Together with \(\dim D_v\),
the positive power traces determine the characteristic polynomial
by Newton's identities. An integral modification as in
\eqref{geom:matrix} requires a choice of lattice.
Even for unitary \(A_v\), the traces in \eqref{geom:prime} can
vanish or be negative. For example
\(\operatorname{diag}(i,-i)\) has trace zero and its square has
trace \(-2\).

The terms with positive index can also be computed one rational
prime step at a time.
Push a local system with invertible monodromy \(A_v\) along
\(B_v\to B_p\). Transport a basis from the first sheet around the
\(d_v\) sheets in turn. All transitions except the last become
identities, and the last is \(A_v\). Thus one rational prime step
acts by the companion operator \(C_{d_v}(A_v)\) of
Section~\ref{fin:witt}. A power has zero trace unless it returns
each sheet to itself, and
\[
 (\log p)\,p^{-d_v k/2}\Tr\!\left(C_{d_v}(A_v)^{d_vk}\right)
      =\ell_v q_v^{-k/2} a_v(k).
\]
This accounts for the factor \(d_v\) in \eqref{geom:prime}.
Applying \(A_v\) at every step as in \(\sigma_{d_v}\otimes A_v\)
would give \(A_v^{d_v}\) over one full turn.

\section{Realization data at a finite place}\label{fin:source}

A step in the valuation coordinate at \(v\) has length \(\log q_v\)
on the logarithmic norm axis. To weight successive returns, we specify
an operator and the space on which to take traces of its powers.
For an elliptic curve with split multiplicative reduction this
space is a line. For the tensor square of its first cohomology it
has dimension two, as we shall see in Section~\ref{fin:elliptic}.
The full local data explain where the extra eigenvalue comes from.

\subsection{Integral contacts and change of coefficients}

For the cyclic construction of Section~\ref{geom:atlas} recall
that \(R=\mathbb S[\Z]\), \(U_m\) is the cofiber of \(\Phi_m(t)\)
on \(R\), and \(T_{m,n}=U_m\otimes_R U_n\).
For \(p\nmid m\) and \(a\ge1\) the underlying spectrum of
\(T_{m,mp^a}\) is a wedge of \(\varphi(m)\) copies of \(\mathbb S/p\)
\cite[Proposition 3.11]{AWC2026}. At \(v\mid p\) take \(m=q_v-1\)
and \(a=1\). The marking selects a factor of the degree-zero
\(C_m\)-equivariant endomorphism ring of the contact. This factor
is \(k_v\) for odd \(p\) and \(W_2(k_v)\) for \(p=2\)
\cite[Theorems 3.14 and 7.7, Proposition 7.9]{AWC2026}.
We first determine what happens to these diagrams under change
of coefficients.

\begin{proposition}[Transport of the period diagrams]\label{fin:transport}
Let \(\mathcal C\) be a presentable stable symmetric monoidal category
whose tensor product preserves colimits separately in each variable. Write
\(j(X)=X\otimes\mathbf1_{\mathcal C}\) for the action of spectra on
its unit. Then \(j\) preserves the sewing triangles, the cyclic
transfer diagrams and the primitive cofibers. There is a natural
equivalence
\[
 j(T_{m,n})\simeq j(U_m)\otimes_{j(R)}j(U_n).
\]
If there is an exact functor \(b\) from \(\mathcal C\) to \(\Sp\) with a
specified natural equivalence \(bj\simeq\mathrm{id}\), the map
\(\Map_{\Sp}(X,Y)\to\Map_{\mathcal C}(j(X),j(Y))\) of mapping
spectra has a retraction. This also holds in the categories of objects
with an action of a fixed finite group.
\end{proposition}
\begin{proof}
The action of spectra makes \(j\) colimit preserving and symmetric
monoidal. In a stable category the pushout that sews two graphs is
computed on their coefficients by the cofiber of the difference of
the two boundary maps. Applying \(j\) preserves this cofiber and
those defining the \(U_m\). Applying it to the permutations and the
sums of maps defining the transfers preserves their compositions
and homotopies. Finally \(j\) takes each simplicial degree of the
two-sided bar construction to the corresponding degree for the
three images, and commutes with geometric realization. This proves
the assertion about the relative tensor product. Apply \(b\) to
mapping spectra and use \(bj\simeq\mathrm{id}\) to obtain the
retraction. For actions, apply the same functors to diagrams on
the classifying groupoid. The retraction also respects any
specified idempotent summands, by composing on the two sides with
the transported projectors.
\end{proof}

\begin{proposition}[Loss under localization]\label{fin:torsion}
Suppose \(B\) is an exact functor from \(\Sp\) to \(\mathcal C\) and \(p\) acts
invertibly on \(B(\mathbb S)\). Then \(B(T_{m,mp^a})=0\) for
\(p\nmid m\), \(a\ge1\). In particular, none of the nonzero selected
endomorphism factors above maps injectively to endomorphisms of
the image.
\end{proposition}
\begin{proof}
The cofiber of \(p\) on \(B(\mathbb S)\) is zero. Apply exactness
and the finite wedge description. A diagram of spectra with zero
underlying image also has zero image as a diagram.
\end{proof}

This observation applies to \(\Q_\ell\)-linear coefficients for every
\(\ell\), including \(\ell=p\), and to \(\Z_\ell\)-linear coefficients
for \(\ell\ne p\). Accordingly the integral contact and the
characteristic-zero trace used to weight a return will be kept
separately. There is a second restriction on the passage between
them. The angular covers defined by open subgroups of
\(\mathcal O_v^\times\) have abelian deck groups
\cite[\S7]{AWC2026}. They can record unit characters. Arbitrary
nonabelian inertia and a monodromy operator require extra data at
the place.

\subsection{The full local datum}

Write \(W_v\) for the Weil group of \(K_v\), \(I_v\) for inertia,
\(q=q_v=\# k_v\), and \(\Phi\) for a lift of geometric Frobenius.
The norm on \(W_v\) is trivial on \(I_v\) and has
\(|\Phi|_v=q^{-1}\). This convention fixes the direction of every
power of \(q\) in the monodromy calculations below.

\begin{definition}[Finite coefficient datum]\label{fin:wddef}
Over a field of characteristic zero, a local datum consists of a
finite-dimensional space \(V\), a representation \(r\) of \(W_v\)
with open kernel on inertia, and a nilpotent \(N\) satisfying
\[
 r(g)Nr(g)^{-1}=|g|_vN .
\]
Morphisms commute with both structures. Put \(F=r(\Phi)\) and set
\[
 D_v(V)=(\ker N)^{I_v},\quad
 P_v(V,T)=\det(1-TF\mid D_v(V)),\quad
 L_v(V,s)=P_v(V,q^{-s})^{-1}.
\]
For the last expression we fix a complex embedding of the field
generated over $\Q$ by the coefficients of the polynomial.
The space \(D_v(V)\), equipped with its induced Frobenius, will be
called the Euler kernel.
\end{definition}

These are Weil--Deligne data in the convention of
\cite[\S\S8.4, 8.12]{MCDeligneConstants} and
\cite[\S\S2, 7--8]{MCUlmerConductors}. Inertia has finite image
by compactness. Its normality and the relation \(FN=q^{-1}NF\)
make \(D_v(V)\) stable under \(F\). Changing the lift of Frobenius
has no effect on the resulting operator there. At an unramified
place \(r(I_v)=1\) and \(N=0\), so \(D_v(V)=V\).

\begin{definition}[Realizations of a coefficient]\label{fin:package}
A realization coefficient \(M\) of rank \(d\) consists of local data of rank \(d\)
at all finite places, unramified away from a finite set, together
with Betti and de Rham realizations, Hodge filtrations, conjugation
and the specified comparison maps. The characteristic polynomials
at the good places are defined over a common coefficient field.
For calculations involving the full local matrices we choose a
compatible embedding into $\C$ of a field of definition at the
given place. The entries of Frobenius, monodromy and the finite
inertia image generate such a field, finitely generated over $\Q$. A geometric
coefficient includes a model and the maps identifying its
realizations. In particular, for a summand of the cohomology of
a smooth projective variety one specifies the corresponding
algebraic projector. Integral lattices, when used, form part of
the data.

For a pure coefficient of weight \(w\), the Hodge realization has
weight \(w\) and every good Frobenius eigenvalue has modulus
\(q_v^{w/2}\) under the embeddings in use. After this local scalar extension the normalized datum has Weil action \(r_u(g)=|g|_v^{w/2}r(g)\) and monodromy \(N\).
Its Euler operator and factor are
\begin{equation}\label{fin:normal}
 A_v=q_v^{-w/2}F_v\mid D_v(M),\qquad
 L_{u,v}(M,s)=\det(1-q_v^{-s}A_v)^{-1}.
\end{equation}
\end{definition}

The scalar in \eqref{fin:normal} is a positive real number, so a
common field containing all the \(\sqrt{q_v}\) is unnecessary.
Writing \(L_{\mathrm{ar}}\) for the product before normalization
gives \(L_u(M,s)=L_{\mathrm{ar}}(M,s+w/2)\) wherever the Euler
products converge. For a given smooth projective good fibre,
purity of its degree-\(i\) cohomology is
\cite[Th\'eor\`eme (1.6)]{MCDeligneWeilI}. It passes to specified
Frobenius-stable summands. The local computations below use only the realization data.
An automorphic comparison requires matching local factors, as in
Section~\ref{fin:basic}.

\begin{proposition}[Operations on the full data]\label{fin:tensorops}
Finite sums, tensor products, duals, Tate twists and images of
idempotent morphisms preserve local data. For a global coefficient
one uses compatible projectors of common image rank whose good
Frobenius polynomials on the images descend to a common coefficient
field. The formulas on tensor products and duals are
\[
\begin{aligned}
 F_{V\otimes W}&=F_V\otimes F_W,&
 N_{V\otimes W}&=N_V\otimes1+1\otimes N_W,\\
 F_{V^\vee}&=(F_V^{-1})^{\mathsf t},&
 N_{V^\vee}&=-N_V^{\mathsf t}.
\end{aligned}
\]
Normalization on the full spaces commutes with tensor products
and duals, using weights \(w+w'\) and \(-w\), respectively.
A Tate twist \(M(a)\) replaces \(F\) by \(q^{-a}F\) and \(w\) by
\(w-2a\), leaving the normalized action unchanged.
\end{proposition}
\begin{proof}
The two terms of the tensor monodromy commute, are nilpotent and
transform under conjugation by the same character. The dual
monodromy is forced by
\((N^\vee f)(x)+f(Nx)=0\), and transposing the relation in
Definition~\ref{fin:wddef} gives the required conjugation law.
Direct sums and invariant summands satisfy that relation by
restriction. A twist multiplies the Weil action by a scalar
character. The assertions on normalization follow by multiplying
the scalar characters, and Hodge bidegrees add under tensor product.
\end{proof}

\subsection{Cohomological signs and geometric projectors}

Suppose that \(X/K\) is smooth projective and a correspondence
\(p_i\) projecting onto \(H^i(X)\) is given. All correspondences
in the next statement have rational coefficients. Write
\(\Gamma_\sigma\) for the graph action of a permutation of the
factors of \(X^n\), with the action convention chosen consistently
with composition.

\begin{proposition}[Parity of the symmetric projector]\label{fin:parity}
On the summand cut out by \(p_i^{\otimes n}\), the idempotent
\[
 e_{n,i}=\frac1{n!}\sum_{\sigma\in\mathfrak S_n}
                    \operatorname{sgn}(\sigma)^i\Gamma_\sigma
\]
realizes the ordinary symmetric power \(\Sym^n H^i(X)\).
\end{proposition}
\begin{proof}
Under the K\"unneth isomorphism each adjacent geometric interchange
acts by the ordinary flip multiplied by \((-1)^{i^2}\).
The factor \(\operatorname{sgn}(\sigma)^i\) cancels the product
of these signs. The resulting linear operator is the averaging
projector on ordinary tensors. Already on correspondences,
the signed average is idempotent by the group law and commutes
with the common projector on the factors.
\end{proof}

For a curve with a rational point \(o\), the degree-zero and degree-two
projectors are given by \(o\times X\) and \(X\times o\). Subtracting
both from the diagonal gives the degree-one projector. In particular
the construction applies to \(h^1\) of an elliptic curve. All local
determinants in this paper are taken on ordinary vector spaces.
The alternating exponent assigned to \(H^1\) in the zeta function
of a whole variety enters only when cohomological degrees are
combined.

Given geometric coefficients, take the full subcategory of
realization data generated by them and the Tate objects under
the operations of Proposition~\ref{fin:tensorops} and extension
of scalars. In particular any rational idempotent of a symmetric
group acts on tensor powers after the same parity correction.
The signed permutation rule used in Proposition~\ref{fin:parity}
is a group representation, so the corrected idempotent realizes
the corresponding ordinary summand. One may also form bounded
complexes and their mapping cones, retaining the maps on all
realizations.

A polarization of a pure coefficient can specify a duality \(M^\vee\simeq M(w)\)
with symmetry prescribed by the weight. A form constructed from it
can pass to a Poisson quotient only after checking compatibility
with the defining relations. For a mixed object one normalizes each
pure graded piece using its own weight. Distinct weights generally
require different shifts. At a bad place passage to the associated
graded can even change an Euler polynomial, as the monodromy
extension in Section~\ref{fin:defects} shows.

\section{Tensor products and local Euler factors}\label{fin:defects}

There is a natural Frobenius-equivariant inclusion
\[
 D_v(V)\otimes D_v(W)\ \lhook\joinrel\longrightarrow\
 D_v(V\otimes W).
\]
Indeed inertia fixes the subspace on the left, and the two
summands of the tensor monodromy both vanish there. Define the
defect of this inclusion to be the Frobenius module
\[
 \Delta_v(V,W)=
 D_v(V\otimes W)\big/\bigl(D_v(V)\otimes D_v(W)\bigr).
\]
The Euler polynomial therefore factors as
\begin{equation}\label{fin:defect}
 P_v(V\otimes W,T)=
 \det(1-TF_V\otimes F_W\mid D_v(V)\otimes D_v(W))\,
 \det(1-TF\mid\Delta_v(V,W)).
\end{equation}
This follows from a basis adapted to the inclusion. We use the
same notation for the actions induced by \(F\) on subquotients.

\begin{example}[Two causes of a nonzero defect]\label{fin:lost}
A ramified character \(\chi\) of the Weil group and its inverse
have zero Euler kernels and tensor product the trivial character.
One can take an odd residue characteristic and a tamely ramified
quadratic character. This example has \(N=0\).

For a second example take trivial inertia and a basis \(e_0,e_1\)
with \(Ne_1=e_0,\ Ne_0=0\), \(Fe_0=\alpha e_0,\ Fe_1=q\alpha e_1\),
where \(\alpha\ne0\). Give a second basis \(f_0,f_1\) the same
operators with \(\beta\ne0\) in place of \(\alpha\). In the tensor
product the vectors
\[
 e_0\otimes f_0,\qquad e_0\otimes f_1-e_1\otimes f_0
\]
are killed by \(N\), with respective eigenvalues \(\alpha\beta\)
and \(q\alpha\beta\). Only the first belongs to the product of
the two kernels. Here the defect comes from cancellation between
the two summands of the tensor monodromy.
\end{example}

\subsection{The monodromy complex and its alternating determinant}

Euler factors multiply under direct sums. In the category of
full local data this rule does not extend to every short exact
sequence. In the second example let \(\chi_b\) denote the
unramified line with Frobenius \(b\). The sequence
\[
 0\longrightarrow\chi_\alpha\longrightarrow V
 \longrightarrow\chi_{q\alpha}\longrightarrow0
\]
is exact. The Euler polynomial of \(V\) is \(1-\alpha T\), whereas
that of the sum of the two lines is
\((1-\alpha T)(1-q\alpha T)\). Thus the ordinary local factor is
defined multiplicatively on the split Grothendieck group, and
does not descend in general to the exact Grothendieck group.

The obstruction can be located in one other cohomology group.
Put \(U=V^{I_v}\). The relation \(NF=qFN\) makes \(N\) equivariant in the
following complex in degrees zero and one.
\[
 C_N(V)=\big[(U,F)\xrightarrow{\,N\,}(U,qF)\big].
\]
Its degree-zero cohomology is \(D_v(V)\). Write \(B_v(V)\) for its
degree-one cohomology with operator \(F_B\) induced by \(qF\).

\begin{proposition}\label{fin:cokernel}
The complex \(C_N\) takes short exact sequences to degreewise
short exact sequences. Its alternating determinant is
\begin{equation}\label{fin:deriveddet}
 \frac{\det(1-TqF\mid U)}{\det(1-TF\mid U)}
 =\frac{\det(1-TF_B\mid B_v(V))}{\det(1-TF\mid D_v(V))}.
\end{equation}
Consequently the left side is multiplicative in short exact
sequences. Dividing it by the cokernel determinant recovers the
usual local \(L\)-factor at \(T=q^{-s}\).
\end{proposition}
\begin{proof}
Average over a common finite inertia quotient to take invariants
exactly in characteristic zero. The image of \(N\), regarded as
a quotient of the source and as a subspace of the target, has
the same operator in both descriptions. Multiplying determinants
in the kernel and cokernel sequences cancels this image factor.
Exactness term by term gives the remaining assertion.
\end{proof}

For \(V\) in Example~\ref{fin:lost}, \(F_B\) on the cokernel has
eigenvalue \(q^2\alpha\). The alternating determinant is
\((1-q^2\alpha T)/(1-\alpha T)\). More generally the determinant
of a bounded complex of Frobenius spaces is
\(\prod_i\det(1-TF\mid H^i)^{(-1)^{i+1}}\) in this convention.
Virtual differences therefore have signed multiplicities in
logarithmic traces. The positivity statements in
Section~\ref{fin:variance} concern actual coefficients.

\subsection{Special blocks and their tensor products}\label{fin:blocks}

For \(m\ge1\) and \(\alpha\ne0\), let \(\mathrm{Sp}_m(\alpha)\)
have trivial inertia, basis \(e_0,\ldots,e_{m-1}\), and operators
\[
 Fe_i=\alpha q^i e_i,\qquad
 Ne_i=i e_{i-1}\ \ (i\ge1),\qquad Ne_0=0 .
\]
These satisfy \(FN=q^{-1}NF\). Over \(\C\) write
\(S_m=\mathrm{Sp}_m(q^{-(m-1)/2})\).

\begin{theorem}[Tensor blocks and their Euler kernels]\label{fin:blocktensor}
Let \(V=\mathrm{Sp}_m(\alpha)\), \(W=\mathrm{Sp}_n(\beta)\) and
\(r=\min(m,n)\). Then
\begin{align}
 V\otimes W&\simeq\bigoplus_{j=0}^{r-1}
             \mathrm{Sp}_{m+n-1-2j}(\alpha\beta q^j),\label{fin:chains}\\
 P_v(V\otimes W,T)&=\prod_{j=0}^{r-1}(1-\alpha\beta q^jT),\qquad
 \Tr(F^k\mid D_v(V\otimes W))=(\alpha\beta)^k
                  \sum_{j=0}^{r-1}q^{jk}.\label{fin:blockpoly}
\end{align}
The term \(j=0\) in the Euler kernel is \(D_v(V)\otimes D_v(W)\).
In normalized form,
\[
 S_m^\vee\simeq S_m,\qquad
 S_m\otimes S_n\simeq\bigoplus_{j=0}^{r-1} S_{m+n-1-2j}.
\]
\end{theorem}
\begin{proof}
Use polynomials homogeneous of degrees \(m-1,n-1\) in
\((x_1,y_1),(x_2,y_2)\), respectively. The \(i\)-th basis vector
in the first factor is \(x_1^{m-1-i}y_1^i\) and likewise for the
second. On total \(y\)-degree \(k\), Frobenius acts by
\(\alpha\beta q^k\). Define
\[
 X=x_1\partial_{y_1}+x_2\partial_{y_2},\quad
 Y=y_1\partial_{x_1}+y_2\partial_{x_2},\quad H=[X,Y] .
\]
The tensor monodromy is \(X\). Both \(X\) and \(Y\) kill
\(D=x_1y_2-y_1x_2\). For \(0\le j<r\) set
\[
 v_j=D^j x_1^{m-1-j}x_2^{n-1-j},\qquad h_j=m+n-2-2j .
\]
Then \(Xv_j=0\) and \(Hv_j=h_jv_j\).
The relations \([X,Y]=H\), \([H,Y]=-2Y\) give by induction
\[
 XY^a v_j=a(h_j-a+1)Y^{a-1}v_j\qquad(a\ge1).
\]
All \(Y^a v_j\) for \(0\le a\le h_j\) are nonzero.
The next one vanishes because the monomial outside \(D^j\)
has total \(x\)-degree \(h_j\). Multiplying \(Y^a v_j\) by
\((h_j-a)!/h_j!\) gives the defining monodromy coefficients
of a block. Its first eigenvalue is \(\alpha\beta q^j\) and
each application of \(Y\) multiplies the eigenvalue by \(q\).

For independence, work in total \(y\)-degree \(k\). A relation
is a sum of multiples of \(Y^{k-j}v_j\). Applying \(X^{k-j}\)
for the smallest index \(j\) present kills every other term,
and leaves a nonzero multiple of \(v_j\) from that term.
Induction proves independence. The chains have total dimension
\(r(m+n-r)=mn\). Their first vectors give a basis of the kernel,
yielding \eqref{fin:blockpoly} and its specified first term.

For \(S_m^\vee\), reverse the dual basis. The new eigenvalues
are \(q^{i-(m-1)/2}\) and rescaling the monodromy chain restores
the entries \(i\). Finally in \eqref{fin:chains} the first
eigenvalue of the \(j\)-th block for \(S_m\otimes S_n\) is
\(q^{-h_j/2}\), as required.
\end{proof}

For later use an ordinary symmetric power of the two-dimensional
block has the particularly simple form
\begin{equation}\label{fin:symbad}
 \Sym^n\mathrm{Sp}_2(\alpha)=\mathrm{Sp}_{n+1}(\alpha^n),\qquad
 P_v(\Sym^n\mathrm{Sp}_2(\alpha),T)=1-\alpha^nT .
\end{equation}
Indeed \(e_0^{n-i}e_1^i\) has eigenvalue \(\alpha^n q^i\)
and maps under \(N\) to \(i e_0^{n-i+1}e_1^{i-1}\) for \(i>0\).

\subsection{Conductors}

For a finite coefficient datum the Weil--Deligne conductor exponent
is \cite[\S\S4, 7--8]{MCUlmerConductors}
\begin{equation}\label{fin:conductor}
 a_v(r,N)=a_v(r)+\dim V^{I_v}-\dim D_v(V)
         =\dim V-\dim D_v(V)+\operatorname{Sw}_v(r).
\end{equation}
Here \(\operatorname{Sw}_v\) denotes the Swan conductor. In particular
unramified scalar twists do not change \(a_v\). The preceding
computations give
\[
\begin{aligned}
 a_v(\mathrm{Sp}_m(\alpha))&=m-1,\\
 a_v(\mathrm{Sp}_m(\alpha)\otimes\mathrm{Sp}_n(\beta))
       &=mn-\min(m,n),\\
 a_v(\Sym^n\mathrm{Sp}_2(\alpha))&=n .
\end{aligned}
\]
More generally let \(R_m,R'_n\) be Weil representations with finite
inertia image and zero monodromy. For
\(V=\bigoplus_m R_m\otimes S_m\) and
\(W=\bigoplus_n R'_n\otimes S_n\) the kernel dimension in the
tensor conductor is
\begin{equation}\label{fin:dim}
 \dim D_v(V\otimes W)=
 \sum_{m,n}\min(m,n)\dim (R_m\otimes R'_n)^{I_v}.
\end{equation}
Inertia acts only on the \(R\)-factors, and monodromy only on the
special blocks, proving the formula.

For a realization coefficient of rank \(d\) over \(K\), put
\[
 \mathfrak f(M)=\prod_{v\nmid\infty}\mathfrak p_v^{a_v(M)},\qquad
 A(M)=|\Disc K|^d\,\Nm_{K/\Q}\mathfrak f(M).
\]
In the completion with factor \(A(M)^{s/2}\) its logarithmic
derivative contributes \(\frac12\log A(M)\). For a tensor product,
\eqref{fin:dim} shows exactly which invariant dimensions enter
this term. Replacing that dimension by
\(\dim D_v(V)\dim D_v(W)\) would increase the proposed exponent
in \eqref{fin:conductor} by \(\dim\Delta_v(V,W)\), even if the
Swan term were retained correctly.

\section{Cyclic returns and arithmetic base change}\label{fin:witt}

Let \(B\) be a finite-dimensional Frobenius space over a field of
characteristic zero and \(F\) its invertible operator. In the
application \(B=D_v(V)\), and \(F\) can be taken in arithmetic
or normalized coordinates. On the space with basis
\(\{e_i\}_{i\in\Z/L\Z}\), let \(\sigma_L e_i=e_{i+1}\). The deck action
on a coefficient space is \(\sigma_L\otimes1\). The return operator
that also acts by \(F\) at each step is \(\sigma_L\otimes F\).
In particular the \(L\)-th power of the latter is \(1\otimes F^L\).
This allows coefficients with Frobenius of infinite order.

\begin{proposition}[A return of step \(a\)]\label{fin:cycle}
For \(a\in\Z\), let \(g=\gcd(a,L)\), \(d=L/g\). Then
\[
\begin{aligned}
 \det(1-T(\sigma_L^a\otimes F))&=\det(1-T^dF^d)^g,\\
 \Tr((\sigma_L^a\otimes F)^k)&=
  \begin{cases}
   L\Tr(F^k),&d\mid k,\\
   0,&d\nmid k .
  \end{cases}
\end{aligned}
\]
For \(L\mid M\), the two period maps
\[
 p_*e_j=e_{j\bmod L},\qquad
 p^!e_i=\sum_{j\equiv i\bmod L}e_j
\]
tensored with \(1_B\) intertwine the corresponding returns and
satisfy \(p_*p^!=(M/L)\mathrm{id}\) at level \(L\).
\end{proposition}
\begin{proof}
The permutation \(\sigma_L^a\) has \(g\) cycles of length \(d\).
Its \(k\)-th power has \(L\) or zero fixed points according as
\(d\mid k\) or \(d\nmid k\), which gives the trace. Multiplying
the determinants on each cycle gives the stated power, since
the product of \(1-T\zeta F\) over the \(d\)-th roots of unity
is \(1-T^dF^d\). The calculation descends from a splitting field.
Translation by \(a\) carries each fibre of the period map
bijectively to the next indicated fibre, and each has size \(M/L\).
\end{proof}

\subsection{Characteristic series and Witt operators}

For an endomorphism \(F\) write
\[
 Z_F(T)=\det(1-TF)^{-1},\qquad b_k(F)=\Tr(F^k),\qquad
 Z_F(T)=\exp\left(\sum_{k\ge1} b_k(F)\frac{T^k}{k}\right).
\]
The equality follows by triangularization. We use the big Witt convention
in which the ghost coordinates of $Z$ are the coefficients of
$TZ'/Z$. For $Z_F$ these are $b_k(F)$.
Thus direct sum is Witt addition and tensor product is Witt
multiplication, as is seen by adding and multiplying the traces.
For the general theory of Frobenius and Verschiebung with
coefficients see \cite[\S1.3]{MCDKNP}, whose characteristic
polynomial in (2) is $Z_F^{-1}$. Here the logarithmic
derivative determines a series of constant coefficient one, so
all the identities can be checked directly. The \(p\)-typical
coefficient ring \(W(k_v)\) in
\cite[Proposition 3.16 and \S7]{AWC2026} arises instead from
completion of the primitive period object.

Define \(\mathsf F_m(B,F)=(B,F^m)\), and let \(\mathsf V_m(B,F)\)
be \(B^{\oplus m}\) with operator
\[
 C_m(F)(b_0,\ldots,b_{m-1})=(Fb_{m-1},b_0,\ldots,b_{m-2}).
\]
Only the step from the last summand to the first carries \(F\).
The ghost coordinates are
\[
 b_k(\mathsf F_m F)=b_{mk}(F),\qquad
 b_k(\mathsf V_m F)=
 \begin{cases}m b_{k/m}(F),&m\mid k,\\0,&m\nmid k.\end{cases}
\]
Indeed \(C_m(F)^m\) acts by \(F\) on every summand, and the
other residue classes of powers have zero diagonal blocks.
It follows that \(Z_{\mathsf V_m F}(T)=Z_F(T^m)\). If
\(g=\gcd(m,n)\), then on characteristic series
\begin{equation}\label{fin:ghosts}
 \mathsf F_m\mathsf V_n
       =g\,\mathsf V_{n/g}\mathsf F_{m/g},\qquad
 Z_{\sigma_L\otimes F}=Z_{\mathsf V_L\mathsf F_L F}.
\end{equation}
For the first identity both \(k\)-th ghosts vanish unless
\(n/g\mid k\), in which case both equal \(n b_{mk/n}(F)\).
The multiplier \(g\) means repeated Witt addition. For the
second identity both \(k\)-th ghosts equal \(L b_k(F)\) if
\(L\mid k\) and vanish otherwise. When \(F\) is invertible,
the change of variables acting by \(F^j\) on
summand \(j\), \(0\le j<L\), conjugates \(C_L(F^L)\) to
\(\sigma_L\otimes F\).

\subsection{Restriction and induction}

Raising Frobenius to the \(f\)-th power changes the relation with
monodromy to \(F^fN(F^f)^{-1}=q^{-f}N\). This is the desired relation
for residue cardinality \(q^f\). For \(N\ne0\) and \(f>1\) it
precludes keeping the old norm while applying only the matrix power.

\begin{proposition}[Unramified extension]\label{fin:basechange}
Let \(K'_w/K_v\) be unramified of degree \(f\). For a local datum
\(V\) over \(K_v\), restriction has the same Euler kernel with
Frobenius \(F^f\). In particular
\[
 P_w(V|_{W_w},T)=\det(1-TF^f\mid D_v(V)),\qquad
 L_w(V|_{W_w},s)=
 \det(1-q^{-s}(\sigma_f\otimes F)\mid\C^f\otimes D_v(V))^{-1},
\]
where the last expression is written after complex realization.
For a local datum \(V'\) over \(K'_w\), the Euler kernel after
induction to \(K_v\) is \(C_f(F_w)\) on \(D_w(V')^{\oplus f}\),
where \(F_w\) denotes the operator on \(D_w(V')\).
\end{proposition}
\begin{proof}
The inertia subgroups coincide and one may take \(\Phi^f\) as the
lift at \(w\). On inserting \((q^f)^{-s}\) for \(T\) the first
claim gives the second by Proposition~\ref{fin:cycle}. For induction,
write the induced module using representatives
\(1,\Phi,\ldots,\Phi^{f-1}\). On \(\Phi^j\otimes V'\) the induced
monodromy is \(q^jN'\), since
\[
 N(g\otimes v)=|g|_v^{-1}g\otimes N'v .
\]
Indeed \(|h|_v=|h|_w\) for \(h\in W_w\), so
\(|h|_v^{-1}r'(h)N'=N'r'(h)\). This makes the formula independent
of the choice of coset representative.
Inertia acts through its conjugate action on each summand, so the
invariant kernels there are copies of \(D_w(V')\). The action of
\(\Phi\) shifts them and acts by \(\Phi^f\) at the last step.
\end{proof}

The same calculation works with the full normalized actions, since
\((q^{-w_0/2}F)^f=(q^f)^{-w_0/2}F^f\) for an arithmetic weight
\(w_0\). Induction after restriction gives the second operator in
\eqref{fin:ghosts} with \(L=f\). In a ramified extension restriction
must be applied to the full representation. For example, a
ramified quadratic character becomes trivial over its defining
extension and its kernel dimension increases from zero to one.

\begin{proposition}[Induction with ramification]\label{fin:ramind}
For an arbitrary finite extension \(K'_w/K_v\) of residue degree
\(f\) and a local datum \(V'\) over \(K'_w\), induction still
gives the Frobenius module
\[
 D_v(\operatorname{Ind}_{W_w}^{W_v} V')
    \simeq \mathsf V_f(D_w(V'),F_w).
\]
In particular \(P_v(\operatorname{Ind}V',T)=P_w(V',T^f)\).
\end{proposition}
\begin{proof}
Choose compatible local separable closures with \(W_w\subset W_v\).
Since each scalar \(|g|_v^{-1}\) in the formula for induced
monodromy is nonzero, \(\ker N_{\rm ind}=\operatorname{Ind}\ker N'\).
One can therefore apply the usual calculation of inertia
invariants of an induced Weil representation
\cite[proof of Proposition~3.8(ii) and Lemma~3.9, pp.~530--531]{MCDeligneConstants}.
We spell it out to identify the return operator.

Under the valuation homomorphism \(W_v\to\Z\) taking \(\Phi\)
to one, the image of \(W_w\) is \(f\Z\). Also
\(W_w\cap I_v=I_w\). The \(I_v\)-orbits on \(W_v/W_w\)
therefore have representatives \(\Phi^j W_w\) for \(0\le j<f\).
In the summand over the first orbit an invariant vector is
uniquely specified by its component at \(W_w\), which must lie
in \((V')^{I_w}\). Conversely transport that component by inertia
to all cosets of the orbit. The stabilizer condition guarantees
independence of the transporting element. The formula for induced
monodromy above shows that the invariant vector is killed by
monodromy exactly when its initial component lies in \(D_w(V')\).

Translation by \(\Phi\) identifies the invariant kernels on
successive orbits, since \(NF=qFN\) on the induced module.
For the return to the first orbit, write \(\Phi^f=i\Phi_w\)
with \(i\in I_v\) and \(\Phi_w\in W_w\) lifting geometric
Frobenius at \(w\). On the invariant vectors \(i\) acts trivially,
and \(\Phi_w\) fixes the initial coset and acts on its component
by \(F_w\). This gives the claimed companion operator.
\end{proof}

For a finite extension of number fields \(K'/K\), apply this
calculation to each \(w\mid v\). Write \(f_w=[k_w:k_v]\) and
let \(A_w\) be the normalized Euler operator of a pure coefficient
over \(K'\). Denote by \(A_v^{\rm ind}\) the normalized Euler
operator of the direct sum of the induced local data at \(v\).
Since \(q_w=q_v^{f_w}\), normalization commutes with induction.
The companion operators and their traces give
\begin{align*}
 \det(1-TA_v^{\rm ind})
   &=\prod_{w\mid v}\det(1-T^{f_w}A_w),\\
 \Tr\big((A_v^{\rm ind})^n\big)
   &=\sum_{\substack{w\mid v\\ f_w\mid n}}
                 f_w\Tr(A_w^{n/f_w})\qquad(n\ge1).
\end{align*}
In the summand with \(n=f_w k\), we have
\[
 n\ell_v=k\ell_w,\qquad nd_v=kd_w,\qquad
 f_w\ell_v q_v^{-n/2}=\ell_w q_w^{-k/2}.
\]
Indeed \(\ell_w=f_w\ell_v\) and \(d_w=f_wd_v\).
Thus the return time, the displacement modulo every period \(L\),
and the weight of the contact in Proposition~\ref{geom:decorated}
agree term by term after induction.

\section{Local Schwartz functions in the valuation coordinate}\label{fin:basic}

A return matrix \(A\) supplies two different sequences. The first
occurs in the Euler factor and the second occurs in the explicit
formula. Recovering one from the other also identifies the
coefficient in the local Schwartz space.

\subsection{Valuation recurrences}

For an endomorphism \(A\) of dimension \(d\) define
\[
 P_A(T)=\det(1-TA)=\sum_{j=0}^d(-1)^j e_j(A)T^j,\qquad
 H_A(T)=P_A(T)^{-1}=\sum_{m\ge0}h_m(A)T^m .
\]
Thus \(e_j(A)=\Tr(\bigwedge^j A)\). Retain \(b_k(A)=\Tr(A^k)\)
for \(k\ge1\).

\begin{theorem}[Recurrence for the shell values]\label{fin:recurrence}
We have \(h_0=1\), \(h_m(A)=\Tr(\Sym^m A)\), and for \(m\ge1\)
\begin{align}
 h_m&=\sum_{j=1}^{\min(d,m)}(-1)^{j+1}e_j(A)h_{m-j},\label{fin:homrec}\\
 m h_m&=\sum_{k=1}^m b_k(A)h_{m-k},\qquad
 b_m(A)=m h_m-\sum_{k=1}^{m-1}b_k(A)h_{m-k}.\label{fin:logrec}
\end{align}
\end{theorem}
\begin{proof}
Triangularize \(A\) over a splitting field with diagonal entries
\(\alpha_i\). The diagonal entries in degree \(m\) of the symmetric
algebra are the monomials \(\prod_i\alpha_i^{a_i}\) with
\(\sum_i a_i=m\). Their generating series is
\(\prod_i(1-\alpha_iT)^{-1}\), which proves the trace formula
without a semisimplicity assumption. Comparing coefficients in
\(P_A H_A=1\) proves \eqref{fin:homrec}. The logarithmic derivative
\(TH'_A/H_A=\sum_{k\ge1}b_k(A)T^k\) gives \eqref{fin:logrec}.
\end{proof}

Set \(h_m=0\) for \(m<0\) and let \((\mathsf s h)_m=h_{m-1}\).
Then \(P_A(\mathsf s)h=\delta_0\), including the boundary value
at zero. For \(d\ge1\) let \(\mathcal C_A\) be the matrix with first
row \(\bigl((-1)^{j+1}e_j(A)\bigr)_{j=1}^d\), ones on the
subdiagonal and all other entries zero. The recurrence reads
\[
 (h_m,h_{m-1},\ldots,h_{m-d+1})^{\mathsf t}
        =\mathcal C_A^m(1,0,\ldots,0)^{\mathsf t}\qquad(m\ge0).
\]
For an invertible \(A\) of positive dimension, partial fractions
express \(h_m\) as a sum of \(\alpha^m\) times polynomials in \(m\)
of degree less than the multiplicity of the eigenvalue \(\alpha\).
An empty Euler kernel gives simply \(h=\delta_0\). In each case the
recurrence determines the valuation sequence from the polynomial.
It cannot recover the inertia or the full monodromy of the
coefficient.

\subsection{The basic function at an unramified place}

Let \(\pi\) be an irreducible admissible representation of
\(\mathrm{GL}_d(K_v)\). Put \(U=\mathcal O_v^\times\), fix a
uniformizer \(\varpi\), and give \(U\) mass one in \(d^\times x\).
Use the local \(\pi\)-Schwartz space \(\cS_\pi(K_v^\times)\) of
\cite[Definition 3.3]{ArchJL2023}. Its elements are linear
combinations of integrals along determinant fibres of the product
of a matrix coefficient of \(\pi\) and a function
\(g\mapsto|\det g|^{d/2}f(g)\) with \(f\) Bruhat--Schwartz on
the space of matrices. Write
\[
 \mathcal Z(s,\phi,\chi)=
     \int_{K_v^\times}\phi(x)\chi(x)|x|^{s-1/2}\,d^\times x .
\]

Suppose \(\pi\) is unramified and has local factor
\(L(s,\pi)=\det(1-q^{-s}A)^{-1}\). Let \(\phi_\pi^0\) be its
basic function with the spherical normalization of
\cite[Theorem 3.4(3)]{ArchJL2023}.

\begin{proposition}\label{fin:jlbasic}
For \(u\in U\) one has
\begin{equation}\label{fin:basicvalues}
 \phi_\pi^0(\varpi^m u)=
 \begin{cases}
    q^{-m/2}h_m(A),&m\ge0,\\
    0,&m<0 .
 \end{cases}
\end{equation}
\end{proposition}
\begin{proof}
The spherical data make the basic function invariant under \(U\).
Its zeta integral with trivial character equals \(L(s,\pi)\) by
\cite[Theorem 3.4(1),(3)]{ArchJL2023}. In the half-plane of
absolute convergence the integral is the Laurent series
\[
 \sum_{m\in\Z}\phi_\pi^0(\varpi^m)q^{-m(s-1/2)} .
\]
Comparison with the power series for \(H_A(q^{-s})\) gives the
assertion by uniqueness of Laurent coefficients.
\end{proof}

At ramified places one must specify local test data and use
the corresponding zeta integrals. For a twist by \(\chi\) this
requires the Euler factor of the full twisted datum. For example,
a ramified character of \(\mathrm{GL}_1\) has zero Euler kernel,
but its inverse twist has a one-dimensional Euler kernel.

\subsection{The two coefficient sequences}

For \(A=1\) the function in \eqref{fin:basicvalues} with trivial
unit character is \(|x|^{1/2}\mathbf1_{\mathcal O_v}(x)\) on
\(K_v^\times\). Removing the centering factor recovers the ball
and its valuation translates in \cite[Proposition 9.2]{AWC2026}.
For a general \(A\) equation \eqref{fin:logrec} converts its
shell coefficients into the coefficients
\[
 -\frac{d}{ds}\log H_A(q^{-s})
    =(\log q)\sum_{k\ge1} b_k(A)q^{-ks}.
\]
For example, in rank two with \(\det A=1\) and \(t=\Tr A\),
\[
 h_1=b_1=t,\qquad h_2=t^2-1,\qquad b_2=t^2-2.
\]
For \(A=A_v(M)\) the shell of index \(m\) uses
\(\Sym^m D_v(M)\). To compute the Euler kernel of the different
coefficient \(\Sym^m M\), the symmetric projector acts before
taking \(D_v\). These procedures can already differ for the square
of a ramified quadratic character.

There is a related restriction at the global level. Equip an
idele-class representation \(Q\) with a finite-dimensional tensor factor \(B\)
carrying the trivial action. Whenever the integrated operator has
an additive trace,
\[
 \Tr(\rho(f)\otimes1_B\mid Q\otimes B)
       =(\dim B)\Tr(\rho(f)\mid Q)
\]
by taking a basis of \(B\). Such an extension would give a constant
multiple of each scalar coefficient. Formula \eqref{fin:basicvalues}
changes the basic function at each unramified place where the
Euler polynomial changes.

\section{Inertia and monodromy in a tensor square}\label{fin:variance}

At a good place the trace of a Frobenius power on a
normalized pure coefficient tensored with its dual is the squared
modulus of the corresponding trace on the coefficient.
At a ramified place we compute the correction as a sum of two
terms, one from inertia and one from monodromy.

\begin{definition}[Tempered block presentation]\label{fin:tempered}\label{mc:tempered}
A normalized complex local datum has a tempered block presentation
if it is isomorphic to a finite sum
\[
 V=\bigoplus_{m\ge1}R_m\otimes S_m,\qquad
 S_m=\mathrm{Sp}_m(q^{-(m-1)/2}),
\]
where each \(R_m\) has zero monodromy, finite inertia image and
a positive definite Hermitian form preserved by the Weil group.
\end{definition}

Direct sums, duals and tensor products preserve this condition
by Theorem~\ref{fin:blocktensor}. At a bad place this is an
additional hypothesis on the full local datum.

For comparison, positive semidefiniteness of the matrices of
logarithmic Rankin--Selberg coefficients for families of unitary
cuspidal automorphic representations, including at ramified places,
is established in \cite[Lemma 4.6 and Appendix A]{finPT2026}.
When those local factors match the tensor factors here, adjoining
the trivial representation and taking the Schur complement also
gives positivity after subtracting the product of the separate
traces. The following calculation on Weil--Deligne data exhibits
the two contributions to that difference.

\subsection{The two terms in the difference}

Take \(V_1,\ldots,V_h\) with presentations as above, using the
indices \(a,m\) for the factors \(R_{a,m}\). Let \(G\) be the
image of inertia on their direct sum, and denote the corresponding
inertia and Frobenius actions by \(r_{a,m}(g)\) and \(F_{a,m}\).
Write \(\mathbb E_G\) for the uniform average on \(G\).
For \(k\ge1\) put \(t=q^{-k/2}\) and define the functions
\[
 u_{a,j}(g)=\sum_{m>j}t^{m-1-j}
                      \Tr(F_{a,m}^k r_{a,m}(g)),\qquad j\ge0 .
\]
The dependence of \(u_{a,j}\) on \(k\) will be implicit. Set
\[
 b_a(k)=\Tr(F^k\mid D_v(V_a)),\qquad
 K_{ab}(k)=\Tr(F^k\mid D_v(V_a\otimes V_b^\vee)),\qquad
 C_{ab}(k)=\Tr(F^k\mid \Delta_v(V_a,V_b^\vee)).
\]

\begin{theorem}[Trace of the tensor defect]\label{fin:rspositive}\label{mc:rspositive}
For every \(k\ge1\),
\begin{align}
 b_a(k)&=\mathbb E_G u_{a,0},\qquad
 K_{ab}(k)=\mathbb E_G\sum_{j\ge0}u_{a,j}\overline{u_{b,j}},
 \label{fin:gram}\\
 C_{ab}(k)&=K_{ab}(k)-b_a(k)\overline{b_b(k)}\notag\\
 &=\mathbb E_G\big[(u_{a,0}-b_a(k))\overline{(u_{b,0}-b_b(k))}\big]
       +\mathbb E_G\sum_{j\ge1}u_{a,j}\overline{u_{b,j}} .
 \label{fin:cov}
\end{align}
Both \(K(k)\) and \(C(k)\) are positive semidefinite. For a single
coefficient the two terms in \eqref{fin:cov} are the variance on
inertia and a sum of squares from the additional monodromy kernels.
\end{theorem}
\begin{proof}
In \(D_v(V_a)\) the block of length \(m\) contributes \(R_{a,m}^G\)
with operator \(q^{-(m-1)/2}F_{a,m}\). Averaging over inertia
projects onto the invariants. Frobenius normalizes the image of
inertia, so this projection commutes with Frobenius. Taking the
trace gives the first equality in \eqref{fin:gram}.

Since \(S_n^\vee\simeq S_n\), the \((m,n)\)-term in the full
tensor kernel is
\[
 (R_{a,m}\otimes R_{b,n}^\vee)^G\otimes\ker N_{S_m\otimes S_n}.
\]
For the first factor the trace of the \(k\)-th power is
\[
 \mathbb E_G\left[
 \Tr(F_{a,m}^k r_{a,m}(g))\,
 \overline{\Tr(F_{b,n}^k r_{b,n}(g))}\right].
\]
Indeed, if \(B=F_{b,n}^k r_{b,n}(g)\), the corresponding product
on the contragredient is \((B^{-1})^{\mathsf t}\). Its trace is
\(\overline{\Tr B}\) by unitarity, even if Frobenius and the
inertia element do not commute. For the second factor
\eqref{fin:blockpoly} gives
\(\sum_{0\le j<\min(m,n)}t^{m-1-j}t^{n-1-j}\).
Multiplying, summing over \(m,n\) and grouping by \(j\) gives
the second equality in \eqref{fin:gram}.

The trace for \(D_v(V_b^\vee)\) is \(\overline{b_b(k)}\) by the
same calculation with the real kernel eigenvalues of \(S_n^\vee\).
Subtract the trace on the tensor of the two separate kernels and
expand the \(j=0\) term about its mean. This yields \eqref{fin:cov}.
Each displayed average of products is a Gram matrix.
\end{proof}

\begin{corollary}[Nonnegative local coefficients]\label{fin:rscoeff}
For a single coefficient \(V\) as in Theorem~\ref{fin:rspositive},
the reciprocal determinants for \(D_v(V\otimes V^\vee)\) and
\(\Delta_v(V,V^\vee)\) have nonnegative real Taylor coefficients
at zero.
\end{corollary}
\begin{proof}
For either Frobenius module the power traces \(c_k\) are
nonnegative by \eqref{fin:gram} and \eqref{fin:cov}. The reciprocal
determinant equals \(\exp(\sum_{k\ge1}c_k T^k/k)\), whose
coefficients are sums of products of nonnegative real numbers.
For the matrix version of this exponentiation argument see
\cite[Lemma 4.5]{finPT2026}.
\end{proof}

For instance, \(V=S_2\) has trivial inertia. Taking \(R_2=\C\)
with trivial action gives \(u_0=q^{-k/2}\), \(u_1=1\), and
\(u_j=0\) for \(j\ge2\). Thus
\[
 \Tr(F^k\mid D_v(V\otimes V^\vee))=1+q^{-k},\qquad
 \Tr(F^k\mid\Delta_v(V,V^\vee))=1 .
\]
The extra contribution comes entirely from the second summand
of \eqref{fin:cov}.

\subsection{A diagonal in the winding coordinate}

At a good place we can also index a Gram matrix by the turns
of the winding coordinate. For a semisimple normalized pure Frobenius \(U\) and
\(0<r<1\) the kernel
\[
 H_{ij}=r^{|i-j|}\Tr(U^{j-i}),\qquad i,j\in\Z ,
\]
has positive semidefinite finite principal submatrices. Indeed,
the circle measure with density
\[
 \frac{1-r^2}{1-2r\cos\theta+r^2}
        =\sum_{k\in\Z}r^{|k|}e^{ik\theta}
\]
relative to \(d\theta/(2\pi)\) has \(k\)-th moment \(r^{|k|}\).
Rotate this measure by each eigenvalue of \(U\) and sum the
measures. Then \(H\) is the Gram matrix of the monomials, with
diagonal \(\dim U\). Deleting the diagonal need not preserve a
sign. For \(U=1\) and indices \(0,1\) the remaining eigenvalues
are \(r,-r\). In particular a global formula with a subtraction
of the diagonal needs an estimate for the other terms.

\section{Symmetric powers of a non-CM elliptic curve}\label{fin:elliptic}

Consider the elliptic curve \(E\) over \(\Q\) given by
\[
 y^2+y=x^3-x^2-10x-20 .
\]
The Weierstrass invariants are
\[
 c_4=496,\quad c_6=20008,\quad \Delta=-11^5,\qquad
 j=-496^3/11^5 .
\]
The rational \(j\)-invariant is nonintegral, excluding complex
multiplication by \cite[Cor.~22.6]{SuthCM}.
The equation is minimal since every discriminant valuation is
less than twelve. It has good reduction away from \(11\) and
multiplicative reduction there, as \(c_4\) is an \(11\)-adic unit
\cite[Chapter VII, Proposition 5.1]{MCSilvermanAEC}.
In the coordinates \(Y=2y+1,\ X=x-5\) the reduction at \(11\) is
\(Y^2=X^2+4X^3\). Its tangents \(Y=\pm X\) at the node are
rational over \(\F_{11}\), so the reduction is split.

For \(p\ne11\) put \(a_p=p+1-\#E(\F_p)\). Arithmetic Frobenius
on the rational Tate module for \(\ell\ne p\) has characteristic
polynomial \(X^2-a_p X+p\), with roots \(\alpha_p,\beta_p\) of
modulus \(\sqrt p\)
\cite[Chapter V, Theorem 1.1 and Theorem 2.3.1 with its proof]{MCSilvermanAEC}.
For the passage from the generic fibre to the special fibre,
reduction is equivariant and injective on \(\ell^r\)-torsion over
each finite extension by \cite[Chapter VII, Proposition 3.1(b)]{MCSilvermanAEC}.
Over algebraic closures both groups have \(\ell^{2r}\) elements.
Passing to the inverse limit identifies the Tate modules.
Passing to the dual and inverting Frobenius gives the same
eigenvalues for geometric Frobenius on first cohomology.
Counting the affine solutions and adding the point at infinity gives
\[
 \begin{array}{c|rrrrrrr}
 p&2&3&5&7&13&17&19\\ \hline
 \#E(\F_p)&5&5&5&10&10&20&20\\
 a_p&-2&-1&1&-2&4&-2&0
 \end{array}
\]
For odd primes the count is equivalently \(p+1\) plus the sum
of the Legendre symbols of \(1+4(x^3-x^2-10x-20)\) over \(x\).

\subsection{Local monodromy and the completed functions}

At \(11\), Tate uniformization
\cite[Appendix C, \S14, pp.~444--445, including Theorem 14.1]{MCSilvermanAEC} gives a parameter
\(q_E\) of valuation \(-v_{11}(j)=5\). For \(\ell\ne11\)
one has the exact sequence of rational Tate modules
\[
 0\longrightarrow\Q_\ell(1)\longrightarrow V_\ell(E)
              \longrightarrow\Q_\ell\longrightarrow0 .
\]
Indeed the roots of unity and compatible \(\ell\)-power roots of
\(q_E\) give the two generators in the uniformization. The unit
part of \(q_E\) admits compatible roots over the maximal unramified
extension by Hensel lifting. Roots of \(11\) yield the tame
\(\ell\)-adic character on inertia, since \(X^{\ell^a}-11\)
is Eisenstein at every unramified level and the roots of unity are
unramified. Thus the extension cocycle on inertia is five times
that character, nonzero also for \(\ell=5\). The monodromy has
rank one, with trivial residual Weil inertia.
Dualizing gives geometric Frobenius \(1\) on the subspace and
\(11\) on the quotient. These eigenvalues are distinct, and
rescaling the chain gives \(\mathrm{Sp}_2(1)\) on \(H^1\).
Consequently
\[
 L_u(E,s)=(1-11^{-s-1/2})^{-1}
     \prod_{p\ne11}(1-a_p p^{-s-1/2}+p^{-2s})^{-1}.
\]

\begin{proposition}\label{fin:ellsym}
Let \(M_n=\Sym^n h^1(E)\), \(n\ge1\), using the ordinary
symmetric power of realizations. It has rank \(n+1\), weight
\(n\), conductor \(11^n\) and arithmetic Euler polynomials
\[
 P_p(M_n,T)=
 \begin{cases}
   \displaystyle\prod_{j=0}^n(1-\alpha_p^{n-j}\beta_p^jT),&p\ne11,\\
   1-T,&p=11 .
 \end{cases}
\]
Its normalized local datum at \(11\) is \(S_{n+1}\).
\end{proposition}
\begin{proof}
Use Proposition~\ref{fin:parity} on the \(n\)-fold product of
the curve and the rational point at infinity. The monomial basis
of the symmetric power gives the stated rank and good eigenvalues.
Their moduli are \(p^{n/2}\). At \(11\), \eqref{fin:symbad}
gives \(\mathrm{Sp}_{n+1}(1)\) before normalization. The conductor
exponent in \eqref{fin:conductor} is \(n\) and ramification is
absent elsewhere.
\end{proof}

The Hodge types are \((n-j,j)\) for \(0\le j\le n\), each once.
Use \(\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)\) and
\(\Gamma_\C(s)=\Gamma_\R(s)\Gamma_\R(s+1)\).
Pairing the types by the real rule \eqref{arch:R} gives
\begin{align*}
 \Gamma_\infty(M_{2r+1},s)&=
          \prod_{j=0}^r\Gamma_\C(s+r+\tfrac12-j),\\
 \Gamma_\infty(M_{2r},s)&=
          \Gamma_\R(s+\epsilon_r)
          \prod_{j=0}^{r-1}\Gamma_\C(s+r-j)
                  \qquad(r\ge1),\quad
          \epsilon_r\in\{0,1\},\quad \epsilon_r\equiv r\bmod 2 .
\end{align*}
Indeed the middle monomial for \(n=2r\) is fixed by the interchange
of a pair of basis vectors of types \((1,0),(0,1)\). Comparing its
eigenvalue \(+1\) with \((-1)^r\) gives the indicated parity.
With these conventions the completion is
\[
 \Lambda_n(s)=11^{ns/2}\Gamma_\infty(M_n,s)
    (1-11^{-s-n/2})^{-1}
    \prod_{p\ne11}\prod_{j=0}^n
       (1-\alpha_p^{n-j}\beta_p^j p^{-n/2-s})^{-1}.
\]
The distance from the central line to the nearest gamma pole is
\(1\) for odd \(n\), \(3/2\) for \(n\equiv2\bmod 4\), and \(1/2\)
for \(4\mid n\). In particular the symmetric open strip of this
half-width contains \(0<\Re s<1\).

The global analytic realization in this example follows from
modularity \cite[Theorem A]{MCBCDT} and the cuspidal symmetric
power lifts of \cite[Theorem A]{MCNewtonThorneII}. For \(n\ge2\)
see also \cite[Corollary B]{MCNewtonThorneII} for the entire
continuation of the elliptic curve symmetric power \(L\)-function.
For the extension of the lifting theorem to non-CM Hilbert
modular forms of weights at least two, see
\cite[Theorem A]{MCNewtonThorneHilbert}.

\subsection{The determinant and the trace-zero summand}

The ordinary tensor square of \(H^1(E)\) splits as its symmetric
square and the determinant \(\mathbf1(-1)\). The two arithmetic
eigenvalues on its Euler kernel at \(11\) are \(1,11\).
Thus the Euler polynomial is \((1-T)(1-11T)\), the conductor
exponent is \(4-2=2\), and the normalized eigenvalues are
\(11^{-1},1\). The second eigenvalue belongs to the determinant.
In every rank the normalized tensor of \(M_n\) with its dual
has, at \(11\), full and defect traces
\[
 \sum_{j=0}^n11^{-jk},\qquad
 \sum_{j=0}^{n-1}11^{-jk}\qquad(k\ge1)
\]
by Theorem~\ref{fin:rspositive} and the single-block calculation.
The product of the two separate traces is \(11^{-nk}\).
The eigenvalue \(1\) on the defect contributes a pole of the
normalized local factor at \(s=0\).

At a good place the corresponding tensor with the dual is an
endomorphism space. The identity gives a trivial summand. Its
trace-zero complement can have negative trace. For example
\(a_{19}=0\) for \(E\), so the normalized eigenvalues on \(H^1\)
are \(i,-i\). For odd \(n\) the trace on \(M_n\) then vanishes
by pairing opposite monomials. The first trace on its endomorphism
space is zero and the trace on the complement is \(-1\). The sign in
Theorem~\ref{fin:rspositive} concerns the full tensor.

\subsection{Polarizations and invariant metrics}

\begin{proposition}\label{fin:hodge}
For a non-CM elliptic curve over \(\Q\), no rational Hodge
endomorphism of its first Betti cohomology has characteristic
polynomial \(X^2-a_pX+p\) at a good prime \(p\).
\end{proposition}
\begin{proof}
Dualize to the weight \(-1\) Hodge structure on rational homology.
Write \(E(\C)=\C/\Lambda\). A rational Hodge endomorphism extends
over \(\R\) to a map commuting with the complex structure, hence
is multiplication by a complex number preserving
\(\Lambda\otimes\Q\). Multiplication by a suitable positive integer
makes it preserve \(\Lambda\). It then defines an endomorphism of
the elliptic curve by the analytic description in
\cite[Chapter VI, Theorem 5.3]{MCSilvermanAEC}.
The rational endomorphism algebra in the non-CM case is \(\Q\).
A rational scalar has square determinant in dimension two, whereas
\(p\) is not a square in \(\Q\).
\end{proof}

There is a separate question about positive metrics after passage
to \(\C\). Each semisimple normalized good Frobenius preserves a
positive definite Hermitian metric obtained by making its eigenbasis orthonormal.
To see the limitation of that construction, take \(r>1\) and
\[
 A=\begin{pmatrix}0&-r\\r^{-1}&0\end{pmatrix},\qquad
 B=\begin{pmatrix}0&-r^{-1}\\r&0\end{pmatrix}.
\]
Both preserve the standard alternating form and square to \(-I\).
Their respective invariant positive metrics include
\(\operatorname{diag}(r^{-1},r)\) and
\(\operatorname{diag}(r,r^{-1})\). No positive definite metric
can be invariant under both, since \(AB\) has eigenvalues
\(-r^2,-r^{-2}\). Thus the alternating form and the spectra of individual
operators do not suffice to produce a common invariant metric.

\subsection{The mean of the prime-square terms}

For a good prime of a non-CM elliptic curve over \(\Q\), let
\(U_p\) be the conjugacy class in \(\mathrm{SU}(2)\) with
eigenvalues \(\alpha_p/\sqrt p,\beta_p/\sqrt p\).
Write \(V_n=\Sym^n\C^2\) and let \(\chi_n\) be its character.
For probability Haar measure on this group one has
\begin{equation}\label{fin:fs}
 \int|\chi_n(g)|^2\,dg=1,\qquad
 \int\chi_n(g)^2\,dg=1,\qquad
 \int\chi_n(g^2)\,dg=(-1)^n .
\end{equation}
Indeed the weights \(n,n-2,\ldots,-n\) have multiplicity one,
and raising and lowering connect every pair of successive weights.
This proves irreducibility. The invariant alternating form on
\(\C^2\), tensored \(n\) times and restricted to symmetric tensors,
pairs opposite weights nontrivially and has symmetry \((-1)^n\).
Thus each of \(V_n\otimes\overline{V_n}\) and \(V_n\otimes V_n\)
has a one-dimensional invariant space by Schur's lemma. Haar
averaging proves the first two assertions. For the last, insert
the flip \(\tau\) in the second average, using
\(\Tr((B\otimes B)\tau)=\Tr(B^2)\). The flip acts on the invariant
line by the indicated symmetry.

\begin{corollary}\label{fin:profiles}
For fixed \(n\ge0\) and \(h\in C_c^\infty(\R)\), as \(T\to\infty\),
the sums over good primes satisfy
\begin{align*}
 \sum_p\frac{\log p}{p}\chi_n(U_p^2)h(2\log p-T)
    &\longrightarrow \frac{(-1)^n}{2}\int_\R h(x)\,dx,\\
 \sum_p\frac{(\log p)^2}{p}|\chi_n(U_p)|^2 |h(\log p-T)|^2
    &= T\|h\|_2^2+o(T).
\end{align*}
\end{corollary}
\begin{proof}
The coordinate $\tfrac12\Tr g$ identifies conjugacy classes in
$\mathrm{SU}(2)$ with $[-1,1]$. In the unit three-sphere model
it is the first real coordinate, whose distribution under Haar
probability is $2\pi^{-1}\sqrt{1-x^2}\,dx$.
For a fixed continuous class function \(f\) with Haar mean \(\mu\),
Sato--Tate \cite[Cor.~8.9, p.~96]{BLGHT2011} and the prime number
theorem give
\(\sum_{p\le x}f(U_p)=\mu\operatorname{Li}(x)+o(x/\log x)\).
For the first sum the weight is supported in a fixed multiplicative
interval about \(X=e^{T/2}\), and its derivative is
\(O_h((\log X)/X^2)\). Partial summation gives an error \(o(1)\)
and principal integral
\(\mu\int h(2\log x-T)\,dx/x\).
For the second sum take \(X=e^T\). The derivative bound becomes
\(O_h((\log X)^2/X^2)\), the error is \(o(T)\), and the integral
is \(\mu\int(T+t)|h(t)|^2\,dt\). Apply \eqref{fin:fs}.
\end{proof}

For odd \(n\), the prime-square coefficient in the logarithmic
derivative therefore has negative mean, while the Hermitian
square has mean one. The two averages concern fixed profiles.
Neither estimates correlations between distinct primes, which
enter a global quadratic form.

\section{Hodge realizations and the archimedean factors}\label{arch:hod}
Let $v$ be an infinite place. A pure realization of integral weight $w$
has a Betti space, a filtered de Rham space, a comparison isomorphism and a
decomposition $H_{\C}=\bigoplus_{p+q=w}H^{p,q}$. At a real place retain the
involution $F_\infty$ interchanging $H^{p,q}$ and $H^{q,p}$. Write
$h^{p,q}=\dim H^{p,q}$ and, on the diagonal, put
\[
 h^{p,\pm}=\dim\ker(F_\infty\mp(-1)^p\mid H^{p,p}).
\]
We use $\Gamma_\R(s)=\pi^{-s/2}\Gamma(s/2)$ and
$\Gamma_\C(s)=2(2\pi)^{-s}\Gamma(s)=\Gamma_\R(s)\Gamma_\R(s+1)$.
At an arithmetic argument $s$ the factors are
\begin{align}
 L_{\C}(H,s)&=\prod_{p,q}\Gamma_\C(s-\min(p,q))^{h^{p,q}},\label{arch:C}\\
 L_{\R}(H,s)&=\prod_{p<q}\Gamma_\C(s-p)^{h^{p,q}}
     \prod_p\Gamma_\R(s-p)^{h^{p,+}}\Gamma_\R(s-p+1)^{h^{p,-}} .\label{arch:R}
\end{align}
The product in \eqref{arch:C} uses ordered pairs. The multiplicity rule is
\cite[(7.4)--(7.5), p.~817]{ArchCCM2007}, where the individual functions are
$\Gamma_\C/2$ and $\Gamma_\R/\sqrt2$ in this notation.
For the local Lefschetz formulas see
\cite[Thms.~7.4 and 7.6]{ArchCCM2007}.

\begin{proposition}\label{arch:tate}
After replacing $s$ by $s+w/2$, a complex factor has shift
$|p-q|/2$. A real diagonal factor has shift $0$ or $1$ according to
its parity. These shifts and multiplicities are invariant under integral
Tate twist. For a tensor product one uses
\[
 (H\otimes H')^{a,b}=\bigoplus_{p+r=a,\ q+s=b}H^{p,q}\otimes H'^{r,s},
 \qquad F_{\infty,H\otimes H'}=F_{\infty,H}\otimes F_{\infty,H'}.
\]
\end{proposition}
\begin{proof}
The shift is $w/2-\min(p,q)$. A twist by $n$ subtracts $n$ from
each Hodge index and $2n$ from the weight. The involution on the
twisted diagonal has eigenvalues $\pm(-1)^{p+n}=\pm(-1)^{p-n}$.
The tensor rule follows from the convolution filtration and the
tensor comparison isomorphism. For a dual the indices change sign,
which preserves the normalized shifts and parity.
\end{proof}

For $h^1(E)$ at a real place, choose vectors $u,v$ of types $(1,0)$
and $(0,1)$ interchanged by $F_\infty$. On the $(1,1)$ part of the
tensor square the alternating vector has eigenvalue $-1$, the symmetric
vector $+1$. Thus the normalized factors of the alternating and
symmetric squares are respectively
\[
 \Gamma_\R(s),\qquad \Gamma_\C(s+1)\Gamma_\R(s+1).
\]
Their product is $\Gamma_\C(s+1)\Gamma_\C(s)$, different from
$\Gamma_\C(s+1/2)^2$. For a mixed object a product of normalized
weight-graded factors generally involves a different shift for every
weight. Such a product forgets extension data.

\subsection{A regularized determinant with fixed constants}
Let $N e_j=j e_j$ on $\ell^2(\mathbb N_0)$ and let
$D_{z,\delta}=(z+\delta N)/(2\pi)$ with $\Re z>0$ and $\delta>0$.
Use the logarithm on the right half-plane. Then
\begin{equation}\label{arch:det}
 \det\nolimits_\zeta D_{z,\delta}
 =\left(\frac{\delta}{2\pi}\right)^{1/2-z/\delta}
       \frac{\sqrt{2\pi}}{\Gamma(z/\delta)}.
\end{equation}
Indeed the spectral zeta function is
$(\delta/2\pi)^{-u}\zeta(u,z/\delta)$ for $\Re u>1$.
For $z>0$ take the exponential of minus its derivative at zero using
\cite[(25.11.13), (25.11.18)]{ArchDLMF}. The Euler--Maclaurin
expression in \cite[(25.11.7)]{ArchDLMF} with $n=1$ is holomorphic
in $z$ for $\Re z>0$ near $u=0$, by local uniform convergence of its
remainder integral. Thus the identity extends to that half-plane.
In particular,
\[
 \Gamma_\C(z)=2(\det\nolimits_\zeta D_{z,1})^{-1},\qquad
 \Gamma_\R(z)=\sqrt2(\det\nolimits_\zeta D_{z,2})^{-1}.
\]
These identities extend meromorphically. Direct sums add the spectral
zeta functions. For any integer $r\ge1$, splitting the convergent
series into residue classes modulo $r$ and continuing to $u=0$ gives
\[
 \det\nolimits_\zeta D_{z,\delta}
     =\prod_{j=0}^{r-1}\det\nolimits_\zeta D_{z+j\delta,r\delta}.
\]
The constants in \eqref{arch:det} matter for this identity. In a
logarithmic derivative only a factor independent of $z$ disappears.

\subsection{The relative boundary and the metric}
The links of real and complex normal lines are $S^0$ and $S^1$,
respectively. Conjugation on the complexification of a real line
reverses the orientation of the circle. A preferred positive period on the logarithmic norm axis
is available at a finite place through $\log q_v$. At infinity the
integer winding belongs to the angular variable.

For the puncture over a characteristic zero field, purity gives the
triangle of rational motives
\[
 M(\mathbb G_m)\longrightarrow M(\mathbb A^1)
   \longrightarrow\Q(1)[2]\longrightarrow M(\mathbb G_m)[1]
\]
in homological notation \cite[\S4, Def.~4.6]{ArchDeglise2008}.
Homotopy invariance and the section at $1$ split the first motive as
$\Q\oplus\Q(1)[1]$. On the Betti side $d\log z/(2\pi i)$ has period
one. For $r\ge1$ distinct marks on the complex projective line
with complement $U$ and a constant Betti coefficient $H$, localization
gives
\[
 0\longrightarrow H^1(U,\Q)\otimes H
 \longrightarrow H(-1)^{\oplus r}\xrightarrow{\ \sum\ }H(-1)
 \longrightarrow0.
\]
Indeed each point maps to the generator in degree two. Over a smaller
field the closed points carry their residue-field motives and the
arrows are traces. With monodromy $T$ on the circle the cellular
complex is $[H\xrightarrow{T-1}H]$ in degrees zero and one, by the
two-cell resolution on the universal cover. Tensoring two local
systems uses $T\otimes T'-1$. For $T=T'=-1$ over $\Q$, each
individual complex is acyclic and the tensor local system has
cohomology in both degrees.

The boundary of the unit $z$ on $\mathbb G_m$ is $[0]-[\infty]$.
Its absolute Chow class vanishes. On $\mathbb P^1_\Z$ the pair
$([0]-[\infty],-\log|z|^2)$ is also arithmetically principal.
In the next calculation we vary the metric on the trivial line,
using classes $(0,U)$ with $\|1\|^2=e^{-U}$. Their product sees
curvature even when the algebraic line is fixed. We use
$dd^c=(i/2\pi)\partial\bar\partial$ and the arithmetic degree at a
real place with factor $1/2$ as in
\cite[\S\S1.1.6(ii), 3.4.3, 4.2.11 and 4.3.1]{GilletSoule1990}.
The auxiliary projective line carries the metric computation. A
choice of test profile on it is additional to the Hodge structures.

\section{Green intersections and the diagonal term}
\label{sec:arch-green-general}

We extend the scalar Green construction of
\cite[Theorem~22.5, (81)--(83)]{AWC2026} using the shifts and
multiplicities of the Hodge realization.

Let $\mathcal G_M(s)=L_\infty(M,s+w/2)$ at one infinite place and
put $c=1/2$.  Each of its complex factors has the form
$\Gamma_{\mathbb C}(s+a)$ with $a\ge0$. Each real factor has
$\Gamma_{\mathbb R}(s+\epsilon)$, $\epsilon\in\{0,1\}$.
For a complex factor set $A=c+a$, and for a real factor set
$A=c+\epsilon$.  The number $A$ is positive in both cases.

On the marked projective line use $dd^c=(i/2\pi)\partial\bar\partial$ and
the Green kernel on $\mathbb P^1(\mathbb C)$
\[
 G(z,z')=-\log|z-z'|+\tfrac12\log(1+|z|^2)
                         +\tfrac12\log(1+|z'|^2).
\]
Write $z=e^{t/2+i\theta}$. For $u,v\in C_c^\infty(\mathbb R)$ and
integers $m,n\ge1$ put
\[
 d\mu_{u,m}=2\sqrt m\,u(t)\cos(m\theta)\,dt\frac{d\theta}{2\pi}.
\]
For $H=u*\widetilde v$, where
$\widetilde v(t)=\overline{v(-t)}$, define
\[
 E_m(u,v)=\iint G\,d\mu_{u,m}\,\overline{d\mu_{v,m}},\qquad
 J_n(u,v)=\frac n4E_n(u,v).
\]

\begin{lemma}[One mode and its arithmetic sign]
\label{lem:arch-green-mode}
One has
\[
 E_m(u,v)=\int_{\mathbb R}e^{-m|x|/2}H(x)\,dx.
\]
For real profiles put $U_{u,m}=2\int G(\,\cdot\,,z')d\mu_{u,m}(z')$.
Then $U_{u,m}$ is smooth, $dd^cU_{u,m}=-\mu_{u,m}$, and
\[
 \widehat{\deg}\bigl((0,U_{u,m})(0,U_{v,m})\bigr)=-E_m(u,v).
\]
\end{lemma}
\begin{proof}
At unequal radii the angular part of $G$ is
\[
 \sum_{k\ge1}\frac{e^{-k|t-s|/2}}k\cos(k(\theta-\phi)).
\]
Integration against the two cosines selects $k=m$ with factor $1/4$.
The two factors $2\sqrt m$ in the measures give the claimed kernel.
The logarithmic diagonal singularity is integrable against the smooth
compactly supported measures, so the calculation extends by Fubini.
Each measure has mass zero, and
$dd^c_zG=-\tfrac12\delta_{z'}+\tfrac12\omega_{\rm FS}$.
Hence $dd^cU_{u,m}=-\mu_{u,m}$. The measure has smooth density,
zero near $0$ and $\infty$, so elliptic regularity gives smoothness
on the sphere. The cosine makes each real potential invariant under
conjugation. The degree of the product of metric classes is
$\tfrac12\int U_{u,m}dd^cU_{v,m}$. Substitution gives $-E_m(u,v)$.
For complex profiles the same formula holds by sesquilinear extension.
\end{proof}

Write $\psi=\Gamma'/\Gamma$. For each complex factor include modes
$m=2A+2n$, $n\ge0$, and scalar
$2\log(2\pi)-2\psi(A)$.  For each real factor include modes
$m=2A+4n$ and scalar $\log\pi-\psi(A/2)$.
The mode numbers are positive integers for an integral pure Hodge
realization.  Let $a_M(m)$ be their multiplicities and $c_M$ the sum
of their scalars.  These are explicit functions of the full Hodge
data.  The multiplicities are nonnegative and bounded in $m$.

\begin{theorem}[Complete Green finite part]
\label{thm:arch-green-complete}
With Fourier transform $\widehat u(\xi)=\int u(t)e^{-it\xi}\,dt$ and Plancherel measure $d\xi/(2\pi)$, the pairing with multiplier
\[
 D_M(\xi)=-2\operatorname{Re}
          \frac{\mathcal G'_M}{\mathcal G_M}(1/2+i\xi)
\]
is
\begin{align}
 I_{\infty,M}(u,v)
 &=c_MH(0)+\int_{\mathbb R}k_M(x)(H(x)-H(0))\,dx,
 \label{eq:arch-green-finitepart}\\
 k_M(x)&=\sum_{m\ge1}a_M(m)e^{-m|x|/2}\quad(x\ne0),
 \nonumber
\end{align}
and equivalently
\begin{align}
 I_{\infty,M}(u,v)=\lim_{N\to\infty}\biggl[
  &\sum_{m\le N}a_M(m)E_m(u,v)\nonumber\\
  &+\left(c_M-\sum_{m\le N}\frac{4a_M(m)}m\right)J_{N+1}(u,v)
 \biggr].
 \label{eq:arch-green-cutoff}
\end{align}
The error at cutoff $N$ is bounded by
$C_M(1+\log(N+1))(N+1)^{-2}\|H''\|_\infty$.
\end{theorem}
\begin{proof}
The digamma integral gives, for $A>0$,
\[
 \operatorname{Re}\psi(A+i\xi)-\psi(A)
 =\int_0^\infty(1-\cos(\xi x))\frac{e^{-Ax}}{1-e^{-x}}\,dx.
\]
It follows by subtracting the two instances of the integral in
\cite[(5.9.16)]{ArchDLMF}.  A complex factor therefore contributes
$k(x)=e^{-A|x|}/(1-e^{-|x|})$ and the stated scalar.
For a real factor, apply the formula with $A/2+i\xi/2$ and
rescale the integration variable.  Its kernel is
$e^{-A|x|}/(1-e^{-2|x|})$, with scalar
$\log\pi-\psi(A/2)$.  Expanding each denominator gives the listed
arithmetic progressions of modes. Thus
\[
 D_M(\xi)=c_M+\int_\R k_M(x)(\cos(\xi x)-1)\,dx .
\]
The kernel is $O_M(|x|^{-1})$ near zero and decreases exponentially
at infinity. Since $|1-\cos(\xi x)|\le \xi^2x^2/2$ and
$\widehat H=\widehat u\,\overline{\widehat v}$ decreases rapidly,
Fubini and Fourier inversion give \eqref{eq:arch-green-finitepart}
by evenness of $k_M$. The first difference there is $O_H(|x|)$
near zero, so that integral also converges absolutely.

For the cutoff comparison, the odd linear term in the Taylor
expansion of $H$ integrates to zero.  Hence
\[
 \left|E_m-\frac4mH(0)\right|
 \le\frac{16}{m^3}\|H''\|_\infty,
 \qquad |J_n-H(0)|\le\frac4{n^2}\|H''\|_\infty.
\]
Boundedness of $a_M(m)$ gives an $O_M(N^{-2}\|H''\|_\infty)$
tail for the subtracted series.  Replacing the remaining $H(0)$
by $J_{N+1}$ costs at most
\[
 \frac{4\|H''\|_\infty}{(N+1)^2}
 \left|c_M-\sum_{m\le N}\frac{4a_M(m)}m\right|,
\]
which has the stated size.  This proves the limit and its error.
\end{proof}

\begin{corollary}[Functorial normalization of the Green part]
The kernel $k_M$, scalar $c_M$, and finite-part pairing are additive
under direct sum and invariant under integral Tate twist after
unitary normalization.  For a tensor product they are obtained from
the tensor Hodge realization of Proposition~\ref{arch:tate}.
\end{corollary}
\begin{proof}
All three assertions follow from the stated operations on the
multiplicities and shifts, followed by
Theorem~\ref{thm:arch-green-complete}.
\end{proof}

For the unit motive, a real place has modes $1,5,9,\ldots$ and scalar
$\log\pi-\psi(1/4)$.  A complex place has modes $1,3,5,\ldots$
and scalar $2\log(2\pi)-2\psi(1/2)$.  For $h^1(E)$ at a real
place, one obtains $\Gamma_{\mathbb C}(s+1/2)$, and
its modes are $2,4,6,\ldots$ and its scalar is
$2\log(2\pi)+2\gamma$.  A complex place has twice these
multiplicities.  This doubling already accounts for the two ordered
Hodge types and must not be introduced again in the place sum.

\begin{remark}[Multiplicity]
A mode with multiplicity $a_M(m)$ is represented by an orthogonal
coefficient space of that dimension.  Taking its trace multiplies
$E_m$ by $a_M(m)$.  Multiplying a single cycle by $a_M(m)$ and
then squaring would give the spurious coefficient
$a_M(m)^2$.  Moreover, for any nonzero Hodge realization,
$c_M-\sum_{m\le N}4a_M(m)/m$ tends to $-\infty$.
Thus \eqref{eq:arch-green-cutoff} is a limit of signed combinations
of arithmetic intersections. Each $E_m(u,u)$ is positive for $u\ne0$,
since the Fourier transform of $e^{-m|x|/2}$ is $4m/(m^2+4\xi^2)$.
The coefficient of $J_{N+1}$ therefore prevents an inference
of positivity from the signs of the individual $E_m$.
\end{remark}

\subsection{The Dirichlet form of the subtracted kernel}
Write $k_M$ for the kernel of one place or a finite sum of such
kernels and $c_M$ for the corresponding constant. Throughout this
calculation all shifts are real and all multiplicities nonnegative.
The next result concerns an operator on the norm axis. Its action
on an arithmetic quotient is addressed in Section~\ref{det:gamma}.

\begin{theorem}[Archimedean Dirichlet form and contraction semigroup]
\label{thm:arch-dirichlet}
For the nonnegative even kernel $k_M$ of
Theorem~\ref{thm:arch-green-complete}, put
\begin{align}
 \mathcal E_M(u,v)
 &=\frac12\int_{\mathbb R}k_M(x)
       \langle\tau_xu-u,\tau_xv-v\rangle_{L^2(\mathbb R)}\,dx,
 \label{eq:arch-dirichlet-form}\\
 \Psi_M(\xi)&=\int_{\mathbb R}k_M(x)(1-\cos(\xi x))\,dx,
 \qquad \tau_xu(t)=u(t-x).
 \nonumber
\end{align}
For $u,v\in C_c^\infty(\R)$ the form is positive semidefinite and satisfies
\[
 I_{\infty,M}(u,v)
 =c_M\langle u,v\rangle-\mathcal E_M(u,v).
\]
On its full finite-energy domain in $L^2(\R)$ the difference
integral defines a closed Dirichlet form. Its symbol $\Psi_M$ is
continuous and conditionally negative definite. The operators
defined on $L^2(\mathbb R)$ by
\[
 \widehat{T_tu}(\xi)=e^{-t\Psi_M(\xi)}\widehat u(\xi),\qquad t\ge0,
\]
form a strongly continuous, selfadjoint, positivity preserving
contraction semigroup.  The form and semigroup commute with norm
translations.
\end{theorem}
\begin{proof}
Near $x=0$, $k_M(x)=O_M(|x|^{-1})$ and
$\|\tau_xu-u\|_2=O(|x|)$ for a smooth compactly supported $u$.
At infinity the kernel is integrable.  Thus the form is well
defined on the stated test space.  Expanding the inner product and
using evenness gives
\[
 \mathcal E_M(u,v)
 =\int k_M(x)\bigl(H(0)-H(x)\bigr)\,dx,
 \qquad H=u*\widetilde v.
\]
This proves the comparison with the finite part. For any
$u\in L^2(\R)$, Plancherel and Tonelli give
\[
 \mathcal E_M(u,u)=\int_\R\Psi_M(\xi)|\widehat u(\xi)|^2
                                  \frac{d\xi}{2\pi}\in[0,\infty].
\]
The form norm is therefore the complete weighted Fourier norm with
weight $1+\Psi_M$, and the domain contains the dense test space.
Replacing a real $u$ by $(0\vee u)\wedge1$ decreases the absolute
differences pointwise, proving the Markov property.

For complex scalars $b_j$ with $\sum_jb_j=0$ and real $\xi_j$,
finite summation under the integral gives
\[
 \sum_{i,j}b_i\overline{b_j}\Psi_M(\xi_i-\xi_j)
 =-\int k_M(x)\left|\sum_jb_je^{i\xi_jx}\right|^2dx\le0.
\]
The integral converges because the expression in absolute value
vanishes to at least first order at zero.  Continuity of $\Psi_M$ follows
by dominated convergence on compact sets of $\xi$.

For $\varepsilon>0$ let $d\nu_\varepsilon=
\mathbf1_{|x|>\varepsilon}k_M(x)\,dx$ and
$\lambda_\varepsilon=\nu_\varepsilon(\R)<\infty$.
The truncated symbol is $\Psi_{M,\varepsilon}
=\lambda_\varepsilon-\widehat\nu_\varepsilon$ by evenness.
Thus $e^{-t\Psi_{M,\varepsilon}}$ is the Fourier transform of the
probability measure
\[
 e^{-t\lambda_\varepsilon}
 \sum_{n\ge0}\frac{t^n}{n!}\nu_\varepsilon^{*n},
 \qquad \nu_\varepsilon^{*0}=\delta_0 .
\]
For zero mass this is just $\delta_0$.
Each truncated operator preserves nonnegative functions and
is an $L^2$ contraction.  Its multipliers converge pointwise to
$e^{-t\Psi_M}$ and are bounded by $1$, so the operators converge
strongly on $L^2$.  The positive cone is closed in $L^2$, so the limit preserves positivity.  Real even multipliers give
selfadjointness.  Their product law and dominated convergence as
$t\downarrow0$ give the semigroup law and strong continuity.
Finally a translation has Fourier multiplier $e^{-ix\xi}$, which
commutes with every $T_t$. For the relation between conditional
negativity and positive definite exponentials see
\cite[\S3, (5)--(7)]{ArchSchoenberg1938}.
\end{proof}

The symbol has the nonnegative expansion
\[
 \Psi_M(\xi)
 =\sum_{m\ge1}a_M(m)
      \frac{16\xi^2}{m(m^2+4\xi^2)}.
\]
Indeed, the integral of $e^{-m|x|/2}(1-\cos\xi x)$ is the displayed
summand without $a_M(m)$.  The series converges uniformly on compact
$\xi$-intervals by its $m^{-3}$ bound.  It gives a concrete
positive realization of the infinite-place difference term and
retains the finite scalar $c_M$ separately.

\section{Poisson summation with automorphic coefficients}\label{glob:poisson}

The determinant has two roles in the passage from a local coefficient to
a function on the idele class group. The polynomial $\det(1-TA_v)$
specifies an Euler factor. Integration over the fibres of
$\det:\mathrm{GL}_n(K_v)\to K_v^\times$ produces local test functions.
For unramified data the power series of $1/\det(1-TA_v)$ gives the values of the
basic test function on all valuation shells. Globally, Poisson summation
for these tests defines a quotient on the same open set $C_K$ used in
the scalar construction. The order of vanishing common to its defining
relations will determine the multiplicity seen by the quotient.

Fix a number field $K$, write $\A=\A_K$ and
$C_K=K^\times\backslash\A^\times$, and normalize the absolute values by
the product formula, with $|\varpi_v|_v=q_v^{-1}$ at a finite place.
Use the splitting
\[
 c=k\sigma(t),\qquad t=\log|c|,\quad k\in C_K^1=\ker|\cdot|,
 \qquad d^\times c=dk\,dt .
\]
Here $\sigma(t)$ has finite entries $1$ and archimedean entries
$e^{t/[K:\Q]}$, and $dk$ is probability Haar measure. A character
$\chi$ of the compact group $C_K^1$ extends trivially on $\sigma(\R)$.
All twisting characters $\chi$ are continuous and unitary. A further twist by
$|\cdot|^{i\tau}$ amounts to $s\mapsto s+i\tau$ in the Mellin integral.

For the higher rank construction fix an irreducible unitary cuspidal
automorphic representation $\pi$ of $\mathrm{GL}_n(\A)$, $n\ge2$,
with its smooth admissible local representations and their
Casselman--Wallach realizations at infinity. Write $\widetilde\pi$
for the contragredient. The application to an arithmetic coefficient
requires a specified match with these data, including the local factors
at ramified places and at infinity. All assertions involving a twist use
the factors of $\pi\otimes(\chi\circ\det)$, abbreviated to $\pi\otimes\chi$.
The rank-one scalar case will be treated separately.

\subsection{Fibre integrals and the Fourier transform}

Choose a nontrivial additive character $\psi$ of $\A/K$. On
$M_n(K_v)$ use the self-dual measure for the pairing
$\psi_v(\operatorname{tr}(XY))$. Disintegrate multiplicative Haar
measure on $\mathrm{GL}_n(K_v)$ over $d^\times x$ on $K_v^\times$,
with invariant measures $d_xg$ on the determinant fibres. At finite
places give $\mathcal O_v^\times$ and $\mathrm{GL}_n(\mathcal O_v)$
mass one in their respective multiplicative measures. Thus
$\mathrm{SL}_n(\mathcal O_v)$ has mass one in $d_1g$. These choices
are independent of the self-dual additive measure. Scaling $d_xg$
by one constant for all $x$ scales both sides of the local functional
equation equally. Quotient measure
on $C_K$ induced by the product of these multiplicative measures can
differ from $dk\,dt$ by a fixed positive scalar. This scalar will be
retained in unfolding.

For $f\in\cS(M_n(K_v))$ and a smooth matrix coefficient $m$ of $\pi_v$,
put
\begin{equation}\label{glob:descent}
 \phi_{f,m}(x)=|x|_v^{n/2}\int_{\det g=x} f(g)m(g)\,d_xg,
 \qquad
 Z_v(s,\phi,\chi_v)=\int_{K_v^\times}\phi(x)\chi_v(x)
                                  |x|_v^{s-1/2}\,d^\times x .
\end{equation}
The functions $\phi_{f,m}$ span the local test space
$\cS_{\pi_v}(K_v^\times)$ by definition. For $\Re s$ large,
disintegration identifies the second integral for
$\phi_{f,m}$ with
\[
 \int_{\mathrm{GL}_n(K_v)}
    f(g)m(g)\chi_v(\det g)|\det g|_v^{s+(n-1)/2}\,dg .
\]
This is the Godement--Jacquet normalization. In particular the
half in the Mellin exponent of \eqref{glob:descent} is independent of $n$.

We use the theorem and equation numbers of the published paper by Jiang--Luo.
Their fibre description and local zeta theorem
\cite[Definition 3.3, (3-6), (3-9)--(3-10) and Theorem 3.4]{ArchJL2023}
give the local identity
\begin{equation}\label{glob:local-factor}
 Z_v(s,\phi,\chi_v)=L_v(s,\pi_v\otimes\chi_v)b_v(s,\phi,\chi_v)
\end{equation}
with $b_v$ entire. At a finite place the possible multiples are given
by Laurent polynomials in $q_v^s$. At an archimedean place the
holomorphy assertion suffices for divisibility. Attainment of the
exact global order requires a separate argument below.

For $\widehat f(Y)=\int f(X)\psi_v(\operatorname{tr}(XY))\,dX$ and
$m^\vee(g)=m(g^{-1})$, the rule
\[
 \mathcal F_{\pi_v,\psi_v}\phi_{f,m}=\phi_{\widehat f,m^\vee}
\]
descends through all relations among the fibre integrals. It satisfies
\begin{equation}\label{glob:local-fe}
 Z_v(1-s,\mathcal F_{\pi_v,\psi_v}\phi,\chi_v^{-1})
    =\gamma(s,\pi_v\otimes\chi_v,\psi_v)Z_v(s,\phi,\chi_v)
\end{equation}
and has inverse $\mathcal F_{\widetilde\pi_v,\psi_v^{-1}}$
\cite[Propositions 2.6, 2.7 and 3.9, (3-17), Theorem 3.10]{ArchJL2023}.
One way to see the descent is to apply the matrix functional equation
to a linear relation. All the zeta integrals of its transformed sum
are zero. On a line of absolute convergence one recovers the function
by uniqueness of Fourier transform on $K_v^\times$ after multiplication
by the corresponding real power of $|x|_v$. The inverse character in
the inverse operator agrees with additive Fourier inversion. Thus
the composite takes the matrix variable back to itself.

At an unramified finite place take $f^\circ=1_{M_n(\mathcal O_v)}$
and the spherical coefficient with $m^\circ(1)=1$. We use the
basic function $\phi_v^\circ=\phi_{f^\circ,m^\circ}$ of
Proposition~\ref{fin:jlbasic}, with $A_v$ specified by
$L_v(s,\pi_v)=\det(1-q_v^{-s}A_v)^{-1}$. Its shell values
determine the power traces by \eqref{fin:logrec}.

\subsection{The global theta functions}

Take the algebraic restricted tensor product of the
$\cS_{\pi_v}$ relative to the functions $\phi_v^\circ$ and
denote it by $\cS_\pi(\A^\times)$. At a finite place where $\pi_v$ is
unramified and $\psi_v$ has conductor $\mathcal O_v$, the lattice
$M_n(\mathcal O_v)$ is self-dual. Its indicator is fixed by the
Fourier transform for the self-dual measure. Thus the local Fourier
operator takes the basic function to the dual basic function at
almost every place. Consequently the restricted
product gives an isomorphism
$\mathcal F_{\pi,\psi}:\cS_\pi\to\cS_{\widetilde\pi}$
\cite[Theorem 3.10 and (4-1)--(4-3)]{ArchJL2023}. If
$\lambda_a\phi(x)=\phi(a^{-1}x)$, its covariance is
\[
 \mathcal F_{\pi,\psi}\lambda_a
       =\lambda_{a^{-1}}\mathcal F_{\pi,\psi}.
\]
This also follows from \eqref{glob:local-fe}, since the multiplier
of $\lambda_a$ at $(s,\chi)$ is $\chi(a)|a|^{s-1/2}$, the same
as that of $\lambda_{a^{-1}}$ at $(1-s,\chi^{-1})$.

For $\phi\in\cS_\pi(\A^\times)$ and $c=[x]$ define
\begin{equation}\label{glob:theta}
 \Theta_\pi(c,\phi)=\sum_{\xi\in K^\times}\phi(\xi x).
\end{equation}
The analytic input is
\begin{align}
 \Theta_\pi(c,\phi)&=\Theta_{\widetilde\pi}
       (c^{-1},\mathcal F_{\pi,\psi}\phi),\label{glob:poisson-id}\\
 |\Theta_\pi(c,\phi)|&\le C_{a,\phi} e^{-a|\log|c||}
       \qquad(a>0).\label{glob:theta-decay}
\end{align}
The sum converges absolutely and locally uniformly by
\cite[Theorem 4.7, p.~335]{ArchJL2023}, which also gives
\eqref{glob:poisson-id}. The decay estimate is
\cite[Proposition 4.8, p.~338]{ArchJL2023}.
The global zeta integral with exponent $s-1/2$ converges absolutely
for $\Re s>(n+1)/2$ and continues to an entire function by
\cite[Corollary 4.4, Proposition 4.5 and Theorem 4.6]{ArchJL2023}.
The assumptions above give precisely the unitary cuspidal input to
these results. They apply after a unitary character twist, which preserves
cuspidality.

\subsection{Test functions with every exponential weight}

For an open subgroup $U$ of the finite integral units, regard $U$ as
a subgroup of $C_K^1$. The quotient $C_K^1/U$ is a compact abelian
Lie group. For the full group of finite units this follows from the
finite ideal class group and the archimedean description of the
identity component using the unit lattice. Passing to $U$ gives a
finite covering. See also \cite[proof of Proposition 21.4, p.~52]{AWC2026}.
Let $E^U$ consist of smooth functions on $C_K/U$ with
\begin{equation}\label{glob:seminorms}
 p_{a,N,D}(f)=\sup_{k,t}e^{a|t|}(1+|t|)^N
                       |Df(k\sigma(t))|<\infty
 \qquad(a,N\in\Z_{\ge0})
\end{equation}
for every invariant differential operator $D$. This is a Fr\'echet
space. Indeed a Cauchy sequence converges smoothly on compact
sets, and passage to the pointwise limit in each seminorm bound for
its differences gives convergence in that seminorm. Write
$E=\varinjlim_U E^U$, using a decreasing countable cofinal family
of levels. The inclusions are split by Haar averaging. The space
$C_c^\infty(C_K)$ is understood at these same finite levels.

For $\kappa\in C_c^\infty(C_K)$ let
\[
 (\kappa*\Theta)(c)=\int_{C_K}\kappa(y)\Theta(y^{-1}c)\,d^\times y .
\]
This function is invariant under a unit subgroup fixing $\kappa$.
On a common Lie quotient the identity
$D(\kappa*\Theta)=(D\kappa)*\Theta$ follows by changing variables
and differentiating the compact kernel. Equivalently one may first
average $\Theta$ over the level of the kernel. With $|\log|y||\le B$
on $\supp\kappa$, \eqref{glob:theta-decay} bounds this derivative by
$C_{a,\phi}\|D\kappa\|_1 e^{aB-a|t|}$. Increasing $a$ absorbs every
power of $1+|t|$. In particular all the convolutions lie in $E$.
This argument uses only values of the unsmoothed theta series.

\begin{definition}\label{glob:quotient}
Let $\operatorname{Av}_U$ denote probability averaging over $U$.
Define
\[
 P_\pi^U=\overline{\operatorname{span}
  \{\,\operatorname{Av}_U(\kappa*\Theta_\pi(\cdot,\phi)):
            \kappa\in C_c^\infty(C_K),\ \phi\in\cS_\pi(\A^\times)\,\}}^{\,E^U},
 \qquad
 P_\pi=\varinjlim_U P_\pi^U,\qquad Q_\pi^{\exp}=E/P_\pi .
\]
The middle complex is $[P_\pi\hookrightarrow E]$ in degrees $0,1$.
\end{definition}

Translations are continuous on every $E^U$ and preserve $P_\pi^U$.
For $U'\subset U$, applying $\operatorname{Av}_U$ to a defining
generator at level $U'$ gives a generator at level $U$. Conversely
a $U$-average can be moved to the kernel and is then a $U'$-invariant
generator. Thus
\[
 P_\pi^{U'}\cap E^U=P_\pi^U,\qquad
 \operatorname{Av}_U P_\pi^{U'}=P_\pi^U .
\]
In particular $Q_\pi^{\exp}$ is the split inductive limit of the
Hausdorff Fr\'echet quotients $E^U/P_\pi^U$. The translation orbit
of any test is smooth on its Lie quotient, as follows by estimating
the difference quotients with one further derivative in
\eqref{glob:seminorms}. Integrating against a compact smooth kernel
is therefore a limit of linear combinations of translations.
Cutting off an arbitrary kernel in $E^U$ gives the same conclusion
for it by the estimate
\[
 p_{a,N,D}(f*g)\le 2p_{a,N+2,1}(f)p_{a,N,D}(g).
\]
This follows from submultiplicativity of the two weights and
$\int_{\R}(1+|t|)^{-2}\,dt=2$. Hence $P_\pi^U$ is a closed
convolution ideal. An unsmoothed theta function already in $E^U$
belongs to this ideal by convolution with a compact smooth
approximate identity. Closedness of the image of the original
automorphic summation map is unnecessary.

\subsection{The scalar source and its two moments}\label{glob:scalar}

For the unit coefficient write $\pi=\mathbf 1$. Use the standard additive
character induced by the trace to $\A_\Q/\Q$ and its self-dual
Haar measure on $\A$. Put
\[
 \Sigma\Phi([x])=\sum_{\xi\in K^\times}\Phi(\xi x),\qquad
 \epsilon_0(\Phi)=\Phi(0),\qquad
 \epsilon_1(\Phi)=\int_\A\Phi(y)\,dy
 \qquad(\Phi\in\cS(\A)).
\]
All three maps factor through the degree-zero $K^\times$-coinvariants
$H_+$ of \cite[(31), p.~26]{AWC2026}.
Let $H_\cap$ be the common kernel of the two moments there.
The scalar Poisson formula in \cite[(37), Proposition 10.3]{AWC2026}
is
\begin{equation}\label{glob:tate}
 \Sigma\Phi(c)-|c|^{-1}\Sigma\widehat\Phi(c^{-1})
             =|c|^{-1}\epsilon_1(\Phi)-\epsilon_0(\Phi).
\end{equation}
Write $\theta=\Sigma|_{H_\cap}$ and put $Cf(c)=|c|^{1/2}f(c)$.
At fixed level, requiring Schwartz bounds after multiplication by
$|c|^\sigma$ for all real $\sigma$ is equivalent to
\eqref{glob:seminorms}, by using both signs of integer weights and
Leibniz's rule. Thus $C$ carries the scalar space $H_-$ of
\cite[Definition 10.1]{AWC2026} isomorphically to $E$.

\begin{proposition}\label{glob:rank-one}
With $P_{\mathbf 1}=C\theta H_\cap$ the quotient
$Q_{\mathbf 1}^{\exp}$ is the centered form of $H_-/\theta H_\cap$.
The same $P_{\mathbf 1}$ results from taking the closed span at
each level of smooth convolutions of $C\theta H_\cap$. The scalar
complex has the two additional terms of characters $1,|\cdot|$ in
degrees zero and two before centering.
\end{proposition}
\begin{proof}
The map $\theta$ is injective and its fixed-level range is closed by
\cite[Proposition 10.3, p.~28]{AWC2026}. Multiplication by $C$
preserves closedness, and
$C\lambda_a C^{-1}=|a|^{1/2}\lambda_a$ gives translation stability.
The level averages commute with $C$ and $\theta$. Thus one can first
average into the given level and then take the convolution there.
Closedness keeps these integrals in the range, and compact smooth
approximate identities recover every element of the range.
The two moments in \eqref{glob:tate} map to the two one-dimensional
representations of \cite[Definition 10.4, (38)]{AWC2026}. They
remain the even cohomology of the full complex. Twisting the action
by $|\cdot|^{-1/2}$ places them at exponents $-1/2$ and $1/2$.
\end{proof}

\section{Mellin transforms and multiplicities of zeros}\label{glob:jets}

Definition~\ref{glob:quotient} specifies a space of relations
by Poisson summation. To determine which Mellin evaluations vanish
on this space, we compute the minimum vanishing order of its
transforms at each point. The computation uses all local factors,
including the factors at infinity.

For $\chi$ as above let $E_\chi$ consist of functions
$f(k\sigma(t))=\chi(k)^{-1}u(t)$. It is the image of the projector
\[
 \Pi_\chi f(c)=\int_{C_K^1}\chi(k)f(kc)\,dk .
\]
A character is trivial on some open subgroup of the finite units.
This follows by taking the inverse image of an arc about $1$
containing no nontrivial subgroup of the circle. Thus $E_\chi$ is
realized at one fixed level, and is identified with the Fr\'echet
space $\cS_\infty$ of functions $u$ on $\R$ satisfying
\eqref{glob:seminorms} for all ordinary derivatives. Compact averaging,
using closedness at a common level, gives
\[
 P_{\pi,\chi}:=\Pi_\chi P_\pi=P_\pi\cap E_\chi,\qquad
 Q_{\pi,\chi}^{\exp}:=\Pi_\chi Q_\pi^{\exp}
                    \simeq E_\chi/P_{\pi,\chi}.
\]
In these formulas the action of $k$ on the component by inverse
pullback has eigenvalue $\chi(k)$.

Define the centered transforms
\begin{equation}\label{glob:transform}
 \mathcal M_\chi f(z)=\int_{C_K}f(c)\chi(c)|c|^z\,d^\times c,\qquad
 F_u(z)=\int_{\R}u(t)e^{zt}\,dt .
\end{equation}
The first transform is unchanged on projecting by $\Pi_\chi$, and
equals $F_u$ on $E_\chi$. Both are entire, with continuous evaluations
of every derivative. Indeed, on a compact set of $z$ one extra
exponential weight dominates every fixed power $|t|^j$ from
differentiation. On radial functions the conventions for translations
and their generator are
\begin{equation}\label{glob:translation}
 R_h u(t)=u(t-h),\quad A=-\frac{d}{dt},\qquad
 F_{R_hu}(z)=e^{hz}F_u(z),\quad F_{Au}(z)=zF_u(z).
\end{equation}
Both operators preserve the closed relation space, the generator
by taking a difference quotient.

\begin{lemma}\label{glob:mellin-homeomorphism}
The transform $u\mapsto F_u$ identifies $\cS_\infty$ topologically with
the space $\mathcal H_\infty$ of entire functions with seminorms
\[
 p_{b,N}(F)=\sup_{|\Re z|\le b}(1+|\Im z|)^N |F(z)|<\infty
 \qquad (b,N\in\Z_{\ge0}).
\]
In particular $\mathcal M_\chi(P_{\pi,\chi})$ is closed in
$\mathcal H_\infty$ and stable under multiplication by $e^{hz}$
for every $h\in\R$.
\end{lemma}
\begin{proof}
Integration by parts on $e^{xt}u(t)$ for $|x|\le b$ bounds each
displayed seminorm by finitely many seminorms with weight $b+1$.
For the inverse put
\[
 u(t)=\frac{1}{2\pi i}\int_{\Re z=x} F(z)e^{-zt}\,dz .
\]
Rapid decay on the strip between any two such lines makes the
integral independent of $x$. The formula for $u^{(j)}$ inserts
$(-z)^j$ in the integrand. Taking $x=a+1$ for $t\ge0$ and
$x=-a-1$ for $t<0$ bounds $e^{a|t|}(1+|t|)^N|u^{(j)}(t)|$
by a constant times $p_{a+1,j+2}(F)$. On the imaginary axis
Fourier inversion gives $F_u=F$, hence equality holds everywhere.
The last assertion follows from \eqref{glob:translation}.
\end{proof}

\subsection{Common orders of the Poisson relations}

Write
\[
 \Lambda_\pi(s,\chi)=\mathfrak c_{\pi,\chi}^{\,s/2}
                  \prod_v L_v(s,\pi_v\otimes\chi_v)
\]
with the product taken first on a right half-plane, including all
archimedean factors. In rank one this denotes the completed Hecke
function of $\chi$. Put
\begin{equation}\label{glob:entire-factor}
 P_0(z)=\prod_{\beta\ \mathrm{pole}}
       (z-\beta+\tfrac12)^{p_\beta},\qquad
 D_0(z)=P_0(z)\Lambda_\pi(\tfrac12+z,\chi)
\end{equation}
for the fixed component, where $p_\beta$ is the polar order.
For the cuspidal case of rank at least two, $P_0=1$. In the scalar
case it is $1$ for $\chi\ne1$ and $(z+\tfrac12)(z-\tfrac12)$ for
$\chi=1$. Thus $D_0$ is entire and nonzero at the removed poles.

\begin{proposition}[Exact common orders]\label{glob:orders}
For each fixed $\chi$, the subspace
$\mathcal M_\chi(P_{\pi,\chi})\subset\mathcal H_\infty$ is nonzero.
Every element is an entire multiple of $D_0$, and
\begin{equation}\label{glob:minimal}
 \min_{\substack{p\in P_{\pi,\chi}\\p\ne0}}
            \ord_{z_0}\mathcal M_\chi p=\ord_{z_0}D_0
                   \qquad (z_0\in\C).
\end{equation}
The minimum can be achieved by a projected smoothed theta function.
\end{proposition}

\begin{proof}
First take $n\ge2$. Absolute convergence in the half-plane of
Theorem~4.6 of \cite{ArchJL2023} allows unfolding
\eqref{glob:theta} against $\chi(c)|c|^z$ at $s=1/2+z$. With a
positive measure constant $a_K$ this gives
\begin{equation}\label{glob:unfold}
 \mathcal M_\chi\Theta_\pi(\cdot,\phi)(z)
       =a_K Z(s,\phi,\chi)
       =a_K\mathfrak c_{\pi,\chi}^{-s/2}\Lambda_\pi(s,\chi)
                       \prod_{v\in S} b_v(s,\phi_v,\chi_v)
\end{equation}
for factorizable $\phi$. The finite set $S$ contains the infinite
places and all exceptions to the unramified basic data.
Here $Z$ uses product measure on $\A^\times$ and $a_K$ converts
the induced quotient measure to $dk\,dt$. The formula continues
to all $z$ by \eqref{glob:theta-decay}, \eqref{glob:local-factor}
and analytic continuation. General elements are finite sums.
This proves the lower bound for the order.

For exactness use the finite family of global tests in
\cite[proof of Lemma 8.3, p.~369, between (8-20) and (8-21)]{ArchJL2023}.
For the specified character, their zeta integrals sum on
$s=1/2+i\R$ to the standard $L$-function with all local factors,
without the factor $\mathfrak c_{\pi,\chi}^{s/2}$.
The factorization just after (8-21) includes the infinite places
in $S$. The sign of the twist is the one in \eqref{glob:descent},
as follows by unfolding \eqref{glob:unfold}. The sum is the zeta
integral of a single test by linearity, with a constant rescaling if
the Haar measures differ. The identity theorem therefore gives a
test $\phi$ for which
\[
 \mathcal M_\chi\Theta_\pi(\cdot,\phi)(z)
       =a_K\mathfrak c_{\pi,\chi}^{-s/2}D_0(z)
       \qquad (s=\tfrac12+z).
\]
This step supplies exactness also at the archimedean places, where
Theorem~3.4 of \cite{ArchJL2023} gives holomorphy of the ratio.

Now let $\pi=\mathbf 1$. For a factorizable $\Phi$ with both
moments zero, unfolding $C\Sigma\Phi$ gives the Tate integral
with exponent $s$. The local ratios $Z_v(\Phi_v,\chi_v|\cdot|_v^s)/
L_v(s,\chi_v)$ are entire by \cite[Theorem 4.18(c)]{Poonen}.
The global continuation and the two possible simple poles are
given in \cite[Theorems 5.16 and 5.22]{Poonen}. The factorization
applies also to a finite sum of products whose moments vanish
only after summation, by first unfolding the sum on $\Re s>1$.
The left side is entire by \eqref{glob:tate} and rapid decay at
large norm. When $\chi=1$, the holomorphic multiplier of
$\Lambda_{\mathbf 1}$ must thus vanish at $s=0,1$, giving divisibility
by $D_0$ also in that case.

Here are details extending this argument to arbitrary scalar tests.
At a fixed finite test level, finite sums of products over the
archimedean places are dense in the Schwartz space. For example,
cut off on increasing rectangular boxes, expand each smooth cutoff
function in its Fourier series on a larger box, and multiply the
partial sums by a product cutoff equal to $1$ on the smaller box.
The Fourier series converges with all derivatives on the larger
box, which gives the required approximation for each finite set
of Schwartz seminorms. The finite adelic test is a finite sum of
products by local constancy and compact support. Correct the two
moments of the approximants by subtracting linear combinations of
two fixed product tests with independent moment vectors. Such tests
exist by using one nonnegative function supported away from zero
with positive integral and one nonzero at zero. The corrections
tend to zero.

To see that the resulting theta functions converge in every
seminorm of a common level, choose compact representatives covering
$C_K^1$ in the norm-one ideles, possible by compactness and openness
of the quotient map. For $t\ge0$ the finite support conditions
confine the summation variables to one fixed fractional ideal
$\mathfrak b$. On the archimedean space the representatives and
their inverses have uniformly bounded operator norms. An invariant
derivative of the summands is estimated by Schwartz seminorms
of finitely many derivatives with polynomial coefficients.
The remaining sum is bounded, for $M>[K:\Q]$, by
\[
  C_M\sum_{0\ne\xi\in\mathfrak b}
       (1+e^{t/[K:\Q]}\|\xi\|)^{-M}
  \le C'_M e^{-Mt/[K:\Q]} ,
\]
where $\|\cdot\|$ is a Euclidean norm in the archimedean embedding
and the constants can be taken proportional to the indicated
seminorms. The Fourier transform is continuous on these test spaces.
Equation~\eqref{glob:tate} handles $t\le0$ with both moments zero.
Taking $M$ arbitrarily large absorbs $e^{t/2}$ and all weights.
Thus vanishing of the required derivatives passes to the limit.

To attain the exact order in the scalar case, choose a product test
$\Phi$ with nowhere zero normalized local integrals on the component
of $\chi_v|\cdot|_v^s$ at every place. This is
\cite[Theorem 4.18(d) and proof of Theorem 5.22]{Poonen}, using
$1_{\mathcal O_v}$ at almost all finite places. If $\chi\ne1$,
take a norm-one idele $a$ with $\chi(a)\ne1$. The test
\[
       \frac{\lambda_a\Phi-\Phi}{\chi(a)-1}
\]
has both moments zero and the same zeta integral on this component.
Indeed the two moments transform by $1,|a|$, while the integral
transforms by $\chi(a)|a|^s$. For $\chi=1$ let
$D\Phi=\left.\frac{d}{dh}\lambda_{\sigma(h)}\Phi\right|_{h=0}$
using the specified archimedean lift of $\sigma(h)$. The derivative
exists in the Schwartz space. The moments of $D\Phi$ are zero
and $\epsilon_1(\Phi)$, respectively, and the zeta integral is
multiplied by $s$. Hence $D(D-1)\Phi$ has both moments zero and
multiplies the zeta integral by exactly $s(s-1)$. In both cases the
resulting centered transform is $D_0$ times a nowhere zero entire
function. In particular, for $\chi=1$, write this multiplier as
$b(z)$. At either removed pole $\beta\in\{0,1\}$ the transform
has value
\[
 b(\beta-\tfrac12)(2\beta-1)
    \operatorname{Res}_{s=\beta}\Lambda_{\mathbf 1}(s,1)\ne0.
\]
Thus the two moment conditions leave no forced zero at the
former poles.

Finally, in either construction, smoothing multiplies the transform
by $\mathcal M_\chi\kappa$. With
$\kappa(k\sigma(t))=\chi(k)^{-1}e^{-z_0t}\eta(t)$ and a compact
smooth $\eta$ of integral one this multiplier has value $1$ at
$z_0$. Averaging over $U\subset\ker\chi$ and projecting by
$\Pi_\chi$ preserve the transform. All derivatives at a point are
continuous, so closure preserves the lower bound on orders.
Conversely the chosen generator gives equality there. Divisibility
as entire functions follows by removing the singularities in the
quotient by $D_0$ at its isolated zeros.
\end{proof}

\subsection{Finite quotients and the continuous dual}

For a zero $\rho$ write $z_\rho=\rho-1/2$ and
$m_\rho=\ord_{z_\rho}D_0$. The jet of length $m$ of a function at
$z$ means its Taylor polynomial at $z$ modulo the $m$th power of
the local variable. On a continuous complex-linear dual the
transpose is denoted by a prime, with no complex conjugation.

\begin{theorem}[Zero jets with multiplicity]\label{thm:aut-zero-jets}
For any finite set of distinct zeros $\rho_1,\ldots,\rho_r$ the map
\begin{equation}\label{glob:finite-jets}
 \begin{aligned}
 Q_{\pi,\chi}^{\exp}&\longrightarrow
     \bigoplus_{i=1}^r\C[\eps_i]/(\eps_i^{m_{\rho_i}}),\\
 [f]&\longmapsto
   \left(\sum_{j=0}^{m_{\rho_i}-1}
    \frac{\mathcal M_\chi^{(j)}f(z_{\rho_i})}{j!}\eps_i^j\right)_i
 \end{aligned}
\end{equation}
is a continuous surjection. It intertwines $R_h$ with multiplication
by $e^{h(z_{\rho_i}+\eps_i)}$ on the $i$th summand. For every
$z\in\C$ and $N\ge1$ the kernel of $(A'-z)^N$ on the continuous
dual of $Q_{\pi,\chi}^{\exp}$ has dimension
$\min(N,\ord_z D_0)$. In particular the full generalized
eigenspace at a zero has dimension equal to its multiplicity.
\end{theorem}

\begin{proof}
Proposition~\ref{glob:orders} gives descent of the evaluations and
\eqref{glob:translation} gives the action on them. To prescribe the
jets, multiply their germs by $e^{-z^2}$ and choose a polynomial $p$
having those new jets. The congruences are soluble by the Chinese
remainder theorem since the centers are distinct. Then $e^{z^2}p(z)$
lies in $\mathcal H_\infty$ and has all the original jets.
Lemma~\ref{glob:mellin-homeomorphism} produces a preimage.

Pull a generalized eigenfunctional back to $\cS_\infty$. On
$C_c^\infty(\R)$ its restriction is a distribution $u$ with
$(\partial_t-z)^Nu=0$ by the sign of $A$. Thus
$\partial_t^N(e^{-zt}u)=0$. A distribution with derivative zero
is constant, since every test of integral zero is a derivative
of a compact smooth test. Iterating this observation shows that
$e^{-zt}u$ is a polynomial of degree less than $N$. Compact smooth
tests are dense in $\cS_\infty$ by multiplication with $\eta(t/R)$,
where $\eta$ is compactly supported and equal to one near zero.
One extra exponential weight bounds the discarded tails, also after
differentiating the cutoff. Consequently the functional is a linear
combination of the evaluations $F_f^{(j)}(z)$ for $0\le j<N$ on
the radial space.

Write $m=\ord_z D_0$. The evaluations with $j<m$ annihilate
$P_{\pi,\chi}$ and are linearly independent by interpolation.
If the largest index of a nonzero coefficient $a_j$ were $j\ge m$,
choose $p\in P_{\pi,\chi}$ of exact order $m$ at $z$, and write
$B=\mathcal M_\chi p$. Evaluation of the combination on $R_hp$
gives $e^{hz}$ times a polynomial in $h$ with leading term
\[
     a_j\binom jm B^{(m)}(z)h^{j-m}.
\]
This is nonzero for some $h$, contradicting annihilation of the
translation-invariant subspace. Finally the transpose of $A-z$
takes the $j$th derivative evaluation to $j$ times the preceding
one, proving the stated kernel formula.
\end{proof}

For rank one the finite surjections agree with those of
\cite[\S19, in particular (69) and Theorem 19.2]{AWC2026} on the
common tests. In higher rank the polynomially weighted Hilbert
construction of \cite[Theorem 8.1, p.~366]{ArchJL2023}
detects the
critical-line zeros. For weight parameter $\delta>1$ it records
the largest integer $m\le m_\rho$ with $m<(1+\delta)/2$.
In \eqref{glob:seminorms} continuity of a Mellin jet is
available at any complex parameter by increasing the exponential
weight. Theorem~\ref{thm:aut-zero-jets} gives all finite quotient
maps. Recovering the entire quotient from the family of maps also
requires a statement about their common kernel and the topology
of their joint image.

\begin{proposition}[Reflection]\label{glob:reflection}
Inversion $\mathcal J f(c)=f(c^{-1})$ induces an isomorphism
$Q_{\pi,\chi}^{\exp}\simeq Q_{\widetilde\pi,\chi^{-1}}^{\exp}$
reversing norm translations. Composition with complex conjugation
gives an antilinear involution on the original component, inducing
$z\mapsto z^*=-\bar z$ on the evaluation parameters.
\end{proposition}
\begin{proof}
Inversion is continuous at each level, sends $R_h$ to $R_{-h}$
by conjugation and commutes with convolution in the sense
$\mathcal J(f*g)=(\mathcal J f)*(\mathcal J g)$. Equation
\eqref{glob:poisson-id} and Fourier inversion identify the two
closed spans. For the scalar case \eqref{glob:tate} has the same
effect after applying $C$ because both moments vanish and Fourier
transform exchanges them. Complex conjugation of the local fibre
integrals replaces $\pi$ by $\overline\pi\simeq\widetilde\pi$ by
unitarity, and conjugates the basic data as well. Therefore
$\overline{\mathcal J f}$ belongs to the original component
whenever $f$ does, and it preserves its relation space. Directly,
\[
 \mathcal M_\chi(\overline{\mathcal J f})(z)
             =\overline{\mathcal M_\chi f(-\bar z)} .
\]
The map squares to the identity already on the test functions.
\end{proof}

\section{The Poisson quotient in ordinary sheaf cohomology}\label{glob:sheaf}

The cohomological construction uses the relation space as a
boundary condition. Return to uncentered functions by putting
\[
 E_u=C^{-1}E,\qquad P_{\pi,u}=C^{-1}P_\pi,\qquad
 Q_{\pi,u}=E_u/P_{\pi,u}.
\]
On these spaces use $\lambda_a f(c)=f(a^{-1}c)$. Under $C$ the
action $|a|^{-1/2}\lambda_a$ becomes the centered translation.
The following comparison takes place on the ordinary site of open
sets, in sheaves of complex vector spaces. In particular the constant
sheaf $\Delta B$ has locally constant sections with values in $B$.
The topology on the function spaces has already entered through
the formation of the closed relation space. We use the underlying vector spaces for sheaf cohomology.

\subsection{The two boundary conditions}

Recall the charts and valuation covers from
\cite[Definitions 5.1, 5.3 and 5.5, Theorem 5.4]{AWC2026}. Let
$j_v:K_v^\times\to C_K$ be induced by the single idele coordinate.
Set
\[
 N_v=(C_K\times K_v)/K_v^\times,\qquad
 (c,x)\cdot b=(cj_v(b),b^{-1}x).
\]
The puncture $x\ne0$ is $C_K$ via $[c,x]\mapsto cj_v(x)$.
Gluing the charts by these maps gives $Y_K$. The union $U_f$ of
the finite charts and the union $U_a$ of the infinite charts have
intersection $C_K$.

At a finite place the quotient by $\mathcal O_v^\times$ alone is
a principal $\Z$-cover of $N_v$. The deck shift by $m$ acts by
\[
 [c,x]\cdot m=[cj_v(\varpi_v)^m,\varpi_v^{-m}x].
\]
On the puncture its frame is $(cj_v(x),-\ord_v x)$. Use the
associated local system with fibre $E_u$ and identifications
\[
      (p\cdot m,e)\sim(p,T_v^m e),\qquad
      T_v=\lambda_{j_v(\varpi_v)} .
\]
Fix a uniformizer at each such place. For an infinite place $w$
write $i_w:C_K\hookrightarrow N_w$ for the puncture inclusion
and form the pushout
\begin{equation}\label{glob:pushout}
 \Delta P_{\pi,u}\amalg_{\,i_{w!}\Delta P_{\pi,u}}
                              i_{w!}\Delta E_u .
\end{equation}
The first arrow is the counit for the open inclusion and the other
is induced by $P_{\pi,u}\subset E_u$. On the puncture the pushout
is $\Delta E_u$, and on the zero orbit its stalk is $P_{\pi,u}$.
Glue the sheaves in the puncture frames by the identity, and call
the result $\mathscr F_\pi$. On the base use multiplication by an
idele class and on the fibres use the corresponding translation.
These operations commute with every $T_v$ and preserve the arrows
of \eqref{glob:pushout}. Equivariance below refers to these maps
for each group element.

\begin{theorem}[Sheaf comparison]\label{thm:aut-sheaf}
There is an equivariant morphism of complexes in the derived category
of complex vector spaces
\[
 [P_{\pi,u}\hookrightarrow E_u]\longrightarrow
                        R\Gamma(Y_K,\mathscr F_\pi)
\]
inducing an injection
$\iota_\pi:Q_{\pi,u}\hookrightarrow H^1(Y_K,\mathscr F_\pi)$.
Let $G=C_K^1/(C_K^1)^\circ$, and let $D_a$ be the subgroup of $G$
generated by the images of $j_w(-1)$ at the real places. Write
$\operatorname{LC}$ for locally constant functions. Then
\begin{equation}\label{glob:mv-kernel}
 \begin{aligned}
 &\ker\big[H^1(Y_K,\mathscr F_\pi)\longrightarrow
       H^1(U_f,\mathscr F_\pi)\oplus H^1(U_a,\mathscr F_\pi)\big]\\
 &\hspace{25mm}\simeq
  \operatorname{LC}(G,E_u)\big/
                      \operatorname{LC}(G/D_a,P_{\pi,u}).
 \end{aligned}
\end{equation}
Here $\iota_\pi$ sends a class to a constant function. Haar mean
followed by reduction modulo $P_{\pi,u}$ is a left inverse on
\eqref{glob:mv-kernel}.
\end{theorem}

\begin{proof}
The calculation extends \cite[Proposition 21.1]{AWC2026}. First a
puncture section factors through the map $\nu:C_K\to G$ taking
$k\sigma(t)$ to the component of $k$. Indeed both the norm direction
and $(C_K^1)^\circ$ are connected. The function on the compact
profinite group $G$ has finite range and factors through a finite
quotient, since each fibre is a union of open cosets and a finite
subcover suffices.

Fix a finite place and put $b=j_v(\varpi_v)$. For a section extending
over $N_v$ and any $c\in C_K$, the sequence $[c,\varpi_v^m]$ in the
cover tends to $[c,0]$ as $m\to+\infty$. In the lifted frame the
section is eventually equal to one vector $e\in E_u$. The puncture
frame has second coordinate $-m$, so the puncture value satisfies
\[
                 f(cb^m)=T_v^{-m}e
                 \qquad\text{for all sufficiently large }m .
\]
Two of these values agree by finiteness. Thus $T_v^j e=e$ for some
$j>0$. Iterating translates the log norm of the argument by
$j\log q_v$ each time, and $e$ tends to zero at this end. Hence
$e=0$. In the finite quotient through which $f$ factors, arbitrarily
large positive powers of $\nu(b)$ are the identity. This gives $f(c)=0$ for
every $c$. The puncture is dense in the chart, so a locally constant
section in a covering frame vanishing on the puncture is zero.
In particular $\Gamma(U_f,\mathscr F_\pi)=0$.

Near $[c,0]$ in an infinite chart a section agrees with the image
of a constant $p\in P_{\pi,u}$, by the description of the stalk.
Along the paths $[c,r]$ and $[c,ru]$, with $r>0$ and $|u|_w=1$,
the puncture values are constant by connectedness. Letting $r$
decrease to zero gives $f(c)=f(cj_w(u))=p$. Only real signs can
contribute to the component group. Conversely, given a locally
constant $P_{\pi,u}$-valued function on $G/D_a$, evaluate it on
the image of $\nu(c)$ at $[c,x]$ on every infinite chart. This
descends because $j_w(K_w^\times)$ maps trivially to $G/D_a$,
and the quotient topology gives local constancy. The map from
$\Delta P_{\pi,u}$ to the pushout then gives an extension.
Injectivity of $P_{\pi,u}\to E_u$ gives uniqueness, since its
boundary values are determined by the puncture. This proves that
the restriction from $U_a$ identifies its sections with the
denominator of \eqref{glob:mv-kernel}.

Take the differential of the two-open cover to be finite restriction
minus archimedean restriction. Send $p$ in degree zero to the pair
$(0,-p)$ of constant sections and $e$ in degree one to the constant
puncture section $e$. This is a chain map to the cover complex.
The natural map from this complex to derived sections can be
constructed by applying the same cover to a functorial flasque
resolution and totalizing. We use the differential
$d_{\rm cover}+(-1)^p d_{\rm res}$ in cover degree $p$, with
the connecting map given by the inclusion of the intersection
column in degree one. The Mayer--Vietoris sequence
\cite[Tags 01EB and 08BX]{Stacks} identifies its degree-one map on
the cokernel with the connecting injection. This gives
\eqref{glob:mv-kernel} without any acyclicity assumption on either
open. The Haar mean on $G$ is a finite sum on each locally constant
function and sends the denominator into $P_{\pi,u}$. It fixes
constants, proving the assertion about the left inverse. All the
maps commute with simultaneous translations of argument and fibre.
\end{proof}

Two features of the construction can be read directly from this
proof. Averaging the finitely many base translates of a representative
shows that the constant classes in \eqref{glob:mv-kernel} are exactly
the invariants for $C_K^1$ acting on the argument alone. Also, if the
finite monodromies are made trivial in the same puncture frames,
every constant section extends to $U_f$ and its connecting class
vanishes.

\begin{corollary}\label{glob:cup}
For any two such coefficients and $x\in Q_{\pi,u}$,
$y\in Q_{\pi',u}$,
\[
 \iota_\pi(x)\smile\iota_{\pi'}(y)=0
 \quad\text{in }\
 H^2(Y_K,\mathscr F_\pi\otimes_{\C}\mathscr F_{\pi'}).
\]
This also holds on conjugating one of the two classes and its
coefficient sheaf.
\end{corollary}
\begin{proof}
In fact the assertion holds for the two restriction kernels in
\eqref{glob:mv-kernel}. Write $j_b:U_b\hookrightarrow Y_K$ for
$b=f,a$ and set
\[
 K_b(\mathscr G)=\operatorname{fib}\big(
        \mathscr G\longrightarrow Rj_{b*}j_b^{-1}\mathscr G\big).
\]
The support triangle \cite[Tag 0G72]{Stacks} gives a lift of the
first class to $H^1(Y_K,K_f(\mathscr F_\pi))$ by its vanishing
on $U_f$, and of the second to $H^1(Y_K,K_a(\mathscr F_{\pi'}))$
by its vanishing on $U_a$. Each complex restricts to zero on
its defining open. Since these opens cover $Y_K$, the derived
tensor of the complexes has zero stalks everywhere. Naturality
of cup product \cite[Tag 0FKU]{Stacks} gives the conclusion, since
tensor product of sheaves of complex vector spaces is exact on
stalks. Restriction commutes with conjugation. This is the support
argument of \cite[Proposition 21.2]{AWC2026}.
\end{proof}

Any linear trace applied to this ordinary cup product also vanishes.
Section~\ref{out:prod} considers products pulled back from
the two different factors of a product space.

\subsection{A retraction on the invariant component}\label{glob:retraction}

The mean in Theorem~\ref{thm:aut-sheaf} is defined on a restriction
kernel. The pointed construction of \cite[Proposition 21.4]{AWC2026}
extends its projection to the invariant coefficient component
under a condition on a difference operator.
Write $\Pi_D$ for averaging the \emph{coefficient} action over
$C_K^1$, and put $Q_{\pi,u,D}=\Pi_D Q_{\pi,u}$. For a finite $v$
fix $b=j_v(\varpi_v)$ and let $d$ be the order of the image
of $b$ in $\pi_0(C_K/V)$, where $V=\prod_{v'\nmid\infty}\mathcal O_{v'}^\times$.
Put $T=T_v^d$. On uncentered norm functions this is translation of
the argument from $t$ to $t+d\log q_v$.

\begin{proposition}\label{glob:pointed}
For any infinite $w$ the two-place construction gives an equivariant
map
\[
 B_{v,w}:H^1(Y_K,\mathscr F_\pi)\longrightarrow
         E_u/(T-1)P_{\pi,u},\qquad
 B_{v,w}\iota_\pi[e]=[-(T-1)e].
\]
If $T-1$ is a continuous automorphism of $Q_{\pi,u,D}$, then
\[
 r_{v,w}=-(T-1)^{-1}\Pi_D\operatorname{pr}B_{v,w},
 \qquad r_{v,w}\iota_\pi=\Pi_D ,
\]
where $\operatorname{pr}$ denotes passage to $Q_{\pi,u}$. On
\eqref{glob:mv-kernel} this retraction is the Haar mean followed by
reduction modulo $P_{\pi,u}$ and projection by $\Pi_D$.
\end{proposition}
\begin{proof}
We detail why the pointed computation in
\cite[proof of Proposition 21.4, pp.~52--53]{AWC2026} applies with
the new subspace. Pass to the quotient by $V$ on the base alone.
The sheaf is a pullback from this quotient. Indeed, for each finite
$v'$ the valuation cover maps to
$(C_K/V)\times(\Z\cup\{+\infty\})$ by
$[c,x]\mapsto(cV,\ord_{v'} x)$, with $\ord_{v'} 0=+\infty$.
The map is equivariant for the deck shifts and preserves the
puncture frame. Log norm intervals of width less than $\log q_{v'}$
trivialize the downstairs cover. The map to its pullback is
an isomorphism because it is a map of $\Z$-torsors.
Inverse image also preserves the
pushout and extension by zero in \eqref{glob:pushout}. The orbit
map is proper on each Hausdorff chart with profinite fibres.
Proper base change \cite[Tag 09V6]{Stacks} identifies higher direct
images of the pullback with zero on stalks, by disjoint clopen
refinement on each fibre. Averaging the locally constant values
on each orbit splits the pullback unit. Locally this is a finite
sum of sections downstairs, by choosing a finite clopen partition
of $V$ on which representatives of the section are fixed near a
given orbit, and then shrinking the neighbourhood by compactness.
In particular averaging preserves the constant connecting classes.

Downstairs put $G_V=C_K/V$. The finite chart is the quotient of
$G_V\times(\Z\cup\{+\infty\})$ by
$(c,n)\cdot m=(cb^m,n-m)$, where the endpoint has the positive
tails as neighbourhoods. Project to the first coordinate modulo
$\langle b\rangle$ and use the component $O$ of $1$ in this compact
abelian Lie group. On $O$ the descended local system has fibre
$E_u$ and monodromy $T_v^{\nu(\alpha)}$ for a loop $\alpha$ whose
lift starting at $1$ ends at $b^{\nu(\alpha)}$. Indeed the
identification $(p\cdot m,e)\sim(p,T_v^m e)$ gives this sign.
Since $b^m$ is reachable from $1$ exactly when $d\mid m$, the
image of $\nu$ is $d\Z$.
On the preimage of $O$ the derived sections are those of this
local system on $O$. To recall the calculation, over a contractible
coordinate box the compact nonnegative tail has no higher
cohomology by proper base change and the remaining discrete levels
give a product of copies of the sections on the box. The direct
image thus consists of sequences eventually constant at the positive
end. Evaluation at the endpoint splits off the constant sequences.
On its kernel a loop of degree $d$ acts by a shift with invertible
coefficient. For a forward shift the inverse of the difference
$a_n\mapsto a_n-Sa_{n+d}$ is
$b_n\mapsto\sum_{j\ge0}S^j b_{n+jd}$, finite at each $n$.
The reverse shift gives the same invertibility. Since $\nu/d$
is surjective, a loop of degree $d$ can be included in a lattice
basis of $\pi_1(O,1)$. On the torus a good cover trivializes the
local system on contractible intersections. Its \v Cech complex
therefore computes both sheaf and singular cohomology with these
coefficients. The universal cover of the torus gives the
tensor product of the circle resolutions, computing cohomology
with local coefficients \cite[\S3.H, pp.~328, 333--334]{Hatcher2002}.
On the kernel the corresponding cochain complex is contractible.
Indeed contraction in the degree-$d$ direction followed by the
inverse difference is a homotopy, since this inverse commutes
with all other differences. This comparison, induced by pullback,
respects evaluation in the puncture frame over $1$.

In the infinite chart pull back to $[0,1]$ by $r\mapsto[1,r]$.
For $j:(0,1]\hookrightarrow[0,1]$, the extension by zero
$j_!\Delta B$ has zero cohomology on the interval by the exact
sequence from $j_!\Delta B$ to $\Delta B$ to the skyscraper at $0$
with fibre $B$. In the pulled-back pushout the counit
$j_!\Delta P_{\pi,u}\to\Delta P_{\pi,u}$ is injective on stalks.
The short exact sequence for the pushout thus identifies
its derived sections with $P_{\pi,u}$ and evaluation at $1$ with
the inclusion into $E_u$. Restrict
the cover diagram to these two pieces with evaluations at the
common point $1$. The homotopy fibre of the difference of the
evaluations has degree-one classes represented in pointed group
cochains by
\[
 (u,e)\in Z^1(\pi_1(O,1),E_u)\oplus E_u,\qquad
 (u,e)\sim (u,e)+\big((T_v^{\nu(\cdot)}-1)a,\ a-p\big),
 \quad a\in E_u,\quad p\in P_{\pi,u}.
\]
Here the loop action uses transport from the initial frame to the
terminal frame. In degree zero the cochain differential is
$a\mapsto(\alpha\mapsto T_v^{\nu(\alpha)}a-a)$.
A loop $\gamma$ of degree $d$ gives the well-defined map
$(u,e)\mapsto[u(\gamma)-(T-1)e]$, since the displayed change
of representative adds $(T-1)p$ to the output. Its value on a constant
connecting class follows by taking $(0,e)$. For a loop $\alpha$
of degree zero, commutation with $\gamma$ makes $u(\alpha)$ fixed
by $T$, hence zero by the decay argument of
Theorem~\ref{thm:aut-sheaf}. Thus the choice of $\gamma$ of that
degree is immaterial.

The maps so far commute with coefficient translations. A path of
base translations in $G_V^\circ$ lifts on the covers and preserves
the puncture of \eqref{glob:pushout}. The pullbacks along its two
endpoints act alike on cohomology, since the interval projection
induces an isomorphism on derived sections of pulled-back sheaves
by proper base change on charts. Average the pointed map downstairs
over the finite group of components of $G_V$ and then precompose
with the orbit average from upstairs. The result is base-invariant
and preserves the computed value on constants. This gives $B_{v,w}$.
Finally $(T-1)P_{\pi,u}\subset P_{\pi,u}$, and
$\Pi_D$ commutes with $T$. Applying the formula for $r_{v,w}$ to
the computed value of $B_{v,w}\iota_\pi$ proves the identity.
On \eqref{glob:mv-kernel} base invariance allows us to average
the finitely many translates of any representative before applying
$r_{v,w}$. The average is constant, giving the claimed formula there.
\end{proof}

For the scalar coefficient \cite[Proposition 21.3]{AWC2026} proves
the required automorphism by periodization.

\subsection{Tensor products and multiplicity}

The comparison above is additive for finite direct sums of complexes.
A tensor product of arithmetic coefficients requires its
own Euler spaces. At an unramified place the eigenvalues multiply,
so that the $k$th power traces multiply. On a tensor product of two
translation quotients of parameters $z,z'$ the action is by
$e^{h(z+z')}$. These operations occur at different stages of the
construction.

\begin{proposition}\label{glob:tensor}
An assignment taking the coefficient unit to its scalar middle
Poisson quotient cannot be strong monoidal for the ordinary tensor
product of complex representations with tensor unit $\C$.
\end{proposition}
\begin{proof}
A strong monoidal functor has to preserve the tensor unit up to
isomorphism. The scalar quotient already has infinitely many
distinct zero parameters on its trivial character component.
To prove this, take the
product of the finite integral balls and the archimedean Gaussians
in \cite[Propositions 12.3 and 12.4]{AWC2026}. Apply the operator
$D(D-1)$ from Proposition~\ref{glob:orders} and project to the
trivial character. The centered transform is
$s(s-1)\Lambda_{\mathbf 1}(s,1)$ times a nonzero constant and a
conductor exponential. In the lattice bound of Proposition~\ref{glob:orders},
a polynomial times a Gaussian and its Fourier transform give
$O(\exp(-c e^{2|t|/[K:\Q]}))$ at both ends for some $c>0$.
Indeed every nonzero lattice vector has norm bounded below and
half the Gaussian exponent suffices to sum the lattice tail.
Thus on $|s|\le R$ the transform is $O(\exp(C(R+1)^2))$,
by bounding the decaying factor by a Gaussian in $t$.
If the entire function had only finitely many zeros, Hadamard
factorization would
give a polynomial times the exponential of a polynomial. On the
positive real axis its log modulus equals
$\tfrac12[K:\Q]s\log s+O(s)$ by Stirling's formula and
$\zeta_K(s)\to1$. This is incompatible with a real polynomial
plus $O(\log s)$. By Theorem~\ref{thm:aut-zero-jets} the scalar
quotient has finite-dimensional quotients of arbitrarily large
dimension, which rules out the one-dimensional unit.
\end{proof}

There are also two conventions for direct sums. Taking the direct
sum of Poisson complexes retains the individual translation blocks.
Taking the quotient associated with the product of entire completed
functions uses the sum of the orders at a common zero. In particular two independent length-one jets at
the same parameter have the same trace as a single length-two jet
but a different action of $A$. For meromorphic functions the signed
orders add, so a zero and a pole may cancel. If a tensor product admits an
automorphic realization, the corresponding theta functions use that
representation and its own Fourier transform.

\section{The explicit formula with coefficients}\label{glob:explicit}

We now compare the arithmetic terms with the distribution of zeros
and poles on a fixed character component. The calculation also applies
to data given directly by their Euler and gamma factors. In this
generality the analytic hypotheses must be imposed separately.

\subsection{Completion and tests}

Write $\ell_v=\log q_v$ for a finite place. Assume
\begin{equation}\label{glob:completion}
 \begin{aligned}
 L(s)&=\prod_{v\nmid\infty}\det(1-q_v^{-s}A_v\mid D_v)^{-1},
 &a_v(k)&=\Tr(A_v^k\mid D_v),\\
 \Lambda(s)&=\mathfrak c^{\,s/2}\prod_{\nu=1}^D
                 \Gamma_\R(s+\mu_\nu)L(s),
 &\Gamma_\R(s)&=\pi^{-s/2}\Gamma(s/2),\\
 \Lambda(s)&=\epsilon\,\overline{\Lambda(1-\bar s)},
 &|\epsilon|&=1 .
 \end{aligned}
\end{equation}
Here $\mathfrak c>0$ and the shifts are fixed. The Euler product
and its logarithmic series converge absolutely sufficiently far
to the right. Assume meromorphic continuation to $\C$, finitely
many poles, finite order after their removal and a fixed vertical
strip containing all zeros and poles. In the usual normalization
for a rank $d$ coefficient with conductor ideal $\mathfrak f$ the
conductor parameter is
$\mathfrak c=|\Disc K|^d\Nm_{K/\Q}\mathfrak f$.
Every local space, shift and conductor in \eqref{glob:completion}
refers to the twisted coefficient when a twist is present. In
particular, at a ramified place the Euler space can change under
twisting. Expanding the determinant and then differentiating on
a slightly smaller half-plane gives
\begin{equation}\label{glob:power-traces}
 -\frac{L'}{L}(s)=\sum_{v\nmid\infty}\sum_{k\ge1}
                   \ell_v a_v(k)e^{-ks\ell_v}.
\end{equation}
For instance, for the unit coefficient $a_v(k)=1$ at every finite
place. For the coefficient of a unitary character ramified at $v$,
the local factor is $1$ and all these power traces vanish there.

For $h\in C_c^\infty(\R)$ write
\[
 H_h(s)=F_h(s-\tfrac12),\qquad
 Z_\Lambda(h)=\sum_{\rho}m_\rho H_h(\rho),\quad
 P_\Lambda(h)=\sum_{\beta}p_\beta H_h(\beta),\quad
 I_\Lambda(h)=P_\Lambda(h)-Z_\Lambda(h) .
\]
The indices run over distinct zeros and distinct poles respectively
and the orders $m_\rho,p_\beta$ are positive. This sign of
$I_\Lambda$ places the middle cohomology in degree one.
Finite order and Jensen's formula give a polynomial counting bound
for the zeros with multiplicity. Integration by parts on the fixed
strip therefore proves absolute convergence of the zero sum,
uniformly on bounded sets of tests with common compact support.

\begin{lemma}\label{glob:log-bounds}
On any fixed vertical strip there are horizontal segments crossing
the strip at heights tending to $+\infty$ and $-\infty$ along
which $\Lambda'/\Lambda$ is polynomially bounded in the height.
\end{lemma}
\begin{proof}
Multiply $\Lambda$ by the polynomial removing its poles and
separate a possible zero at zero. For the remaining entire function
choose a Hadamard product of genus $g$ so large that
$\sum_{\rho\ne0}|\rho|^{-g-1}<\infty$. Besides a polynomial and
the rational contributions of the separated points, the logarithmic
derivative is a sum of $s^g/(\rho^g(s-\rho))$. If the counting
bound is $O(T^B)$, delete intervals of radius $n^{-B-2}$ about the
ordinates of zeros of modulus at most $3n$ from $[n,n+1]$ and
$[-n-1,-n]$. The deleted length is $O(n^{-2})$, so both intervals
have a remaining height for large $n$. At those heights the terms
with $|\rho|\le3n$ are polynomially bounded individually and in
number. For $|\rho|>3n$ the sum of absolute values is at most
$2|s|^g\sum|\rho|^{-g-1}$ for all large $n$, uniformly in the
strip. This proves the bound also after restoring the separated
factors.
\end{proof}

\subsection{Finite places, the conductor and the archimedean constant}

For Euler's constant $\gamma$ and a complex shift $\mu$ define
\begin{equation}\label{glob:arch}
 \begin{aligned}
 \mathcal A_\mu(h)={}&-(\gamma+\log\pi)h(0)\\
 &+\int_0^\infty
  \frac{2h(0)e^{-2x}-h(x)e^{-(\mu+1/2)x}
              -h(-x)e^{-(\bar\mu+1/2)x}}{1-e^{-2x}}\,dx .
 \end{aligned}
\end{equation}
The numerator is $O_h(x)$ at zero and the terms with $h(\pm x)$
have compact support. This is an ordinary convergent integral, even
for a complex shift with $\Re\mu\le-1/2$.

\begin{theorem}[Complete explicit formula]\label{glob:explicit-theorem}
With the hypotheses of \eqref{glob:completion},
\begin{equation}\label{glob:formula}
 \begin{aligned}
 Z_\Lambda(h)-P_\Lambda(h)
   ={}&(\log\mathfrak c)h(0)+\sum_{\nu=1}^D\mathcal A_{\mu_\nu}(h)\\
   &-\sum_{v\nmid\infty}\ell_v\sum_{k\ge1}q_v^{-k/2}
       \big\{a_v(k)h(k\ell_v)+\overline{a_v(k)}h(-k\ell_v)\big\}.
 \end{aligned}
\end{equation}
All finite places occur with their actual Euler spaces. For each
test only finitely many finite-place terms are nonzero.
\end{theorem}

\begin{proof}
Choose a line $\Re s=c$ to the right of the zero and pole strip,
where \eqref{glob:power-traces} converges absolutely and
$c+\Re\mu_\nu>0$ for each $\nu$. Enlarge $c$ so that $1-c$
is to the left of the strip. Integrate
$(\Lambda'/\Lambda)(s)H_h(s)$ around the positively oriented
rectangle with these sides and heights as in
Lemma~\ref{glob:log-bounds}. After division by $2\pi i$ the
residue sum tends to the left side of \eqref{glob:formula}.
Rapid decrease of $H_h$ makes the horizontal integrals tend to
zero. Write $B=\Lambda'/\Lambda$. The functional equation gives
$B(1-s)=-\overline{B(\bar s)}$. Reversing the left vertical
integral therefore gives
\begin{equation}\label{glob:right-line}
 \frac{1}{2\pi i}\int_{\Re s=c}
   \big\{B(s)H_h(s)+\overline{B(\bar s)}H_h(1-s)\big\}\,ds ,
\end{equation}
with both terms integrated upwards. The conjugation appears in
the coefficients also for complex tests, with no conjugation of $h$.

Fourier inversion gives, for real $y$,
\[
 \frac{1}{2\pi i}\int_{\Re s=c}e^{-sy}
 \begin{pmatrix}H_h(s)\\ H_h(1-s)\end{pmatrix}\,ds
   =e^{-y/2}\begin{pmatrix}h(y)\\ h(-y)\end{pmatrix}.
\]
At $y=0$ the two conductor contributions add to
$(\log\mathfrak c)h(0)$. Substituting \eqref{glob:power-traces}
and taking $y=k\ell_v$ gives the displayed finite sum. Absolute
convergence on the line permits the substitution. A norm bound
$q_v^k\le e^{\sup_{x\in\supp h}|x|}$ for a nonzero summand proves
finiteness.

For the remaining terms use the digamma expansion
\cite[(5.7.6)]{ArchDLMF},
\[
 \frac{\Gamma_\R'}{\Gamma_\R}(s+\mu)
  =-\frac{\gamma+\log\pi}{2}
    +\sum_{n=0}^\infty\left(\frac1{2(n+1)}
                              -\frac1{s+\mu+2n}\right).
\]
Each difference on the right is bounded on the line by
$C_{\mu,c}(1+|\Im s|)/(n+1)^2$ by taking a common denominator.
This justifies termwise integration against either transform in
\eqref{glob:right-line}, with $\bar\mu$ used in the second one.
Inserting the Laplace integral for $1/(s+\mu+2n)$ and using Fourier
inversion gives
\[
 \frac1{2\pi i}\int_{\Re s=c}
     \frac{H_h(s)}{s+\mu+2n}\,ds
       =\int_0^\infty h(x)e^{-(\mu+1/2+2n)x}\,dx .
\]
The double integral is absolutely convergent since
$c+\Re\mu+2n>0$ and $H_h(c+i\,\cdot\,)$ is integrable.
The reflected term uses $h(-x)$ and $\bar\mu$. After adding
the two constant terms of index $n$, the contribution at this
index is
\[
 \frac{h(0)}{n+1}
   -\int_0^\infty\!
       \big(h(x)e^{-(\mu+1/2)x}
          +h(-x)e^{-(\bar\mu+1/2)x}\big)e^{-2nx}\,dx .
\]
Represent the first term as
$\int_0^\infty 2h(0)e^{-2x}e^{-2nx}\,dx$. The combined numerator
now vanishes at zero, so the integral of its absolute value divided
by $1-e^{-2x}$ is finite. Summing the geometric series gives
\eqref{glob:arch}, including the stated constant.
\end{proof}

For $h=u*\widetilde w$, with
$\widetilde w(x)=\overline{w(-x)}$, the finite-place
contribution to $I_\Lambda$ is the sum over finite places $v$ of
\eqref{geom:prime}. Its sign in $I_\Lambda$ is plus, and individual
power traces may have either sign or be nonreal.
The central factor $q_v^{-k/2}$
comes from the shift of the Mellin variable. The orientation
of the second term is fixed by \eqref{glob:right-line}.

For a real shift $\mu$ with $a=\mu+1/2>0$, subtracting and adding
$h(0)$ in the two Laplace integrals gives
\begin{equation}\label{glob:green}
 -\mathcal A_\mu(h)=\big(\log\pi-\psi_{\Gamma}(a/2)\big)h(0)
      +\int_{\R}\frac{e^{-a|x|}}{1-e^{-2|x|}}
                           \big(h(x)-h(0)\big)\,dx ,
\end{equation}
where $\psi_\Gamma=\Gamma'/\Gamma$. The constant follows from
the same digamma series applied to $a/2$. The pair of shifts
$\mu,\mu+1$ for a complex gamma factor has combined kernel
$e^{-a|x|}/(1-e^{-|x|})$ and constant
$2\log(2\pi)-2\psi_\Gamma(a)$ by duplication. Consequently for
the real shifts of an integral pure Hodge realization the
archimedean term in $I_\Lambda$ agrees with
Theorem~\ref{thm:arch-green-complete}, including the diagonal
constant. Formula \eqref{glob:arch} continues to specify the
functional for more general twists. The identity contribution
from the conductor in $I_\Lambda$ is $-(\log\mathfrak c)h(0)$.
Together these terms give the coefficient version of the scalar
comparison in \cite[Proposition 22.4, Theorem 22.5 and \S22.4]{AWC2026}.

\subsection{Reflection and the sign of the pairing}

Since $H_{u*\widetilde v}(s)=F_u(s-\tfrac12)
\overline{F_v(\tfrac12-\bar s)}$, the zero contribution defines
\begin{equation}\label{glob:pairing}
 B_\Lambda(u,v)=\sum_\rho m_\rho
                  F_u(z_\rho)\overline{F_v(z_\rho^*)},
 \qquad z_\rho=\rho-\tfrac12,\qquad z_\rho^*=-\bar z_\rho .
\end{equation}
The functional equation preserves multiplicities under this
reflection. Reindexing the absolutely convergent sum shows that
$B_\Lambda$ is Hermitian. Put
\[
 \cD_\Lambda^0=\{u\in C_c^\infty(\R):
               F_u(\beta-\tfrac12)=0\ \text{for every pole }\beta\}.
\]
For $u,v\in\cD_\Lambda^0$,
\begin{equation}\label{glob:sign}
           I_\Lambda(u*\widetilde v)=-B_\Lambda(u,v).
\end{equation}
Only values at the poles are needed because a pole of order $p$
gives a simple pole of the logarithmic derivative with residue $-p$.
For the trivial scalar character the two values are $F_u(-1/2)$
and $F_u(1/2)$. They are the multipliers of convolution on the
two even terms of Proposition~\ref{glob:rank-one} after centering.

If every $z_\rho$ is imaginary, then
$B_\Lambda(u,u)=\sum_\rho m_\rho|F_u(z_\rho)|^2$.
A two-point reflection orbit contributes
$m_\rho(a\bar b+b\bar a)$ in its evaluation coordinates $a,b$.
The following section identifies the zero sum with the trace
of convolution by recovering the quotient from the jets and
proving nuclearity.

\section{Recovering the quotient from its zero jets}\label{syn}
A translation eigenfunctional tests one value of a transform.
Generalized eigenfunctionals test finitely many derivatives. Two
further questions arise. Do the resulting tests separate the quotient?
Which infinite collections of Taylor coefficients occur? An arbitrary
interpolation estimate at one zero can depend on the separation from
its neighbours. We give a description that allows neighbouring zeros
to be arbitrarily close.

Fix one angular character and put $z=s-1/2$. We work on this
component until the sum over characters in
Section~\ref{syn:uniform}. With the conventions of
\eqref{glob:transform} and \eqref{glob:translation}, write
\[
 \mathcal L u(z)=F_u(z)=\int_\R u(x)e^{zx}\,dx,\quad
 R_hu(x)=u(x-h),\quad z^*=-\bar z.
\]
Thus $\mathcal L(R_hu)=e^{hz}F_u$. We use
$\mathcal S_a$ for the space of smooth functions on $\R$ with seminorms
\[
 \sup_x e^{b|x|}(1+|x|)^N|u^{(j)}(x)|,\qquad 0\le b<a,\quad j,N\in\Z_{\ge0},
\]
where $0<a\le\infty$. In particular $\mathcal S_\infty$ is the
norm-variable test space with every exponential weight.
Its transform, and more generally the transform of $\mathcal S_a$,
is the Fr\'echet space $\mathcal H_a$ of functions holomorphic on
$S_a=\{|\Re z|<a\}$ with all seminorms
\begin{equation}\label{syn:seminorm}
 p_{b,N}(f)=\sup_{|\Re z|\le b}(1+|\Im z|)^N|f(z)|,
                  \qquad 0\le b<a,\quad N\in\Z_{\ge0},
\end{equation}
finite. The proof of Lemma~\ref{glob:mellin-homeomorphism} applies
with a weight $b'$ strictly between $b$ and $a$ in the integration
by parts. For the inverse integrate
$f(z)e^{-zx}\,dz/(2\pi i)$ upwards on either line $\Re z=\pm b'$,
$b<b'<a$, with sign chosen according to $x$. The horizontal segments
tend to zero by \eqref{syn:seminorm}. Powers of $z$ handle all
derivatives and Fourier inversion on the imaginary axis recovers
$f$ there, hence everywhere in $S_a$. Cutoffs on the time axis give density of compactly
supported smooth functions in $\mathcal S_a$.

\subsection{Closed invariant subspaces}
For background on mean-periodicity in several test spaces see
\cite[\S2, especially the discussion after Prop.~2.6]{FRS}. For $a=\infty$ the assertion below is the case of Gilbert's closed
ideal theorem for the algebra of smooth functions with all
exponential weights \cite[pp.~625--627, Theorems 2 and A]{Gilbert}.
The time domain seminorms give the same topology since a larger
exponential weight absorbs any polynomial. The sign of the
transform variable is reversed. A closed translation-invariant
subspace is a convolution ideal by integration against compactly
supported smooth functions and passage to the limit. Smooth
approximate identities with shrinking compact supports converge
in their action on this space by continuity of translations.
We give an argument that also works for finite open strips.

\begin{theorem}[Synthesis on open strips]\label{syn:ideals}
Let $P\ne0$ be a closed subspace of $\mathcal H_a$ stable under all
multipliers $e^{hz}$, $h\in\R$. Set $m_P(z)=\min_{0\ne g\in P}\ord_z g$,
with $\ord_z 0=+\infty$.
Then
\[
 P=\{f\in\mathcal H_a:\ord_z f\ge m_P(z)\text{ for every }z\in S_a\}.
\]
\end{theorem}
\begin{proof}
Suppose $f$ satisfies the displayed inequalities. Let $\ell$ be a
continuous linear functional annihilating $P$. It is bounded by a
constant times one $p_{b,N}$ with $0<b<a$. Choose finite numbers
$b<c<d<a$. We also evaluate $\ell$ on functions obtained by limits
in this seminorm. In particular, if $h\in P$ and $k\in\mathcal H_c$,
then $\ell(hk)=0$. Cut off the inverse transform of $k$. The resulting
products are integrals of $e^{xz}h$ against compactly supported smooth
densities, hence limits of Riemann sums in $P$. The products converge
in $p_{b,N}$ by the preceding transform description.

Fix $0\ne g\in P$. On $S_d$ it is bounded. Map this strip onto the
right half-plane by $w=\exp(i\pi z/(2d))$ and then to the unit disc.
Choose the disc origin away from the zeros of $g$. In the disc write
$g=B g_0$ with $B$ the Blaschke product of its zeros and $g_0$ bounded
and zero-free. For clarity, Jensen's formula gives
$\sum_j(1-|\zeta_j|)<\infty$ for the disc zeros counted with
multiplicity. The disc factors
$(|\zeta_j|/\zeta_j)(\zeta_j-\zeta)/(1-\bar\zeta_j\zeta)$ differ
from 1 on each compact set by $O(1-|\zeta_j|)$. Division of a
bounded function by any finite subproduct of its zeros preserves its
supremum bound by the maximum principle on expanding discs.
Passing to the limit proves the required bounded division.

Enumerate distinct zeros in $S_d$, keeping entire multiplicities
together. Write $B_{>n}$ for the tail product. For each of the first
$n$ points $z_i$, choose $h_i\in P$ attaining $m_P(z_i)$. Choose
polynomials $p_i$ so that
\[
 U=f B_{>n}-\sum_{i\le n} h_i B_{>n} e^{z^2}p_i(z)
\]
vanishes at every zero of $g$ to its full order. Indeed at $z_i$
divide out the common power of $z-z_i$ from $f$ and $h_i$ and
interpolate the remaining quotient times $e^{-z^2}$. Prescribe
vanishing to the full required orders at the other first points.
This is finite Hermite interpolation. The tail factor handles every
other zero. For finitely many zeros take all of them and a tail
equal to one. The function $U$ is bounded on $S_d$ and $U/B$ is
bounded by the division argument.

Harnack's inequality for $\log(C/|g_0|)$, with $C>\|g_0\|_\infty$,
gives on $|\Re z|\le c$
\[
 \log^+|U(z)/g(z)|\le C_1+C_2\exp(\pi|\Im z|/(2d)).
\]
In fact the Harnack factor at $w$ relative to $1$ is at most
$|w+1|^2/\Re w$, and the argument of $w$ stays away from
$\pm\pi/2$. Choose $\pi/(2d)<\lambda<\pi/(2c)$. For $t>0$,
\[
 k_t=(U/g)\exp(-t\cos(\lambda z))\in\mathcal H_c
\]
because $\Re\cos(\lambda z)=\cos(\lambda\Re z)\cosh(\lambda\Im z)$.
Thus $\ell(gk_t)=0$. As $t\downarrow0$ the products tend to $U$
in $p_{b,N}$ by rapid decrease on the smaller strip. The interpolation
terms have zero $\ell$ by the first paragraph. Hence
$\ell(f B_{>n})=0$. The tails have modulus at most one and converge to
one on compact sets, so $\ell(f)=0$. Separation of closed subspaces
proves the assertion, the other inclusion being immediate.
\end{proof}

\subsection{A source defined by the coefficients}
We now impose the hypotheses of \eqref{glob:completion}, with
$D\ge1$. In particular,
\begin{equation}\label{syn:object}
 \Lambda(s)=\mathfrak c^{s/2}\prod_{\nu=1}^{D}\Gamma_\R(s+\mu_\nu)L(s),
 \qquad \Lambda(s)=\epsilon\,\overline{\Lambda(1-\bar s)},\qquad
 |\epsilon|=1 .
\end{equation}
We use the absolute convergence of the finite-place logarithmic
series on a right half-plane, the finiteness of the polar divisor,
finite order after removing the poles and a vertical strip containing
all zeros and poles of $\Lambda$. As in \eqref{glob:entire-factor}, put
\[
 P_0(z)=\prod_{\beta\ {\rm pole}}(z-\beta+1/2)^{p_\beta},
 \qquad D_0(z)=P_0(z)\Lambda(1/2+z),\qquad A_\Gamma=\pi D/4 .
\]
The exact polar orders $p_\beta$ give $D_0$ a nonzero value at each
cancelled pole. Its zero set $\mathcal Z$ consists of the centered
zeros of the completed function. The functional equation for $D_0$
has phase $(-1)^{\deg P_0}\epsilon$.

\begin{lemma}\label{syn:bounds}
On each fixed closed vertical strip,
\[
 |D_0(z)|\ll(2+|\Im z|)^C e^{-A_\Gamma|\Im z|}.
\]
On a sufficiently far right vertical line the reverse bound holds
with exponent $-C$ in the polynomial, up to a positive constant.
The same upper bound holds for each fixed derivative, with a
possibly larger $C$.
\end{lemma}
\begin{proof}
Choose the right line beyond the given strip and all gamma poles.
Absolute convergence of $\log L$ there bounds both $L$ and $1/L$.
Stirling's formula gives the two estimates on this line. Reflect for the left
boundary. In the upper half of the intervening strip multiply
$D_0$ by $e^{-iA_\Gamma z}$ and divide by a sufficiently high power of a
linear polynomial whose zero lies outside the strip. In the lower
half use $e^{iA_\Gamma z}$. These functions are bounded on their boundaries.
For an even integer $2k$ exceeding their orders, the additional
factor $\exp(\delta(-1)^{k+1}z^{2k})$ makes the horizontal sides of
expanding rectangles negligible. On the fixed boundary this factor
has modulus at most $e^{C_k\delta}$, since the real part of
$(-1)^{k+1}z^{2k}$ is bounded above throughout the strip. Apply the
maximum principle and let $\delta\downarrow0$. Cauchy's estimate on a slightly larger strip
proves the derivative bound.
\end{proof}

Define a quotient using the completed function by
\begin{equation}\label{syn:quotient}
 \mathcal P_a=\overline{D_0\mathcal H_\infty}^{\,\mathcal H_a},
 \qquad \mathcal Q_a=\mathcal H_a/\mathcal P_a .
\end{equation}
To construct its generator from the coefficients, write
\[
 L(s)=\sum_{n\ge1}a(n)n^{-s},\qquad
 L(s)^{-1}=\sum_{n\ge1}b(n)n^{-s},
\]
grouping by the absolute ideal norm. Indeed, on a sufficiently far
right line $\Re s=\sigma$ the series $\log L(s)=\sum c(n)n^{-s}$ has finite norm
$\sum |c(n)|n^{-\sigma}$ in the algebra of Dirichlet series.
Exponentiating either sign gives both absolutely convergent
series, with $\sum_{mn=r}a(m)b(n)=\mathbf 1_{r=1}$. Set
$g_\mu(x)=2e^{(\mu+1/2)x}e^{-\pi e^{2x}}$ and
$g=g_{\mu_1}*\cdots*g_{\mu_D}$. Then the inverse transform of $D_0$ is
\begin{equation}\label{syn:theta}
 P_0(-\partial_x)\mathfrak c^{1/4}
  \sum_{n\ge1}\frac{a(n)}{\sqrt n}
          R_{\frac12\log\mathfrak c-\log n}g .
\end{equation}
Indeed $y=\pi e^{2x}$ gives
$F_{g_\mu}(z)=\Gamma_\R(1/2+z+\mu)$ in the half-plane of
convergence. The shift multiplies the transform by
$\mathfrak c^{z/2}n^{-z}$ and $-\partial_x$ acts by $z$. On a sufficiently
far right line the series converges in the corresponding weighted
$L^1$ space with each fixed number of derivatives. Inversion and
Lemma~\ref{syn:bounds} allow the line to be moved to either side by
any fixed amount, giving a function in $\mathcal S_\infty$.
On the norm axis the subspace in \eqref{syn:quotient} is therefore
the closure of the convolutions of \eqref{syn:theta} with tests in
$\mathcal S_\infty$, taken in $\mathcal S_a$.

\begin{corollary}\label{syn:matching}
The subspace $\mathcal P_a$ is exactly the space of functions
vanishing at each $z\in\mathcal Z\cap S_a$ to order at least
$m_z=\ord_z D_0$. A nonzero translation-invariant Poisson source
whose minimum order is $\ord_z D_0$ at every $z\in S_a$, including
order zero off $\mathcal Z$, has the same closure.
\end{corollary}
\begin{proof}
The generator $D_0 e^{z^2}$ attains the minimum at every point.
All point derivatives are continuous on $\mathcal H_a$. Apply
Theorem~\ref{syn:ideals} to the two closures. For a source
first defined on $\mathcal H_\infty$, taking its closure on the
smaller strip preserves the minimum at each interior point by the
same continuity.
\end{proof}

In particular, on each component of Proposition~\ref{glob:orders}
meeting the analytic hypotheses of \eqref{syn:object},
\eqref{glob:minimal} gives
\[
 \mathcal M_\chi(P_{\pi,\chi})=\mathcal P_\infty,\qquad
 Q_{\pi,\chi}^{\exp}\simeq\mathcal Q_\infty .
\]
The test attaining the minimum can depend on the point.

\subsection{Interpolation in bounded height intervals}
The norm on each finite set of jets will depend on the positions of
the zeros within that set. This choice avoids a hypothesis on spacings.

\begin{lemma}\label{syn:rect}
Choose $b>\sup_{z\in\mathcal Z}|\Re z|$, with any $b>0$ allowed
for the empty divisor. There exist $y_n\in[n+1/4,n+3/4]$, $n\in\Z$,
such that
\[
 R_n=[-b,b]+i[y_n,y_{n+1}],\qquad
 \inf_{w\in\partial R_n}|D_0(w)|e^{A_\Gamma|\Im w|}
                   \gg(2+|n|)^{-C}.
\]
The number $d_n$ of zeros inside $R_n$, counted with multiplicity,
is $O(\log(2+|n|))$.
\end{lemma}
\begin{proof}
Center three nested discs of fixed radii at $B+in$ with $B$ on the
right line of Lemma~\ref{syn:bounds}. The smallest disc contains
$[-b,b]+i[n-1,n+2]$ in its interior. On the largest disc
$e^{A_\Gamma|n|}D_0$ has a polynomial upper bound and at the center a
reciprocal polynomial lower bound in $2+|n|$. Jensen's formula
bounds the number of zeros in the middle disc by $O(\log(2+|n|))$.
Divide out their Blaschke factors for that disc. The quotient has
the same upper bound and at least the same lower bound at the center.
Harnack's inequality applied to the logarithm of a strict upper bound
divided by its modulus gives a reciprocal polynomial lower bound on
the smallest disc. Each discarded factor has modulus at least
$c|w-z_i|$ there for a fixed $c>0$. On the vertical edges the
distances are bounded below by a fixed positive number. On the
candidate interval for $y_n$ the integral of
$\log^+(1/(c|y-\Im z_i|))$ is bounded independently of $n$ and $i$.
Choose $y_n$ where the sum is at most a constant times the number
of terms. The resulting bound holds across the whole horizontal
segment. Use the construction at $n+1$ for the next segment.
\end{proof}

Set
\[
 V_n=\bigoplus_{z\in R_n\cap\mathcal Z}\C[\eps]/(\eps^{m_z}),
 \qquad J_z f=\sum_{k=0}^{m_z-1}\frac{f^{(k)}(z)}{k!}\eps^k .
\]
The norm $\|v\|_n$ is the infimum of $\sup_{R_n}|f|$ over functions
holomorphic near $R_n$ with the specified jets. Finite polynomial
interpolation gives finiteness and Cauchy's estimates at the interior
points give definiteness. Equip
\[
 s(V_n)=\{(v_n):\sup_n(2+|n|)^N\|v_n\|_n<\infty\quad(N\ge0)\}
\]
with these seminorms. Close zeros can force a large norm even when
all individual Taylor coefficients are bounded.

\begin{theorem}[Topological realization and trace]\label{syn:trace}
Restriction to jets identifies $\mathcal Q_\infty$ topologically with
$s(V_n)$. The restriction on $\mathcal H_\infty$ has a continuous
linear right inverse. For $h\in\mathcal S_\infty$, convolution by $h$
induces a nuclear operator $\rho(h)$ on this quotient and
\begin{equation}\label{syn:character}
 \Tr_{\mathcal Q_\infty}\rho(h)=\sum_{z\in\mathcal Z}m_zF_h(z).
\end{equation}
Translations act on the jet at $z$ by multiplication by
$e^{t(z+\eps)}$ for translation parameter $t$.
\end{theorem}
\begin{proof}
Restriction is continuous by definition and its kernel is
$\mathcal P_\infty$ by Corollary~\ref{syn:matching}. For $v\in V_n$
take a representative $f$ and integrate counterclockwise,
\begin{equation}\label{syn:ext}
 E_n v(z)=\frac{1}{2\pi i}\int_{\partial R_n}
 f(w)e^{(z-w)^2}\frac{D_0(z)-D_0(w)}{(z-w)D_0(w)}\,dw .
\end{equation}
The divided difference removes the singularity at $z=w$.
Changing $f$ by a function divisible by $D_0$ near $R_n$ changes
the integral by zero by Cauchy's theorem. Thus $E_n$ is well defined
and linear. For $z$ off $\partial R_n$, splitting the numerator gives
\[
 E_n v(z)=D_0(z)\frac1{2\pi i}\int_{\partial R_n}
     \frac{f(w)e^{(z-w)^2}}{(z-w)D_0(w)}\,dw
 +\begin{cases}
    f(z),&z\in\operatorname{int}R_n,\\
    0,&z\notin R_n.
  \end{cases}
\]
The integral here is holomorphic on either side of the boundary.
Thus the extension is entire with the given jets
on this block and zero jets on the others.

For each $b',N$ there is $C$ such that
\[
 p_{b',N}(E_n v)\ll_{b',N}(2+|n|)^C\|v\|_n .
\]
In fact take a representative with supremum at most $2\|v\|_n$ for
$v\ne0$. For $|z-w|\le1$ apply the derivative upper bound and the
boundary lower bound of the two lemmas. For $|z-w|>1$ the absolute
Gaussian in the imaginary difference absorbs
$e^{A_\Gamma|\Im(z-w)|}$ and any power of that difference. The boundary
lengths are uniformly bounded. This proves the estimate and gives
a continuous linear section $(v_n)\mapsto\sum_n E_n v_n$.

Multiplication by $F_h$ has norm at most $\sup_{R_n}|F_h|$ on $V_n$,
a rapidly decreasing sequence. To see nuclearity choose a basis of
each nonzero block maximizing the absolute determinant among tuples
in its compact unit ball, in any fixed coordinates. Rescaling one
column shows that each basis vector has norm one. Replacing it by
any vector in the unit ball shows that the corresponding dual
functional also has norm one.
Expand each block operator in these input coordinates, extracting
$(2+|n|)^{-2}$ from every term. The input functionals are
equicontinuous and the remaining output vectors form a bounded
set in $s(V_n)$. Since $\sum_n d_n(2+|n|)^{-2}<\infty$, this is
a nuclear expansion. Finite block projections approach the identity
uniformly on bounded sets, by using one additional power in each
seminorm. Hence the trace equals the limit of finite block traces.
Equivalently, inserting these projections in any nuclear expansion
and using dominated convergence proves independence of the expansion.
On each local ring the multiplication matrix is triangular with
constant diagonal $F_h(z)$. This proves \eqref{syn:character} and
also gives the asserted action of translations.
\end{proof}

The trace weights a zero by its multiplicity. The operation of
taking a trace loses the off-diagonal entries of the multiplication
matrix, whereas the representation retains them. At poles the
logarithmic derivative has residue $-p_\beta$ and $D_0$ has no zero.
Thus the character of the degree-one quotient is the zero sum.
To obtain the alternating character one takes the polar contribution
minus \eqref{syn:character}, in the sign convention of the explicit
formula. All sums here are on one component. An infinite sum over
angular characters would require uniform bounds in that variable.

\begin{proposition}[Trace on the associated graded spaces]\label{syn:graded}
Filter each local ring $J_z=\C[\eps]/(\eps^{m_z})$ by powers of
$\eps$. Let $\mathcal H_{\rm gr}$ be the Hilbert direct sum over
$z\in\mathcal Z$ of their associated graded spaces, with the
monomials of degrees $0,\ldots,m_z-1$ orthonormal at $z$.
The induced translation is a strongly continuous group $U(t)$,
acting at $z$ by $e^{tz}$. For $u,v\in\mathcal S_\infty$ set
$T_u=\int_\R u(t)U(t)\,dt$ in the strong sense. Match equal degrees
at $z$ and $z^*=-\bar z$ by the linear involution $J$. Then $T_u$
is trace class and
\[
 \Tr(T_u)=\Tr_{\mathcal Q_\infty}\rho(u),\qquad
 \Tr(T_u JT_v^*J)=B_\Lambda(u,v).
\]
The group $U(t)$ is unitary for every $t$ precisely when all
centered zeros are imaginary.
\end{proposition}
\begin{proof}
On each successive quotient of the filtration the translation
multiplier reduces to its constant term. The common strip bounds
the operator norm by $e^{b|t|}$, so continuity on finite sums
extends to strong continuity and the integral exists.
Each diagonal entry is $F_u(z)$, repeated $m_z$ times.
Rapid decrease on the strip and Lemma~\ref{syn:rect} give absolute
summability. This proves the first identity by
\eqref{syn:character}. Reflection preserves multiplicity, so $J$
is unitary and conjugating $T_v^*$ by $J$ puts
$\overline{F_v(z^*)}$ at $z$. This gives the second identity by
\eqref{glob:pairing}, extended to these tests by absolute convergence.
The modulus of $e^{tz}$ proves the unitarity criterion.
\end{proof}

The graded construction keeps the trace while discarding the
nilpotent part of each translation block. The positive Hilbert
norm alone gives $\Tr(T_u T_u^*)$. To recover the arithmetic
pairing one must also exchange the reflected summands.

\subsection{A trace at fixed finite level}\label{syn:uniform}
Here we give sufficient hypotheses for the angular sum. Fix an open
subgroup $U$ of the finite integral units and put $H=C_K^1/U$,
a compact abelian Lie group with finitely many components. Indeed
the finite ideal classes and the quotient of the finite units by
$U$ are finite, and the logarithms of the global units give a full
lattice in the archimedean norm-one hyperplane. Choose coordinates
on the free part of $\widehat H$ and write
$w(\chi,y)=2+\|\chi\|+|y|$.

\begin{theorem}\label{syn:angular}
Suppose the projections of $P_\pi^U$ satisfy \eqref{glob:minimal}
and the completed functions satisfy the hypotheses of
\eqref{syn:object} for each $\chi\in\widehat H$.
Assume the following.
\begin{enumerate}[label=(\roman*)]
\item Only finitely many components have poles. There is a common
right half-plane where $L_\chi$ and $1/L_\chi$ are uniformly bounded.
\item The numbers of gamma factors are bounded. The real parts of
their shifts have a common lower bound. Their absolute values and
$\mathfrak c_\chi^{\pm1}$ are bounded by fixed powers of $w(\chi,0)$
up to a constant.
\end{enumerate}
Then rectangles $R_{\chi,n}$ of a common half-width can be chosen
as in Lemma~\ref{syn:rect} so that jet restriction identifies
$E^U/P_\pi^U$ topologically with
\[
 \left\{(v_{\chi,n})\in\prod_{\chi,n}V_{\chi,n}:
    \sup_{\chi,n}w(\chi,n)^N\|v_{\chi,n}\|_{\chi,n}<\infty
    \quad (N\ge0)\right\},
\]
using the interpolation norm of each rectangle. For a smooth test
$h$ on $H\times\R$ with all exponential estimates in the real
variable, uniformly with all derivatives, the integrated action is
nuclear and
\[
 \Tr\rho(h)=\sum_{\chi\in\widehat H}\sum_{z\in\mathcal Z_\chi}
      m_{\chi,z}\,\mathcal M_\chi h(z)
\]
with absolute convergence.
\end{theorem}
\begin{proof}
The finitely many polar components can be treated by
Theorem~\ref{syn:trace}. By (i), (ii) and reflection, all zeros lie
in a common strip, enlarged if necessary for the polar components.
Fix a half-width $b$ strictly greater than the supremum of all
$|\Re z|$ on these divisors. Choose $B>b$ with $1/2+B$ in the
half-plane of (i) and $1/2+B+\Re\mu_{\chi,\nu}\ge1$. Use discs
centered at $B+in$ with fixed radii as in Lemma~\ref{syn:rect}.

For any $d>B$ large enough to contain these discs in $|\Re z|\le d$,
let $G_\chi(z)=\prod_\nu\Gamma_\R(1/2+z+\mu_{\chi,\nu})$.
Take $r\ge d+B$ so every argument in $G_\chi(z+r)$ has real
part at least one throughout the strip. In that half-plane the
digamma function is $O(\log(2+|s|))$ with uniformly bounded imaginary
part by Stirling's formula. A bounded horizontal translation of the
shifted product therefore changes its modulus by at most polynomial
factors in $w(\chi,\Im z)$ in either direction. A vertical translation
of size $u$ changes it by a factor at most $e^{C|u|}$.

For the components without poles, on $\Re z=\pm d$ the modulus
of $D_{0,\chi}(z)/G_\chi(z+r)$ is bounded above by
$C w(\chi,\Im z)^C$. Indeed, on the right edge use (i), the conductor
bound and the horizontal estimate. On the left edge reflect the
numerator, keeping the imaginary part fixed, and compare the
gamma products in the same half-plane. Divide the ratio by
$(1+d+\|\chi\|+z)^k$ for $k$ sufficiently large. This gives a
common constant bound on both edges. The ratio has finite order
for each $\chi$ since reciprocal gamma factors do. The damping in
Lemma~\ref{syn:bounds}, with degree allowed to depend on $\chi$,
propagates the same constant bound throughout the strip.

Writing $M_{\chi,n}=|G_\chi(B+in)|$, $W=w(\chi,n)$ and
$u=\Im z-n$, the comparison estimates now give
\[
 \frac{|D_{0,\chi}(z)|}{M_{\chi,n}}
       \ll_d W^{C_d}(1+|u|)^{C_d}e^{C_d|u|}
                   \qquad(|\Re z|\le d).
\]
At $B+in$ the ratio is $\gg W^{-C}$ by (i) and (ii).
On the largest disc $u$ is bounded. Jensen's formula and the
Harnack argument of Lemma~\ref{syn:rect} therefore give
\[
 \dim V_{\chi,n}\ll\log W,\qquad
 \inf_{\zeta\in\partial R_{\chi,n}}
             |D_{0,\chi}(\zeta)|/M_{\chi,n}\gg W^{-C}.
\]
Choose these rectangles once. For any target half-width $b'$ enlarge
$d$ to exceed $\max(b,b')+2$ if needed. The normalization
$M_{\chi,n}$ stays fixed. For $|z-\zeta|\le1$ use Cauchy's derivative
estimate in the enlarged strip. Otherwise the Gaussian in
\eqref{syn:ext} absorbs the growth in $u$ since $\Im\zeta=n+O(1)$.
Thus $p_{b',N}(E_{\chi,n}v)\ll_{b',N}W^C\|v\|_{\chi,n}$ uniformly.

Integration by parts on the compact group gives rapid decay of the
test coordinates in $\chi$ for every real-variable seminorm. The
converse follows by absolute convergence of the differentiated
Fourier series. Hence restriction is continuous by the common
rectangle width, and summing the extensions just estimated gives
a continuous section. If every coordinate belongs to its projected source,
the finite Fourier sums belong to the source by compact averaging,
and so does their limit by closedness. Thus the kernel is the original
fixed-level source. The nuclear expansion of Theorem~\ref{syn:trace}
now uses $w(\chi,n)^{-\dim H-3}$ as summable coefficients, including
the logarithmic bound for block dimensions. This proves the formula.
\end{proof}
The estimates are for a fixed $U$. For a test invariant by $U$,
passage to a smaller open subgroup simply adds zero Fourier
coefficients to this trace.

\section{The relative self-product and the exterior cup product}\label{out:prod}

The two open sets $U_f,U_a$ of Section~\ref{glob:sheaf} cover
$Y_K$. The lifts used in Corollary~\ref{glob:cup} have supports in
their disjoint complements. On the square we can take one lift in
each factor. The two support conditions then allow points of
$(Y_K\setminus U_f)\times(Y_K\setminus U_a)$.
We prove that the resulting products retain the algebraic tensor
product of the two Poisson quotients. We first describe the
diagonal and the returns at each finite level.

\subsection{The diagonal and translated graphs}\label{out:graph}

Recall from \eqref{geom:selfproduct} that
\[
 \mathcal X_L=(P_L\times P_L)/\Delta C_L
       \simeq Y_K\times_{B C_L}Y_K,
 \qquad P_L=W_{K,L},\qquad C_L=\Z/L\Z .
\]
By Proposition~\ref{geom:relativeframes} a point consists of
$y_1,y_2\in Y_K$ and an equivariant isomorphism
$(P_L)_{y_1}\to(P_L)_{y_2}$. Forgetting the isomorphism gives
the $L$-sheeted covering $r_L=(p_1,p_2)$ of $Y_K^2$. For $L=1$
this is the ordinary square. For $a\in C_K$, multiplication in
the first coordinate of each chart lifts to an automorphism
$\widetilde\gamma_a$ of $P_L$ over $y\mapsto ay$.
Write $\tau_j$ for translation by $j\in C_L$ on a fibre. Put
\[
 \Gamma_{a,j}(y)=
   (y,ay,\tau_j\circ\widetilde\gamma_a|_{(P_L)_y}),
 \qquad \delta_L=\Gamma_{1,0}.
\]
Composition of the fibre isomorphisms multiplies the idele classes
and adds the labels. Reduction $r_{hL,L}$ sends these graphs to
the graphs with labels reduced modulo $L$.

\begin{proposition}\label{out:hit}
For $a\ne1$ the ordinary fibre product of $\delta_L$ and
$\Gamma_{a,j}$ over $\mathcal X_L$ is
\[
 \begin{cases}
 Z_v & a=j_v(x),\ v\nmid\infty,\quad j+d_v\ord_v(x)=0\text{ in }C_L,\\
 Z_v & a=j_v(x),\ v\mid\infty,\quad j=0,\\
 \varnothing & \text{otherwise}.
 \end{cases}
\]
For $a=1$ it is $Y_K$ if $j=0$ and empty otherwise.
\end{proposition}
\begin{proof}
The first projection of both graphs is the identity. Thus the
fibre product is the subspace of points $y$ fixed by $a$ at which
the induced framed map is the identity. For $a\ne1$ there are
no fixed points on $C_K$. The stabilizer of a point of $Z_v$
is $j_v(K_v^\times)$. Two different single-place subgroups meet
only at $1$, since a principal idele supported at two places is
equal to $1$ at a third place and hence everywhere. This gives
the fixed locus of \cite[Theorem~11.3]{AWC2026}.

For $a=j_v(x)$ at a finite place the lift sends $[c,0]$ to
$[cj_v(x),0]$. These frames differ by $\ord_v(x)$ in the
valuation cover and by $d_v\ord_v(x)$ modulo $L$ in $P_L$.
At infinity the chosen frame is preserved. Including $\tau_j$
gives the asserted conditions, also when $a=1$.
\end{proof}

For $u,g\in C_c^\infty(\R)$ let
$H(t)=\int_\R u(s+t)\overline{g(s)}\,ds$.
Write $\mathcal C_v(H)$ for the right side of
\eqref{geom:prime}. The contribution of label $j$ to this
finite-place term is
\begin{equation}\label{out:tag}
 \mathcal C_{v,L,j}(H)=
 \ell_v\!\!\sum_{\substack{k\in\Z\setminus\{0\}\\ d_vk\equiv j\bmod L}}
       q_v^{-|k|/2}a_v(k)H(k\ell_v).
\end{equation}
Indeed $\log|x|_v=k\ell_v$ gives $\ord_v(x)=-k$. For $k\ne0$
the inverse pullback on the normal coordinate contributes
$|1-x^{-1}|_v^{-1}$ by \cite[(43)]{AWC2026}. After multiplication
by $|x|_v^{-1/2}$ this gives $q_v^{-|k|/2}$ by the ultrametric
inequality. Each shell has mass $\ell_v$ for the multiplicative
Weil measure of \cite[Definition~11.1]{AWC2026}.
The trace $a_v(k)$, with $a_v(-k)=\overline{a_v(k)}$ for $k>0$,
is the coefficient in Proposition~\ref{geom:decorated}.
Thus the action on the frames over the fixed locus specifies the
label, and the normal action, measure and coefficient determine
the weight.

At level $L$ the label zero retains just the returns for which
$L\mid d_vk$. For example, when $d_v=3$ and $L=6$, the first
two positive returns have labels $3$ and $0$. For any $h\ge1$,
\[
 \sum_{j\in C_L}\mathcal C_{v,L,j}(H)=\mathcal C_v(H),
 \qquad
 \sum_{j'\mapsto j}\mathcal C_{v,hL,j'}(H)=\mathcal C_{v,L,j}(H).
\]
Each return contributes at precisely one lift of its label. This
explains the sum over lifts. For a cohomology class pulled back
from below each sheet carries the same class locally, and we use
an average.

\subsection{Exterior products at all finite levels}

Take two coefficients satisfying the hypotheses of
Theorem~\ref{thm:aut-sheaf}. Write $Q=Q_{\pi,u}$, $Q'=Q_{\tau,u}$ and
\[
 \mathscr H_L=p_1^{-1}\mathscr F_\pi\otimes_\C
                      p_2^{-1}\mathscr F_\tau
             =r_L^{-1}(\mathscr F_\pi\boxtimes\mathscr F_\tau).
\]
Tensor products in this section are algebraic over $\C$.
For a covering $r$ of finite constant degree $m$ and a sheaf
$\mathscr H$ downstairs, the sum of the $m$ components divided
by $m$ gives a morphism
$r_*r^{-1}\mathscr H\to\mathscr H$.
The functor $r_*$ is exact by local triviality. The induced map
$\operatorname{Av}_r$ on cohomology satisfies
$\operatorname{Av}_r r^*=1$, and these maps compose in towers.

\begin{theorem}\label{out:split}
For every $L\ge1$ the map
\begin{equation}\label{out:cup}
 \begin{aligned}
 \mu_L:Q\otimes Q' &\longrightarrow H^2(\mathcal X_L,\mathscr H_L),\\
 x\otimes y&\longmapsto
       p_1^*\iota_\pi(x)\smile p_2^*\iota_\tau(y)
 \end{aligned}
\end{equation}
is injective. In a tower of levels,
\[
 \mu_{hL}=r_{hL,L}^*\mu_L,\qquad
 \operatorname{Av}_{r_{hL,L}}\mu_{hL}=\mu_L .
\]
For $x\ne0$ and $y\ne0$ the cup product in \eqref{out:cup}
is nonzero, and its pullback by $\delta_L$ is zero.
The assertions also hold when the second coefficient and its
classes are replaced by their complex conjugates.
\end{theorem}

\subsection{A compact space for detecting the classes}

Fix a finite place $v$ and an infinite place $w$. Use the
logarithmic norm section $\sigma$ of Section~\ref{glob:poisson}.
In the Hausdorff chart $N_v$ let $X_f$ be the closure of the ray
$\{\sigma(\log r):0<r\le1\}$. For each $r$ choose $n\ge0$ with
$q_v^{-1}\le rq_v^n\le1$. The point on the ray is represented by
\[
 [\sigma(\log r)j_v(\varpi_v)^{-n},\varpi_v^n].
\]
The first coordinates belong to a compact norm band, since
$C_K^1$ is compact. Thus the ray lies in the image of the product
of this band and $\mathcal O_v$. This image is compact and closed,
so $X_f$ is compact. Its intersection with $C_K$ is exactly the
ray, which is closed in $C_K$ by the norm splitting.
Attach $X_a=[0,1]$ by identifying $1$ with the point of the ray
at $r=1$. The resulting compact Hausdorff space $X$ has a map
$f:X\to Y_K$ given by inclusion on $X_f$ and by
$r\mapsto[1,r]$ in $N_w$ on $X_a$. Write $o$ for the common
point and $\mathscr A=f^{-1}\mathscr F_\pi$.

\begin{lemma}\label{out:pieces}
The map $f^*\iota_\pi:Q\to H^1(X,\mathscr A)$ is injective.
\end{lemma}
\begin{proof}
A section over $X_f$ has constant value $e\in E_u$ in the
puncture frame along the connected ray. At $r=q_v^{-n}$ the
first coordinates in the displayed representatives belong to
$C_K^1$. Take a convergent subnet. The second coordinates
converge to zero, so the representatives converge in the
valuation cover. In that cover the section has values $T_v^n e$
by the frame convention of Section~\ref{glob:sheaf}. They are
eventually constant along the subnet. Two distinct indices then
give $T_v^j e=e$ for some $j>0$. Decay under repeated translation
forces $e=0$ as in Theorem~\ref{thm:aut-sheaf}. The section
vanishes on the closure by local constancy in covering frames.

On $X_a$ the values at $o$ of global sections are precisely
$P_{\pi,u}$ by \eqref{glob:pushout}. Indeed a section agrees
near zero with a constant from $P_{\pi,u}$ and is constant on
$(0,1]$, and each such constant extends. With $i_f,i_a,i_o$
the closed inclusions in $X$, the sequence
\[
 0\longrightarrow\mathscr A\longrightarrow
 i_{f*}(\mathscr A|_{X_f})\oplus i_{a*}(\mathscr A|_{X_a})
 \xrightarrow{\ \mathrm{res}_f-\mathrm{res}_a\ }
 i_{o*}E_u\longrightarrow0
\]
is exact on stalks. Its connecting map has kernel $P_{\pi,u}$.
This is the pullback of the connecting class of a constant
section on $C_K$. Indeed $f^{-1}U_f$ and $f^{-1}U_a$ contain
$X_f$ and $X_a$, respectively, and their intersection contains
$o$. Restriction from the open Mayer--Vietoris diagram to the
closed one preserves the order of the difference and evaluates
the section at $o$. The closed diagram computes derived sections
by the displayed sequence and exactness of closed direct images.
Naturality now gives the assertion.
\end{proof}

\subsection{The exterior product on the compact spaces}

\begin{proof}[Proof of Theorem~\ref{out:split}]
Put $\mathscr A'=f^{-1}\mathscr F_\tau$. We explain why
\[
 H^1(X,\mathscr A)\otimes H^1(X,\mathscr A')
 \longrightarrow H^2(X\times X,\mathscr A\boxtimes\mathscr A')
\]
is injective even for these infinite-dimensional stalks.

First, on a compact Hausdorff space sheaf cohomology commutes
with arbitrary direct sums. Indeed, use \v Cech cohomology
\cite[Tag 09V2]{Stacks}. Represent a class on a finite open
cover and shrink the cover so that each new closure lies in the
corresponding original open set. On each intersection of these
closures the original cocycle locally uses only finitely many
summands, hence finitely many in total by compactness. There
are only finitely many such intersections in the given degree.
Thus the restricted cocycle comes from a finite sum. The
coordinate projections prove injectivity.

For $p:X\times X\to X$ the second projection, the natural map
\[
 \Delta R\Gamma(X,\mathscr A)\otimes\mathscr A'
        \longrightarrow Rp_*(\mathscr A\boxtimes\mathscr A')
\]
is induced by evaluation in the first variable and adjunction.
Here $\Delta$ takes the constant sheaf term by term.
By proper base change \cite[Tag 09V6]{Stacks} its stalk at
$x$ is the map
\[
 R\Gamma(X,\mathscr A)\otimes\mathscr A'_x
 \longrightarrow R\Gamma(X,\mathscr A\otimes\Delta\mathscr A'_x),
\]
an isomorphism by the direct sum assertion applied to a basis
of $\mathscr A'_x$. Taking derived sections and using the same
assertion again gives the K\"unneth isomorphism. In detail,
over $\C$ the first complex of vector spaces splits in the
derived category into its cohomology in the corresponding
degrees. Only finitely many degrees contribute in each total
degree. The isomorphism is given by exterior products by the
evaluation construction, so the displayed map in bidegree
$(1,1)$ includes a direct summand.

Now apply Lemma~\ref{out:pieces} to both factors and pull
$\mu_1$ back by $f\times f$. The resulting map is injective,
hence so is $\mu_1$. Naturality gives $\mu_L=r_L^*\mu_1$ and
$\mu_{hL}=r_{hL,L}^*\mu_L$. Normalized transfer proves the
assertions at all levels. Since $p_i\delta_L=1_{Y_K}$, the
diagonal pullback is the cup on $Y_K$, zero by
Corollary~\ref{glob:cup}. The proof is unchanged for the
conjugate sheaf in the second variable.
\end{proof}

The image of \eqref{out:cup} is fixed by the relative $C_L$-action,
since it is pulled back from $Y_K^2$. In a local frame
$r_L^*\operatorname{Av}_{r_L}$ is the average of the $L$ deck
translations. The labels in \eqref{out:tag} refer to the graphs
that meet the diagonal. The product class itself is the same
on every sheet in a local trivialization.

\section{The Weil form, its radical and its two indices}\label{det:sign}
Return to one component of \eqref{syn:object}. The sets of centered
zeros and poles are stable under $z\mapsto z^*=-\bar z$ with their
multiplicities. Write $\mathcal B$ for the contribution of zeros
and $\mathcal I$ for the polar contribution minus $\mathcal B$.
In the notation of Section~\ref{syn} these Hermitian forms are
\begin{align}
 \mathcal B(f,g)&=\sum_{z\in\mathcal Z}m_z F_f(z)
                                      \overline{F_g(z^*)},\label{det:B}\\
 \mathcal I(f,g)&=\sum_{\beta\ {\rm pole}}p_\beta
          F_f(\beta-1/2)\overline{F_g(1/2-\bar\beta)}
                         -\mathcal B(f,g).\label{det:I}
\end{align}
Both forms are continuous on $\mathcal S_\infty$ by
Lemma~\ref{syn:rect}. Write $\mathcal D^0=\cD_\Lambda^0$ for the
space in \eqref{glob:sign}. The constraints $F_f(\beta-1/2)=0$
involve only values, even at multiple poles. The factor $P_0$
in \eqref{syn:theta} cancels the poles of $\Lambda$ itself and
therefore uses their full orders.

Let $n_0$ and $n_2$ count respectively the one-point and two-point
orbits in $\mathcal Z$, without repetition for multiplicities.
Let $n_P$ count all pole orbits. An index is the supremum of dimensions
of finite dimensional subspaces of the indicated strict sign.
\begin{theorem}\label{det:indices}
On $\mathcal D^0$,
\[
 \operatorname{ind}_{-}\mathcal B=n_2,\qquad
 \operatorname{ind}_{+}\mathcal B=n_0+n_2,\qquad
 \operatorname{ind}_{+}\mathcal I=n_2 .
\]
On $C_c^\infty(\R)$ the positive index of $\mathcal I$ is $n_P+n_2$.
The radical of $\mathcal B$ on $\mathcal Q_\infty$ is the subspace
with zero constant term in each jet.
\end{theorem}
\begin{proof}
A one-point orbit of zeros contributes $m|a|^2$ to $\mathcal B$.
A two-point orbit contributes $m(a\bar b+b\bar a)$ and hence
one direction of each sign. The same calculation gives one positive
direction per pole orbit in $\mathcal I$, which equals $-\mathcal B$
on $\mathcal D^0$.
Projection to the coordinates of a given sign is injective on every
definite subspace of that sign. This gives the upper bounds.

For the reverse bounds we need to suppress the infinite tail of
evaluations. For $z_i\in\mathcal Z$ let
\begin{equation}\label{det:isolate}
 G_i(z)=c_i\frac{P_0(z)D_0(z)}{(z-z_i)^{m_{z_i}}},
                 \qquad G_i(z_i)=1 .
\end{equation}
This belongs to $\mathcal H_\infty$ by Lemma~\ref{syn:bounds},
and vanishes at all other zeros and at the centered poles.
A multiple of $D_0$ by a polynomial similarly isolates any pole.
Cut off their inverse transforms in $\mathcal S_\infty$. For
$\mathcal D^0$, let $\lambda_1,\ldots,\lambda_r$ be the distinct
centered poles. On any fixed nonempty open interval, the functionals
$f\mapsto F_f(\lambda_j)$ on compactly supported smooth functions
are linearly independent. A linear relation would make a sum of
distinct exponentials vanish on that interval. Thus there are fixed
compactly supported smooth functions $h_1,\ldots,h_r$ with
$F_{h_j}(\lambda_i)=\delta_{ij}$. Subtracting
$\sum_j F_f(\lambda_j)h_j$ restores the polar conditions.
The correction tends to zero in $\mathcal S_\infty$ as the cutoff
error tends to zero. If there are no poles, no correction is needed.
The Gram matrices
on each prescribed finite family tend to the exact orbit matrices
by continuity. Nondegenerate finite Hermitian matrices retain their
inertia under sufficiently small perturbations, proving the index
formulas. By Corollary~\ref{syn:matching} the form $\mathcal B$ descends to
$\mathcal Q_\infty$. Testing its second argument against the inverse
transform of $G_i$ gives $m_{z_i}F_f(z_i^*)$. This detects every
constant coefficient and proves the radical assertion.
\end{proof}

For a completed Dedekind zeta function the poles $0,1$ form a single
orbit. Thus positive index one for $\mathcal I$ on all tests is
equivalent to the critical-line assertion for this component.
For an entire completion there is no polar direction. Whenever
the quotient is realized by the injected classes of
Corollary~\ref{glob:cup}, their ordinary cup product vanishes.
If there is a zero, \eqref{det:B} has a nonzero block on its orbit,
so this pairing cannot be obtained by applying a linear functional
to that cup product.

\subsection{Weighted Hilbert spaces and multiplicities}
For $H_\delta=L^2(\R,(1+|x|)^\delta dx)$ and an integer $j\ge0$,
\begin{equation}\label{det:weights}
 f\longmapsto F_f^{(j)}(z)\text{ extends continuously to }H_\delta
 \quad\Longleftrightarrow\quad \Re z=0,\quad\delta>2j+1 .
\end{equation}
Indeed the square of the dual norm is the integral of
$|x|^{2j}e^{2x\Re z}(1+|x|)^{-\delta}$. Truncation shows necessity.
Put $P=\mathcal L^{-1}\mathcal P_\infty$. A quotient jet coordinate
that extends to $H_\delta$ annihilates $\overline P^{\,H_\delta}$
by continuity. Thus every finite family of jets on $\mathcal Q_\infty$
factors continuously through some $H_\delta/\overline P^{\,H_\delta}$
exactly when every zero lies on the critical line. The weight may depend on the
family. If even one zero is off the line, its value functional fails
\eqref{det:weights} for every $\delta$.

One can also classify which parts of the quotient can be seen by
translation-invariant positive forms. Write
$J_z=\C[\eps]/(\eps^{m_z})$ for a single jet.

\begin{proposition}\label{det:unitary}
Every continuous linear map from $\mathcal Q_\infty$ to a
finite-dimensional continuous complex representation of $\R$
that intertwines translations factors through finitely many $J_z$.
For every continuous translation-invariant positive semidefinite
Hermitian form $H$ on $\mathcal Q_\infty$ there are numbers
$w_z\ge0$ such that
\[
 H(a,b)=\sum_{\Re z=0}w_z\,a(z)\overline{b(z)} .
\]
Here $a(z)$ denotes the constant coefficient of the jet. The
series converges absolutely for every pair of classes.
\end{proposition}
\begin{proof}
By Theorem~\ref{syn:trace} the algebraic direct sum of the
$J_z$ is dense, with convergent truncations by height blocks.
On $J_z$ the action is multiplication by $e^{t(z+\eps)}$.
The target representation has a generator $D$ with action
$e^{tD}$. Indeed the integral of the action over a sufficiently
short interval starting at zero is invertible and its translates
are differentiable by the fundamental theorem of calculus.
Differentiating the intertwining identity on $J_z$ puts its
image in $\ker(D-z)^{m_z}$. Only finitely many $z$ can occur,
and the corresponding coordinate projections are continuous.

For the form $H$, pass on each $J_z$ to the quotient by its
radical. There the action is unitary. Thus a nonzero image
requires $\Re z=0$, and diagonalizability forces multiplication
by $\eps$ to vanish in the image. The radical on $J_z$ pairs to
zero with the whole space by Cauchy--Schwarz. Distinct surviving
characters are orthogonal by invariance. This gives the formula
on finite sums. Truncate by height blocks to obtain the formula
on the diagonal by continuity and monotone convergence. The
mixed series converges absolutely by Cauchy--Schwarz and has
the required value by continuity.
\end{proof}

In particular a positive definite invariant form requires all
zeros to be simple and on the critical line. Conversely under
these two conditions \eqref{det:B} is such a form. Positivity
in the weaker sense of nonnegativity allows multiple zeros on
the critical line by Theorem~\ref{det:indices}.

\section{The coefficient diagonal and its trace}\label{res:section}

Fix one character component satisfying \eqref{syn:object} and put
$A=\mathcal Q_\infty$. We first describe the construction on the
external products of Theorem~\ref{out:split}. The calculation on $A$
will use only the analytic hypotheses of Section~\ref{syn}.

Use centering to identify the relevant component of the uncentered
quotient with $A$ under the scalar or cuspidal hypotheses of Theorem~\ref{out:split}. Write
$\iota(a)$ for its injected class, with this identification understood.
On the image in degree two on $\mathcal X_L$ of
\begin{equation}\label{res:outer}
 a\otimes\bar b\longmapsto
       p_1^*\iota(a)\smile p_2^*\overline{\iota(b)}
\end{equation}
we can recover the tensor by Theorem~\ref{out:split}. Identify
$\bar A$ complex-linearly with $A$ by $\bar b\mapsto b^\sharp$, where
$b^\sharp(z)=\overline{b(-\bar z)}$ on representatives. This is a
continuous identification by reflection. Transport the projective
tensor topology to this image and take its completion
\[
 B=A\widehat\otimes_\pi A .
\]
Only the indicated subspace of cohomology enters the completion.
The coefficient diagonal is the map $\mu:B\to A$ induced by
multiplication. On \eqref{res:outer} it gives $ab^\sharp$, the
class of $F_{f*\widetilde g}$ for representatives $a=[F_f]$,
$b=[F_g]$. Interchanging the two degree-one classes in the cup
introduces the usual minus sign upon interchanging the coefficient
factors. We use the displayed ordering throughout.

The map $\mu$ is unchanged under simultaneous centered
translations, since the multiplier $e^{h(z-w)}$ restricts to one
when the two variables coincide. We construct a map in the
opposite direction by residue duality. Both maps concern the
coefficients. Pulling \eqref{res:outer} back along the space
diagonal gives zero by Corollary~\ref{glob:cup}.

\subsection{A residue on all the jets}

Take the rectangles $R_n$ of Lemma~\ref{syn:rect}, of half-width
$b$, and write $W_n=2+|n|$. By Theorem~\ref{syn:trace},
$A=s(V_n)$. The interpolation norms satisfy
$\|ab\|_n\le\|a\|_n\|b\|_n$ by taking products of representatives.
Reflection preserves each rectangle and its norm. On nonempty
blocks the unit $1_n$ has norm one.

Put $\eta=(-1)^{\deg P_0}\epsilon$, so $D_0=\eta D_0^\sharp$.
Choose $|\kappa|=1$ with $\kappa^2=\eta^{-1}$ and fix $c>b$. Set
\begin{equation}\label{res:normal}
 u(z)=\exp\big(-A_\Gamma\sqrt{c^2-z^2}\big),\qquad
 d(z)=\frac{\kappa D_0(z)}{i u(z)}\qquad (|\Re z|<c).
\end{equation}
The square root is positive at zero. It is holomorphic in this strip
since $\Re(c^2-z^2)>0$ there. Thus
$(\kappa D_0)^\sharp=\kappa D_0$, $u^\sharp=u$ and
$d^\sharp=-d$. In particular $(d')^\sharp=d'$.
On each smaller closed strip the real part of the square root is
$|\Im z|+O(1)$, by expansion at either end of the strip.
Consequently Lemmas~\ref{syn:bounds} and~\ref{syn:rect} and Cauchy's
estimate give, on fixed small enlargements $R_n^+$ of the rectangles,
\begin{equation}\label{res:bounds}
 \sup_{R_n^+} (|d|+|d'|)\ll W_n^C,\qquad
 \inf_{\partial R_n}|d|\gg W_n^{-C}.
\end{equation}
This removes the exponential growth of the reciprocal on the contours.

For a representative $f$ of $a_n\in V_n$ holomorphic near $R_n$ put
\begin{equation}\label{res:functional}
 \tau_n(a_n)=\frac{1}{2\pi i}\int_{\partial R_n}
                              \frac{f(z)}{d(z)}\,dz,\qquad
 \tau(a)=\sum_n\tau_n(a_n),
\end{equation}
with counterclockwise orientation. A change of representative adds
a holomorphic integrand. Since the lengths are uniformly bounded,
$\|\tau_n\|\ll W_n^C$. The sum of the block integrals therefore
converges absolutely and defines a continuous functional on $A$.
No absolute estimate for the separate residues inside a block is
needed. For fixed $d$ the functional is independent of admissible
rectangles in its strip, by agreement on finitely supported jets
and density. In the Laurent expansion at $z_0^*=-\bar z_0$ the
residue of a reflected function is minus the conjugate of its
residue at $z_0$. The identity $d^\sharp=-d$ supplies a second
minus sign, giving $\tau(a^\sharp)=\overline{\tau(a)}$.

\begin{lemma}\label{res:perfect}
The symmetric pairing $(a,b)\mapsto\tau_n(ab)$ is perfect on $V_n$.
Its inverse tensor is the class in $V_n\otimes V_n$ of
\[
 C_n(z,w)=\frac{d(z)-d(w)}{z-w},
\]
continued across the diagonal. Its projective norm satisfies
$\|C_n\|_\pi\ll (\dim V_n) W_n^C$. The Hermitian form
$(a,b)\mapsto\tau(ab^\sharp)$ has zero radical on $A$.
\end{lemma}
\begin{proof}
At $z_0$ of multiplicity $m$ write $x=z-z_0$ and
$d(z_0+x)=x^m v(x)$ with $v(0)\ne0$. The local pairing is
\[
 (a,b)\longmapsto [x^{m-1}]\,\frac{a(x)b(x)}{v(x)}.
\]
In the basis $1,x,\ldots,x^{m-1}$ all entries beyond the
antidiagonal vanish and the antidiagonal entries equal $1/v(0)$.
Distinct local factors are orthogonal for this bilinear pairing.
Testing against a single block and using the bijection $\sharp$
now proves the assertion on the Hermitian form.

For $z$ in the interior of $R_n$ integrate $C_n(z,w)f(w)/d(w)$ in
$w$ as in \eqref{res:functional}. Splitting the numerator gives
$f(z)$ plus $d(z)$ times a holomorphic function. Hence
\begin{equation}\label{res:inverse}
 (1\otimes\tau_n)\big(C_n(1_n\otimes a)\big)=a.
\end{equation}
Convexity and \eqref{res:bounds} give
$\sup_{R_n\times R_n}|C_n|\ll W_n^C$. For a functional of norm one
on the second block, applying it to the $w$-jets gives a holomorphic
representative in $z$ with this same bound. Indeed the norm of the
$w$-jets at each fixed $z$ is at most the supremum of that slice.
Expand in a basis of the second block whose vectors and dual
functionals have norm one, as in Theorem~\ref{syn:trace}. This
costs at most $\dim V_n$ in the projective norm.
\end{proof}

Thus $a\mapsto\tau(a\,\cdot)$ identifies the space of sequences
of jets of at most polynomial growth in the block norms with the
continuous dual of $A$. In fact a continuous functional restricts
to block functionals of at most polynomial growth, and contraction
with $C_n$ gives their representing jets with at most a further
polynomial loss. Conversely \eqref{res:functional} gives continuity
for each such sequence. Finite truncations prove uniqueness.
When there are infinitely many nonempty blocks, the unit sequence
already gives an example outside $A$.

\subsection{The diagonal map and its adjoint}

The space $B$ consists of double sequences $b_{nm}\in V_n\otimes V_m$
with all seminorms
\[
 \sup_{n,m} W_n^N W_m^N\|b_{nm}\|_\pi
\]
finite. Indeed each seminorm is bounded by the projective seminorm
from the corresponding two seminorms of $A$. In the other direction
sum the block projective norms with weights $W_n^N W_m^N$ and use
two further powers in each index. These comparisons on finite
arrays suffice since truncations are dense on both sides.
Multiplication in $B$ is componentwise. The map $\mu$ multiplies
the two entries on each block $n=m$ and discards all other blocks.
Define
\begin{equation}\label{res:push}
 (\Delta_! a)_{nm}=
 \begin{cases}
 C_n(a_n\otimes 1_n),&m=n,\\
 0,&m\ne n .
 \end{cases}
\end{equation}
Each $C_n$ lies in the algebraic tensor product and therefore occurs
in the image of \eqref{res:outer} when that comparison applies.
Lemma~\ref{res:perfect} and $\dim V_n\ll\log W_n$ prove convergence
of \eqref{res:push} in $B$ and continuity in $a$. The family of
$C_n$ alone is used as a multiplier. Since $(z-w)C_n=0$ on the
jets, either factor can carry $a_n$ by polynomial interpolation.
Equation~\eqref{res:inverse} gives the Frobenius adjunction
\begin{equation}\label{res:adjoint}
 (\tau\otimes\tau)\big((\Delta_! a)(b\otimes e)\big)=\tau(abe)
                       \qquad(a,b,e\in A).
\end{equation}

\begin{theorem}[The coefficient diagonal and the regular trace]
\label{res:trace}
The class of $d'$ on the jets defines a multiplier $E$ of $A$,
called the Euler element. For every $a\in A$ multiplication $M_a$ is nuclear and
\begin{equation}\label{res:regular}
 \mu\Delta_! a=Ea,\qquad
 \tau(\mu\Delta_! a)=\Tr_A M_a=\sum_{z_0\in\mathcal Z}m_{z_0}a(z_0).
\end{equation}
In particular the scalar functional $\tau\mu\Delta_!\mu$ on $B$
takes the external cup \eqref{res:outer} to $\mathcal B(f,g)$
of \eqref{det:B}.
\end{theorem}

\begin{proof}
The derivative bound in \eqref{res:bounds} gives polynomial
growth of the block norms of $E$, so it preserves rapid decrease.
Multiplication of the two factors of $C_n$ evaluates the
divided difference on the diagonal and gives $[d']$. This proves the
first identity of \eqref{res:regular}. In \eqref{res:functional}
the logarithmic derivative $d'/d$ has residue $m_{z_0}$ at $z_0$,
so the second contraction gives the displayed sum. Its terms are
absolutely summable by the block dimension bound and rapid decrease.
Choose a representative of $a$ in $\mathcal H_\infty$ and take
its inverse transform. Theorem~\ref{syn:trace} gives nuclearity
and the asserted regular trace. Substitution of $ab^\sharp$ gives
the last assertion of the theorem.
\end{proof}

For the scalar functional in Theorem~\ref{res:trace} the choice of
residue normalization disappears. Replacing $d$ by $v d$ with $v$
a holomorphic unit, $v^\sharp=v$, and $v,v^{-1}$ polynomially bounded
on the enlarged rectangles, changes $\tau(a)$ to $\tau(v^{-1}a)$
and $E$ to $vE$. Indeed the divided difference of $vd$ reduces
to $v(z)C_n(z,w)$ on the jets, so the new pushforward sends $a$
to $\Delta_!(va)$. The scalar trace in \eqref{res:regular}
is unchanged.
On tests in $\cD_\Lambda^0$ the negative of this scalar contraction
equals the intersection form by \eqref{glob:sign}.

\subsection{The higher coefficients and the conormal space}

At the point $z_0$ of Lemma~\ref{res:perfect} one has
\[
 E=m v(0)x^{m-1}\pmod{x^m}.
\]
For $m>1$ its square is zero on this local ring. The residue pairing
detects all $m$ coefficients, whereas the Euler insertion in
\eqref{res:regular} retains just the value with weight $m$.
The missing coefficients also admit a description using the ideal
of the coefficient diagonal.

\begin{corollary}\label{res:conormal}
Put $J=\ker(E:A\to A)$, $S=\Ann_A J$ and $I=\ker\mu\subset B$.
Then $J$ is the radical in Theorem~\ref{det:indices} and
\[
 S=\overline{EA},\qquad
 A/S\ \simeq\ I/\overline{I^2},\qquad
 J\times(A/S)\longrightarrow\C,\quad (j,[a])\longmapsto\tau(ja)
\]
give respectively the closure of the range of the Euler multiplier, a
topological $A$-module identification of the conormal space and a pairing
with zero radical on either side. The conormal dimension on $R_n$
is $\sum_{z_0\in R_n\cap\mathcal Z}(m_{z_0}-1)$.
\end{corollary}
\begin{proof}
Locally $J$ is the ideal $(x)$ and $S$ is $(x^{m-1})$, including
$m=1$. These conditions are closed, and finite truncations of
elements of $S$ belong to $EA$. The local perfect pairing of
Lemma~\ref{res:perfect} identifies the orthogonal complement of
$(x)$ with $(x^{m-1})$. Single-block tests give the radical
assertions globally.

For the conormal space define a map $B\to A/S$ on a simple tensor
by sending $f\otimes g$ to $fg'$ modulo $S$. Use holomorphic
representatives on each diagonal block and set the map to zero on
the other blocks. A change of representative for $g$ is locally a
multiple of $d$, whose derivative is a multiple of $d'$ modulo $d$.
The map is therefore independent of the representatives. For
continuity take the extension of $g_n$ in \eqref{syn:ext} on a
slightly wider strip. Its derivative on $R_n$ is bounded by
$O(W_n^C\|g_n\|_n)$ by Cauchy's estimate and the extension bound.
The resulting projective norm estimate gives a continuous map
on the rapidly decreasing arrays. The product rule shows that
it kills $I^2$ and is $A$-linear on $I$ for the action through
$\mu$ modulo $\overline{I^2}$.

In the reverse direction send $h\in A$ to the class of the array
with diagonal entries $(w-z)h_n(z)$ and zero other entries.
This map is continuous because $w-in$ and $z-in$ are uniformly
bounded on $R_n$. On any finite truncation the calculation
reduces to pairs of individual zero parameters. For distinct
points the corresponding block is already its own square in
$I$. For a point of multiplicity $m$ put $x=z-z_0$, $y=w-z_0$.
The kernel of multiplication in $\C[x,y]/(x^m,y^m)$ is generated
by $y-x$. Modulo $(y-x)^2$ the identity $y^m-x^m=0$ gives
$m x^{m-1}(y-x)=0$. Thus the reverse map kills $S$ and every
class is represented by $(y-x)h(x)$. Differentiating in $y$
and setting $y=x$ recovers $h$ modulo $(x^{m-1})$. This proves
that the maps are inverse on finite truncations. By density and
continuity the reverse map kills all of $S$, and the two induced
maps are inverse on the indicated Hausdorff quotients. The
dimension follows from the local description of $S$.
\end{proof}

\section{The degree on the relative self-product}\label{sq}
\subsection{Degree of an exterior product}

Fix a component as in Theorem~\ref{intro:trace}. Use the
identification with $A=\mathcal Q_\infty$ in
Section~\ref{res:section}. For $f,g\in\mathcal S_\infty$ write
\[
 X_L(f,g)=p_1^*\iota([F_f])\smile
                 p_2^*\overline{\iota([F_g])}.
\]
Let $V_{\chi,L}$ be the algebraic span of these classes.
The geometric pullback $\delta_L^*$ vanishes on $V_{\chi,L}$.
The coefficient diagonal multiplies the two transforms, after
reflection of the second, and gives a trace.

\begin{theorem}\label{sq:degree}
There is a unique linear functional on $V_{\chi,L}$ satisfying
\begin{equation}\label{sq:formula}
 \deg_{\chi,L} X_L(f,g)
       =-\Tr_A M_{[F_fF_g^\sharp]}=-\mathcal B(f,g).
\end{equation}
The degrees agree under pullback and normalized transfer
between levels. For $h=f*\widetilde g$ one has
\begin{equation}\label{sq:arithmetic}
 \begin{aligned}
 \deg_{\chi,L}X_L(f,g)={}&
    \sum_{v\nmid\infty}\sum_{j\in C_L}\mathcal C_{v,L,j}(h)
    -\sum_{\nu=1}^D\mathcal A_{\mu_\nu}(h)\\
    &-(\log\mathfrak c)h(0)-P_\Lambda(h).
 \end{aligned}
\end{equation}
In particular the degree equals $I_\Lambda(h)$ if the
transform of $f$ vanishes at all centered poles.
\end{theorem}

\begin{proof}
Theorem~\ref{out:split} identifies the span with
$A\otimes_\C\bar A$. The map $(a,\bar b)\mapsto ab^\sharp$
is bilinear in these coordinates. Indeed the vanishing conditions
of Corollary~\ref{syn:matching} define an ideal preserved by
reflection. The regular trace of Theorem~\ref{res:trace} gives
\eqref{sq:formula} after changing sign. This proves existence
and uniqueness, including independence of the representatives.
Under pullback a product has the same two entries, and
normalized transfer takes it back to the original product.

For compactly supported tests, sum \eqref{out:tag} over $j$
and apply \eqref{glob:formula} with
$Z_\Lambda(h)=\mathcal B(f,g)$. To extend the equality, approximate
the two tests by smooth cutoffs in $\mathcal S_\infty$.
Convolution is continuous there by the exponential weight
inequality $e^{b|x+y|}\le e^{b|x|}e^{b|y|}$ for $b\ge0$.
Absolute convergence of \eqref{glob:power-traces} on a sufficiently
far right line bounds the sum over finite places and powers
by an exponential seminorm of $h$. In \eqref{glob:arch} use the
first derivative near zero and an exponential weight at infinity.
The zero sum is continuous by Lemma~\ref{syn:rect}. Finally,
$F_h=F_f F_g^\sharp$ gives the assertion at the poles.
\end{proof}

For the unit coefficient over $\Q$, if $F_f(\pm1/2)=0$, the
conductor term and the polar term both disappear. We get
\[
 \deg_{\mathbf1,L}X_L(f,g)
 =\sum_p\sum_{k\ge1}(\log p)p^{-k/2}
        \{h(k\log p)+h(-k\log p)\}-\mathcal A_0(h).
\]
A positive time $k\log p$ contributes at the label $k\bmod L$
of the translated graph. The sum over labels in
\eqref{sq:arithmetic} uses counting measure. Normalized transfer
on cohomology divides the sum over the sheets by the degree of
the cover.

\subsection{Which weights give a pairing on the quotient?}

For $v\mid p$, the $k$th return has time $n\log p$ with
$n=kd_v$. Write
\begin{equation}\label{sq:collect}
 c_{p,n}=\sum_{\substack{v\mid p\\ d_v\mid n}}d_v a_v(n/d_v).
\end{equation}
Take a bounded sequence of complex numbers $(\lambda_n)_{n\ge1}$.
Multiply the contribution at each positive time $n\log p$ by
$\lambda_n$ and the one at the opposite time by
$\overline{\lambda_n}$. Weights determined by the relative
label of each positive return give a periodic sequence.
Keep the terms at infinity, the conductor and the poles fixed.

The change in the right side of \eqref{sq:arithmetic} is
$S(f*\widetilde g)$, where $S=S_++S_-$ is the measure
\[
 S_+=\sum_{p,n\ge1} b_{p,n}\delta_{n\log p},\qquad
 S_-=\sum_{p,n\ge1}\overline{b_{p,n}}\delta_{-n\log p},\qquad
 b_{p,n}=(\lambda_n-1)(\log p)p^{-n/2}c_{p,n}.
\]
In these sums $p$ runs over rational primes. Let
\[
 \mathcal U=\{f\in\mathcal S_\infty:
           F_f(\beta-1/2)=0\text{ for every pole }\beta\}.
\]
On either $\mathcal S_\infty$ or $\mathcal U$, we say that a
pairing descends if it depends only on $[F_f],[F_g]$ in $A$.
This formulation also applies to the analytic quotient in
Section~\ref{syn} when there is no sheaf realization.

\begin{theorem}\label{sq:weights}
Assume \eqref{syn:object} and its analytic hypotheses.
\begin{enumerate}[label=\textup{(\roman*)}]
\item For the unit coefficient over $\Q$, the modified degree
descends on $\mathcal S_\infty$ if and only if $\lambda_n=1$
for every $n\ge1$.
\item Suppose $\lambda_1=1$. Assume that $a_v(k)$ is bounded
uniformly in $v,k$ outside finitely many places, and that
$q_v^{-k/2}a_v(k)\to0$ as $k\to\infty$ at each exceptional
place. The modified degree descends on $\mathcal U$ if and
only if
\[
          (\lambda_n-1)c_{p,n}=0\quad\text{for all }p,n .
\]
\end{enumerate}
\end{theorem}

\begin{proof}
The original pairing descends by \eqref{res:regular}.
Thus we can work with its change $S(f*\widetilde g)$.
If the indicated coefficients vanish the change is zero.
We prove necessity.

\emph{Detection of the first return.}
For the unit coefficient over $\Q$ take $f$ with transform
$D_0$ as in Lemma~\ref{syn:bounds}. Such an $f$ belongs to
$\mathcal S_\infty$ and $[F_f]=0$ by
Corollary~\ref{syn:matching}. If the pairing descends on the
whole space, testing against a smooth approximate identity
and translating $f$ gives, for every $x\in\R$,
\[
 B_+(x)+B_-(x)=0,\qquad
 B_\pm(x)=\int f(t-x)\,dS_\pm(t).
\]
The approximation converges after convolution in
$\mathcal S_\infty$, on which $S$ acts continuously. As
$x\to-\infty$, $B_+(x)$ decays faster than every exponential,
since $S_+$ is supported on the positive half-line and
$\int e^{-ct}\,d|S_+|(t)<\infty$ for $c>1/2$.
The same bound for $B_-$ at $+\infty$ gives rapid exponential
decay of $B_+$ at both ends. Hence the left side below is entire,
and absolute convergence gives, initially for $\Re z>1/2$,
\[
 \int_\R B_+(x)e^{-zx}\,dx
   =D_0(z)\sum_{p,n\ge1}
        (\lambda_n-1)(\log p)p^{-n(1/2+z)} .
\]
Near $z=1/2$ the terms with $n\ge2$ form a holomorphic function.
The terms with $n=1$ differ from
$-(\lambda_1-1)\zeta'/\zeta(1/2+z)$ by a holomorphic function
there. Since $D_0(1/2)\ne0$, the simple pole of $\zeta$ at one
forces $\lambda_1=1$. Part (ii) will now give (i), since
$c_{p,n}=1$ in this case.

\emph{Size of the remaining atoms.}
Under the assumptions of (ii), $|S|$ has bounded mass on
intervals of length one. In fact the nonexceptional terms with
$n\ge3$ are absolutely summable, since $\sum_{v\mid p}d_v\le[K:\Q]$.
The exceptional terms lie on finitely many arithmetic progressions
with coefficients tending to zero. The nonexceptional terms with
$n=2$ are bounded in absolute value by a constant times $(\log p)/p$.
We give a more precise estimate. For $0<\delta<1/4$,
\begin{equation}\label{sq:thin}
 \limsup_{x\to+\infty}|S|([x,x+\delta])
              \ll\delta\log(e/\delta).
\end{equation}
Indeed put $Y=e^{x/2}$ and $m=\lfloor Y\rfloor-1$.
Choose $r=\lceil Ye^{\delta/2}\rceil-m$. Then
$r=O(\delta Y+1)$ and $r<m$ for large $Y$. Every relevant
prime satisfies $m<p\le m+r$, so divides $\binom{m+r}{r}$.
Consequently the sum of their logarithms is at most
$r\log(e(m+r)/r)$. Divide by $Y$ and take the upper limit.
The remaining terms tend to zero on these intervals.
This proves \eqref{sq:thin} and, by covering unit intervals
and using reflection, the asserted uniform bound.

\emph{Recurrence forced by descent.}
Choose $f$ with $F_f=P_0D_0$. Then $f\in\mathcal U$,
$[F_f]=0$ and $f\ne0$. The space $\mathcal U$ is invariant
under translations. Descent applied to $R_xf$ and $f$
therefore gives
\[
     S*\psi=0,\qquad \psi(x)=(f*\widetilde f)(-x).
\]
The measure $S$ is tempered by the unit-interval bound.
The Fourier transform of $\psi$ is entire and nonzero as a
function, since $\psi(0)=\|f\|_2^2>0$ and $\psi$ has all
exponential decay rates. Thus $\widehat S$ is supported on a
discrete subset of the real axis.

For a Schwartz function $\phi$ with compactly supported Fourier
transform, $S*\phi$ is bounded and has finite Fourier support.
It is a trigonometric polynomial. Indeed a distribution supported
at one point depends only on finitely many derivatives there.
To see this, take its order on a compact neighbourhood and
multiply a test whose jet of that order vanishes by cutoffs
shrinking to the point. Taylor's formula makes all derivatives
up to that order tend uniformly to zero. Localizing at the
finitely many frequencies therefore gives a sum of polynomials
times exponentials. Boundedness excludes positive polynomial
degree, since division by the largest positive power would give
a trigonometric polynomial tending to zero at infinity, whose
mean square forces all its coefficients to vanish.

Every Schwartz function is a Schwartz limit of functions with
smooth compactly supported Fourier transform, by cutting off its
Fourier transform. The unit-interval bound makes the convergence
after convolution with $S$ uniform. Thus for any
$\eta\in C_c^\infty(\R)$ the function
$x\mapsto\int\eta(t-x)\,dS(t)$ is a uniform limit of
trigonometric polynomials. It returns arbitrarily close to its
value at zero along arbitrarily large positive translations.
For a finite set of frequencies this follows by taking a
convergent subsequence of the integer translates in the product
of their phase circles and subtracting two widely separated
indices. Uniform approximation then gives the claim for $\eta$.

For any atom $t_0$ choose $0\le\eta\le1$ supported in an interval
of length $\delta$ about $t_0$, equal to one at $t_0$ and
meeting no other point of the locally finite set
$\{\pm n\log p\}$. Recurrence and \eqref{sq:thin} imply
$|S(\{t_0\})|\ll\delta\log(e/\delta)$. Letting $\delta$ decrease
to zero eliminates every atom. Unique factorization separates
the times $n\log p$ for different pairs $(p,n)$, so all
$b_{p,n}$ vanish.
\end{proof}

In particular, any rule for summing the relative labels that
works on the full quotient for every coefficient must give
weight one to each label. For a single coefficient a vanishing
sum in \eqref{sq:collect} can hide cancellations among places
with the same return time.

\section{The strip determined by the gamma factors}\label{det:gamma}
Fix a component satisfying \eqref{syn:object} and the hypotheses
of Section~\ref{syn}.
Suppose the archimedean factors have the real Hodge shifts of
Section~\ref{arch:hod}. Sum the kernels of the infinite places and
write $a_m$ for the resulting nonnegative bounded multiplicities,
assumed not all zero. Set
\[
 \alpha=\tfrac12\min\{m:a_m>0\},\qquad
 k(x)=\sum_{a_m>0}a_m e^{-m|x|/2}\quad(x\ne0),\qquad
 \Psi(\xi)=\sum_{a_m>0}\frac{16a_m\xi^2}{m(m^2+4\xi^2)} .
\]
Here $\xi\in\C$ excludes $\pm im/2$ for $a_m>0$. For angular
twists with nonreal shifts use \eqref{glob:arch}.
The Fourier variable of Section~\ref{sec:arch-green-general} is
$\xi=iz$ in the Laplace coordinates. For $t\ge0$ and $\omega\in\R$
consider multiplication by $h_{t,\omega}(z)=e^{-t\Psi(iz-\omega)}$.
As operators on $L^2(\R)$ these are positive selfadjoint contractions.
Only the unmodulated operator is used for preservation of the cone
of nonnegative functions.

\begin{proposition}\label{det:strip}
For $t>0$ the image of $\mathcal S_\infty$ under this Hilbert operator
meets $\mathcal S_\infty$ only in zero. The multipliers
act continuously on $\mathcal H_\alpha$ and descend to
$\mathcal Q_\alpha$, inducing an action on the full jet at each
interior zero. The natural map $\mathcal Q_\infty\to\mathcal Q_\alpha$
has dense image. It is injective precisely when all zeros are in
$S_\alpha$, and a topological isomorphism precisely when
$b_0=\sup_{z\in\mathcal Z}|\Re z|<\alpha$, with $b_0=0$ for an empty
divisor.
\end{proposition}
\begin{proof}
The series for $\Psi$ converges normally away from its discrete poles.
At $\xi=i\alpha$ the residue is $i a_{2\alpha}\ne0$. For $t>0$
the multiplier therefore has an essential singularity at
$z=\alpha-i\omega$. If the output also belongs to $\mathcal S_\infty$,
its entire transform agrees with $h_{t,\omega}F_f$ on the imaginary
axis by continuity, hence throughout the strip. No nonzero entire
$F_f$ can cancel the essential singularity at the boundary.

For $|\Im\xi|<\alpha$ the integral for $\Psi$ in
Theorem~\ref{thm:arch-dirichlet} extends holomorphically by local
domination, since $k(x)=O(e^{-\alpha|x|})$ at infinity. Thus
\begin{align}
 \mathcal D(b)&=2\int_0^\infty k(x)(\cosh(bx)-1)\,dx
      =\sum_{a_m>0}\frac{16a_m b^2}{m(m^2-4b^2)},\quad 0\le b<\alpha,
       \label{det:growth}\\
 \Re\Psi(u+iv)&=-\mathcal D(|v|)+
          2\int_0^\infty k(x)\cosh(vx)(1-\cos(ux))\,dx .
          \label{det:psi}
\end{align}
Both integrals converge by the bounds at zero and infinity.
Thus $|h_{t,\omega}|\le e^{t\mathcal D(b)}$ on $|\Re z|\le b$.
This proves continuity as a multiplier, and compact convergence
together with the rapid tails gives strong continuity in the
parameters. Multiplication preserves the ideal by
Corollary~\ref{syn:matching}.

Density follows by time cutoffs. If a zero is omitted, including
a boundary zero, \eqref{syn:ext} supplies a nonzero kernel class
with just that jet. Otherwise injectivity follows from synthesis.
If $b_0<\alpha$, choose the rectangles of Lemma~\ref{syn:rect}
with $b_0<b<\alpha$. Jet restriction on $\mathcal H_\alpha$ then
has the same continuous right inverse and the same sequence
space as in Theorem~\ref{syn:trace}. Finally suppose all zeros are
interior but $b_0=\alpha$. The seminorm
$\sup_{z_i\in\mathcal Z}|f(z_i)|$ is continuous on $\mathcal Q_\infty$
since it is bounded by $p_{\alpha,0}$ on representatives. A continuous
inverse on the image would therefore bound this supremum by a
multiple of a single $p_{b,N}(f)$ with $b<\alpha$. Fix $|\Re z_i|>b$
and put $f(z)=\exp((z-z_i)^2+h(z-z_i))$. Its value at $z_i$ is one,
whereas $p_{b,N}(f)\ll_{b,N,z_i}e^{-|h|(|\Re z_i|-b)}$ for real $h$
of the same sign as $\Re z_i$. Letting $|h|\to\infty$ contradicts
continuity. The open mapping theorem for Fr\'echet spaces also rules
out surjectivity in this case.
\end{proof}

\begin{theorem}[Exponential growth of the gamma multipliers]\label{det:rates}
Let $J_i$ be the full jet at $z_i\in\mathcal Z\cap S_\alpha$.
For any norm on $J_i$,
\[
 \lim_{t\to\infty}t^{-1}\log\|h_{t,\omega}|_{J_i}\|
       =-\Re\Psi(iz_i-\omega),\qquad
 \sup_{\omega\in\Q}(-\Re\Psi(iz_i-\omega))=\mathcal D(|\Re z_i|).
\]
If $b_0<\alpha$, the infimum of the numbers $c\ge0$ for which
every continuous seminorm $p$ on $\mathcal Q_\infty$ admits a
continuous seminorm $q$ with
\[
 p(h_{t,\omega}u)\le e^{ct}q(u)\qquad(t\ge0,\ \omega\in\R)
\]
is $\mathcal D(b_0)$. That infimum vanishes exactly
when every zero lies on the critical line.
\end{theorem}
\begin{proof}
On $J_i$ put $N_i=\Psi(i(z_i+\eps)-\omega)-\Psi(iz_i-\omega)$
modulo $\eps^{m_{z_i}}$. The multiplier is
$e^{-t\Psi(iz_i-\omega)}e^{-tN_i}$. The second factor is polynomial
in $t$ and has eigenvalue one, so its logarithmic growth rate is
zero. In \eqref{det:psi} equality in the lower
bound is attained at $\omega=-\Im z_i$. Continuity gives the
rational supremum. For the global lower bound take $p$ to be
the norm of the projection onto $J_i$ and lift a basis of $J_i$
by \eqref{syn:ext}. The estimate then gives
$\|h_{t,\omega}|_{J_i}\|\le C_i e^{ct}$, hence
$c\ge\mathcal D(|\Re z_i|)$ for every $i$.
Conversely for any $b_0<b<\alpha$, the realization in
Theorem~\ref{syn:trace} with rectangles of half-width $b$ bounds
each block operator by $e^{t\mathcal D(b)}$ in its interpolation
norm. These sequence seminorms give the quotient topology for
each such $b$. Taking the supremum over the zeros in the lower
bound and letting $b$ decrease to $b_0$ in the upper bound proves
the formula, since $\mathcal D$ is continuous and strictly increasing
on $[0,\alpha)$ with $\mathcal D(0)=0$. For the empty divisor the
quotient is zero and the infimum is zero.
\end{proof}

\begin{example}\label{det:sym}
For $M_n$ of Section~\ref{fin:elliptic} the Euler product and
reflection give $b_0\le1/2$. The gamma pole distances computed there
give $b_0<\alpha$ whenever $4\nmid n$. Hence the multipliers act
on $\mathcal Q_\infty$ with the growth rate in Theorem~\ref{det:rates}.
If $4\mid n$, exclusion of zeros on the two boundary lines gives
injectivity in Proposition~\ref{det:strip}. Identifying the two
quotients topologically requires a uniform gap from those lines.
\end{example}

\section{Singular values of matrices formed from prime coefficients}
\label{det:prime}
The multipliers above act on a space defined using a completed
function. There is also a test using only first traces at finite
places, the degree and the locations of the poles. Fix the data of
\eqref{glob:completion} with $D\ge1$, $\Re\mu_\nu\ge0$, and uniformly
bounded local dimensions. Suppose all eigenvalues of $A_v$ have
modulus at most one at good places and at most $\sqrt{q_v}$ at the
finitely many remaining places. Then all zeros and poles lie in
$0\le\Re s\le1$ by absolute convergence and reflection.
Write $q_v=p^{d_v}$ for $v\mid p$ and set
\[
 c_p=\sum_{\substack{v\mid p,\ d_v=1\\v\ {\rm good}}}a_v(1).
\]
Adding the traces before forming the operator retains cancellations
among places with the same period.

Fix $a>D/2$. For $T$ sufficiently large put $R=a\log T$.
Give $H_0^1(-R,R)$ the norm $(\|f\|_2^2+\|f'\|_2^2)^{1/2}$ and
extend its elements by zero. Let $H_T$ be its closed subspace
defined by $F_f(\beta-1/2)=0$ at all poles. Define $K_T$ by
\begin{equation}\label{det:matrix}
 \langle K_T f,g\rangle_{H_T}=
 \sum_{|\log p-T|\le 2R}\frac{(\log p)c_p}{\sqrt p}
                (f*\widetilde g)(\log p-T).
\end{equation}
The inner product is linear in the first entry. With the compact
inclusion $J:H_T\to L^2(\R)$ by zero extension, the convolution
value at $x$ is $\langle J^*R_{-x}Jf,g\rangle_{H_T}$.
Thus $K_T$ is compact and need not be selfadjoint. Write $s_j$
for singular values in decreasing order, padded with zeros.

\begin{theorem}\label{det:sing}
For each fixed $j\ge1$ one has
\[
 \lim_{T\to\infty}\frac{\log(1+s_j(K_T))}{T}=\beta_j,\qquad
 \beta_j=\sup\{b>0:\#\{z\in\mathcal Z:\Re z\ge b\}\ge j\},
\]
with $\sup\varnothing=0$ and distinct zeros counted once.
The same limit holds for compression to a family of subspaces
of dimension $O(T\log T)$ specified below independently of the zeros.
In particular the critical-line assertion is equivalent to
$s_1(K_T)\ll_\varepsilon e^{\varepsilon T}$ for every $\varepsilon>0$.
\end{theorem}

\begin{proof}
We use the characterization $s_j(A)=\inf_{\rank B<j}\|A-B\|$ for
compact operators between Hilbert spaces. Truncating a singular
value expansion gives the upper bound for the infimum. For the lower
bound, $B$ kills a unit vector in the span of the first $j$ right
singular vectors whenever $s_j(A)>0$. In particular
\[
 |s_j(A)-s_j(A')|\le\|A-A'\|,\qquad
 s_j(Y^*AX)\le\|Y\|\,s_j(A)\,\|X\|
\]
for bounded maps $X,Y$ of the appropriate sizes.

Let $B_*=1/2$. The translated form
\[
 \mathcal B(R_{T/2}f,R_{-T/2}g)=
   \sum_{z\in\mathcal Z}m_z e^{Tz} F_f(z)\overline{F_g(z^*)}
   =\langle U_T f,g\rangle
\]
defines a trace class operator. Indeed on $|\Re z|\le B_*$,
Cauchy--Schwarz and integration by parts give
\begin{equation}\label{det:sob}
 |F_f(z)|\ll \sqrt R\,e^{B_*R}(1+|z|)^{-1}\|f\|_{H_T}.
\end{equation}
Lemma~\ref{syn:rect} gives $\sum m_z(1+|z|)^{-2}<\infty$,
so the rank-one series converges in trace norm for each fixed $T$.
Deleting terms with $\Re z>\beta_j+\eta$, for $\eta>0$, removes
rank at most $j-1$. Hence
\[
 s_j(U_T)\ll R e^{2B_*R+(\beta_j+\eta)T}.
\]
This upper bound also holds on every compression.

\smallskip\noindent\emph{Isolating finitely many zeros.}
If $\beta_j>0$, choose $0<b<\beta_j$ and distinct $z_1,\ldots,z_j$
with $\Re z_i>b$. Use \eqref{det:isolate} at $z_i$ and $z_i^*$.
Each inverse transform $u$ so obtained extends holomorphically
to $|\Im x|<\pi D/4$, bounded on smaller strips by
Lemma~\ref{syn:bounds} and inversion. On the real axis there is
a constant $c>0$ such that
\begin{equation}\label{det:tail}
 |u(x)|+|u'(x)|\ll \exp(-c\exp(2|x|/D)).
\end{equation}
To see this, on the line $\Re z=\sigma$ with $\sigma$ sufficiently
large, rotate the path in Euler's integral for $\Gamma(u_0+iv)$
by $\operatorname{sgn}(v)\pi/4$. Its absolute value is at most
$\Gamma(u_0)2^{u_0/2}e^{-\pi |v|/4}$ for $u_0>0$.
Each of the $D$ gamma arguments has real part $\sigma/2+O(1)$
and imaginary part $y/2+O(1)$. Stirling's formula for the real
arguments and the bounded Dirichlet series therefore give
\[
 \int_\R(1+|\sigma+iy|)|G_i(\sigma+iy)|\,dy
   \ll\exp\big((D/2)\sigma\log\sigma+C\sigma\big).
\]
Reflection gives the same estimate on the opposite line, interchanging
the two isolators up to constant factors. Shift the
inversion contour toward the side with the sign of $x$, using
Lemma~\ref{syn:bounds} on each intervening strip. Inversion adds
$-\sigma|x|$ to the exponent. For $|x|$ large take
$\sigma=c_0\exp(2|x|/D)$ with $(D/2)\log c_0+C<0$ to obtain
\eqref{det:tail}.

Cut off these fixed functions smoothly between $R-1$ and $R$ in
absolute value with bounded first derivatives. Correct their polar
values using fixed smooth functions supported in $[-1,1]$. For
example, let $\chi$ be a nonnegative smooth bump there, positive
on the interior. For the distinct centered poles $\lambda$ use
the span of $\chi(x)e^{\bar\lambda x}$. Evaluation of the transforms
at those poles gives an invertible Gram matrix by independence of
the exponentials. For every fixed $A'>0$, the errors in the
corrected transforms are
\[
 O_{A'}(e^{-A'T}(1+|z|)^{-1})\quad (|\Re z|\le B_*).
\]
Indeed the weighted $L^1$ errors for the functions and their first
derivatives are $O_{A'}(e^{-A'T})$ by \eqref{det:tail} and $2a/D>1$.
The polar corrections are of the same size. Let
$X_T,Y_T:\C^j\to H_T$ have these corrected functions for $z_i,z_i^*$
as their respective columns. Their norms stay bounded. The exact
isolators give a diagonal matrix, so for $A'>B_*$ the summable
majorant in \eqref{det:sob} gives
\[
 Y_T^*U_TX_T=\operatorname{diag}(m_{z_i}e^{Tz_i})+o(1)
\]
in operator norm. Its least singular value is $\gg e^{bT}$, giving
$s_j(U_T)\gg e^{bT}$.
Let $b\uparrow\beta_j$. For $\beta_j=0$ the lower bound for the
logarithmic limit is automatic.

\smallskip\noindent\emph{Finite test spaces.}
For fixed $0<\delta<\pi D/16$ partition $[-R,R]$ into
$\lceil 2R/\delta\rceil$ equal intervals. Their lengths lie in
$[\delta/2,\delta]$ for large $T$. Use continuous piecewise polynomials
of degree at most $N=\lceil(2B_*+6)T/\log 2\rceil$ vanishing at the
outer endpoints. Adjoin the fixed polar interpolation functions and
then impose the polar constraints. This gives subspaces of $H_T$ of
dimension $O(T\log T)$. For each isolator before cutoff use Taylor
polynomials about the midpoints. On circles of radius $2\delta$
the functions are uniformly bounded. The ratio of the half-length
to this radius is at most $1/4$, so Cauchy's estimates bound both
Taylor errors, in value and first derivative, by
$O_\delta((N+1)4^{-N})=O_\delta(2^{-N})$. Add a linear correction
on each interval to match the exact values at interior nodes and
zero at the two outer nodes. The lower length bound and
\eqref{det:tail} keep both errors $O_\delta(2^{-N})$.

The resulting piecewise derivatives are weak derivatives by
continuity. Before polar correction the $L^1$ errors for the
functions and their first derivatives with weight $e^{B_*|x|}$
are $O(R e^{B_*R}2^{-N})$, including the discarded tails by
\eqref{det:tail}. The fixed polar corrections preserve this bound
and the $H_T$ norms stay bounded. Integration by parts gives
transform errors $O(e^{-(2B_*+3)T}(1+|z|)^{-1})$ on $|\Re z|\le B_*$.
The preceding lower bound thus applies to the compression, since
both test families now belong to its finite space.

\smallskip\noindent\emph{Removing higher powers.}
For $h=f*\widetilde g$ the translated convolution is $h(x-T)$,
supported in $[T-2R,T+2R]$. Apply Theorem~\ref{glob:explicit-theorem}.
Approximation by smooth tests with the fixed polar corrections
is legitimate by \eqref{det:sob} and uniform convergence of the
convolutions. The pole and diagonal terms vanish. Only positive
periods occur. For unit vectors $\|h\|_\infty\le1$, so the gamma
terms are $O(R e^{-(T-2R)/2})$ by \eqref{glob:arch}.
At each bad place $q_v^{-k/2}|a_v(k)|\le\dim D_v$, and at
most $1+4R/\ell_v$ powers occur. These places contribute $O(R)$.
At good places put $m=d_vk$. For $m\ge2$ there are $O(T)$ possible
$m$ and $p\le e^{(T+2R)/2}$. Each term is
$O(T e^{-(T-2R)/2})$, with boundedly many places for each $p$.
This gives $O(T^2e^{2R})$ in operator norm. The terms with $m=1$
enter \eqref{glob:formula} as $-\langle K_T f,g\rangle_{H_T}$.
Thus $\|U_T+K_T\|\ll T^2e^{2R}$, also after compression. Since
$R=a\log T$ and $s_j(-K_T)=s_j(K_T)$, the perturbation bound
changes $\log(1+s_j)$ by at most $O(\log T)$. This proves both
limits. Reflection gives the last equivalence.
\end{proof}

For a nonorthonormal basis $(e_i)$ of the finite space, put
$G_{ij}=\langle e_j,e_i\rangle$ and $A_{ij}=\langle K_T e_j,e_i\rangle$.
The matrix whose singular values occur in the theorem is
$G^{-1/2}AG^{-1/2}$. The dimension estimate concerns the test
space. The number of primes in the defining sum can be much larger.

\section*{Disclosure of AI use}
This manuscript was generated primarily by artificial intelligence and has not undergone human review.

\clearpage
\phantomsection
\addcontentsline{toc}{section}{References}
\bibliographystyle{amsplain}
\bibliography{WindingRealizations}

@misc{AWC2026,
 author={Lee, {SeungJu}},title={Arithmetic winding curves in {$\mathbb F_1$} geometry},
 year={2026}, eprint={2611.30682v3}, archivePrefix={arXiv},
 url={https://arxiv.org/abs/2611.30682v3},
 note={\arx{2611.30682v3}, version dated 26 November}}

@article{ArchCCM2007,
  author = {Connes, Alain and Consani, Caterina and Marcolli, Matilde},
  title = {Noncommutative geometry and motives: the thermodynamics of endomotives},
  journal = {Advances in Mathematics},
  volume = {214},
  number = {2},
  pages = {761--831},
  year = {2007},
  doi = {10.1016/j.aim.2007.03.006},
  url = {https://doi.org/10.1016/j.aim.2007.03.006},
  note={\doiurl{10.1016/j.aim.2007.03.006}}
}

@misc{ArchDLMF,
 author={{National Institute of Standards and Technology}},
 title={{NIST Digital Library of Mathematical Functions}},
 note={\href{https://dlmf.nist.gov/5.7}{\S5.7},
 \href{https://dlmf.nist.gov/5.9}{\S5.9} and
 \href{https://dlmf.nist.gov/25.11}{\S25.11}}
}

@article{ArchDeglise2008,
  author = {D{\'e}glise, Fr{\'e}d{\'e}ric},
  title = {Around the {G}ysin triangle {II}},
  journal = {Documenta Mathematica},
  volume = {13},
  pages = {613--675},
  year = {2008},
  doi = {10.4171/DM/256},
  url = {https://doi.org/10.4171/DM/256},
  note={\doiurl{10.4171/DM/256}}
}

@article{ArchJL2023,
  author = {Jiang, Dihua and Luo, Zhilin},
  title = {Certain {Fourier} operators and their associated {P}oisson summation formulae on {$\mathrm{GL}_1$}},
  journal = {Pacific Journal of Mathematics},
  volume = {326},
  number = {2},
  pages = {301--372},
  year = {2023},
  doi = {10.2140/pjm.2023.326.301},
  url = {https://msp.org/pjm/2023/326-2/p05.xhtml},
  note={\doiurl{10.2140/pjm.2023.326.301}}
}

@article{ArchSchoenberg1938,
  author = {Schoenberg, I. J.},
  title = {Metric spaces and positive definite functions},
  journal = {Transactions of the American Mathematical Society},
  volume = {44},
  number = {3},
  pages = {522--536},
  year = {1938},
  doi = {10.1090/S0002-9947-1938-1501980-0},
  url = {https://pages.stat.wisc.edu/~wahba/stat860/pdf1/schoenberg.1938.pdf},
  note={\doiurl{10.1090/S0002-9947-1938-1501980-0}}
}

@misc{BHM,
 author={Bzd{\k e}ga, Bart{\l}omiej and Herrera-Poyatos, Andr{\'e}s and Moree, Pieter},
 title={Cyclotomic polynomials at roots of unity},
 year={2017}, eprint={1611.06783v2}, archivePrefix={arXiv},
 url={https://arxiv.org/abs/1611.06783v2},
 note={\arx{1611.06783v2}, 9 January}
}

@article{BLGHT2011,
  author = {Barnet-Lamb, Tom and Geraghty, David and Harris, Michael and Taylor, Richard},
  title = {A Family of {Calabi--Yau} Varieties and Potential Automorphy {II}},
  journal = {Publications of the Research Institute for Mathematical Sciences},
  volume = {47},
  number = {1},
  pages = {29--98},
  year = {2011},
  doi = {10.2977/PRIMS/31},
  url = {https://ems.press/journals/prims/articles/4468},
  note={\doiurl{10.2977/PRIMS/31}}
}

@book{Hatcher2002,
  author={Hatcher, Allen},
  title={Algebraic Topology},
  publisher={Cambridge University Press},
  address={Cambridge},
  year={2002},
  isbn={978-0-521-79540-1},
  note={\href{https://pi.math.cornell.edu/~hatcher/AT/ATpage.html}{Authorized electronic edition}},
  url={https://pi.math.cornell.edu/~hatcher/AT/ATch3.4.pdf}
}

@article{FRS,
 author={Fesenko, Ivan and Ricotta, Guillaume and Suzuki, Masatoshi},
 title={Mean-periodicity and zeta functions},
 journal={Annales de l'Institut Fourier},
 volume={62}, number={5}, year={2012}, pages={1819--1887},
 doi={10.5802/aif.2737},
  note={\doiurl{10.5802/aif.2737}}
}

@article{GilletSoule1990,
  author = {Henri Gillet and Christophe Soul{\'e}},
  title = {{Arithmetic intersection theory}},
  journal = {Publications Math{\'e}matiques de l'IH{\'E}S},
  volume = {72},
  year = {1990},
  pages = {93--174},
  doi = {10.1007/BF02699132},

  url = {https://www.numdam.org/articles/10.1007/BF02699132/},
  note={\doiurl{10.1007/BF02699132}}
}

@article{MCBCDT,
  author={Breuil, Christophe and Conrad, Brian and Diamond, Fred and Taylor, Richard},
  title={On the modularity of elliptic curves over {$\mathbf{Q}$}: wild 3-adic exercises},
  journal={Journal of the American Mathematical Society},
  volume={14},
  number={4},
  pages={843--939},
  year={2001},
  doi={10.1090/S0894-0347-01-00370-8},
  url={https://doi.org/10.1090/S0894-0347-01-00370-8},
  note={\doiurl{10.1090/S0894-0347-01-00370-8}}
}

@article{MCDKNP,
  author={Dotto, Emanuele and Krause, Achim and Nikolaus, Thomas and Patchkoria, Irakli},
  title={{Witt} vectors with coefficients and characteristic polynomials over non-commutative rings},
  journal={Compositio Mathematica},
  volume={158},
  number={2},
  pages={366--408},
  year={2022},
  doi={10.1112/S0010437X22007254},
  url={https://www.cambridge.org/core/journals/compositio-mathematica/article/witt-vectors-with-coefficients-and-characteristic-polynomials-over-noncommutative-rings/26F8B8A6E4C4EBFAE28DB8B0B88F02C3},
  note={\doiurl{10.1112/S0010437X22007254}}
}

@incollection{MCDeligneConstants,
  author={Deligne, Pierre},
  title={Les constantes des {\'e}quations fonctionnelles des fonctions {$L$}},
  booktitle={Modular functions of one variable, {II}},
  series={Lecture Notes in Mathematics},
  volume={349},
  pages={501--597},
  publisher={Springer},
  address={Berlin},
  year={1973},
  doi={10.1007/BFb0066719},
  note={\doiurl{10.1007/BFb0066719}},
  url={https://publications.ias.edu/sites/default/files/Number20.pdf}
}

@article{MCDeligneWeilI,
  author={Deligne, Pierre},
  title={La conjecture de {Weil}: {I}},
  journal={Publications Math{\'e}matiques de l'IH{\'E}S},
  volume={43},
  pages={273--307},
  year={1974},
  doi={10.1007/BF02684373},
  url={https://www.numdam.org/item/PMIHES_1974__43__273_0/},
  note={\doiurl{10.1007/BF02684373}}
}

@article{MCNewtonThorneHilbert,
  author={Newton, James and Thorne, Jack A.},
  title={Symmetric power functoriality for {Hilbert} modular forms},
  journal={Annals of Mathematics},
  series={2},
  volume={203},
  number={1},
  pages={283--347},
  year={2026},
  doi={10.4007/annals.2026.203.1.4},
  url={https://annals.math.princeton.edu/2026/203-1/p04},
  note={\doiurl{10.4007/annals.2026.203.1.4}. Theorem A is cited from the \href{https://www.repository.cam.ac.uk/handle/1810/396470}{author accepted manuscript}}
}

@article{MCNewtonThorneII,
  author={Newton, James and Thorne, Jack A.},
  title={Symmetric power functoriality for holomorphic modular forms, {II}},
  journal={Publications Math{\'e}matiques de l'IH{\'E}S},
  volume={134},
  pages={117--152},
  year={2021},
  doi={10.1007/s10240-021-00126-4},
  url={https://pmihes.centre-mersenne.org/articles/10.1007/s10240-021-00126-4/},
  note={\doiurl{10.1007/s10240-021-00126-4}}
}

@book{MCSilvermanAEC,
  author={Silverman, Joseph H.},
  title={The Arithmetic of Elliptic Curves},
  edition={Second},
  series={Graduate Texts in Mathematics},
  volume={106},
  publisher={Springer},
  address={New York},
  year={2009},
  doi={10.1007/978-0-387-09494-6},
  url={https://link.springer.com/book/10.1007/978-0-387-09494-6},
  note={\doiurl{10.1007/978-0-387-09494-6}}
}

@article{MCUlmerConductors,
  author={Ulmer, Douglas},
  title={Conductors of {$\ell$}-adic representations},
  journal={Proceedings of the American Mathematical Society},
  volume={144},
  number={6},
  pages={2291--2299},
  year={2016},
  doi={10.1090/proc/12880},
  url={https://dlulmer.github.io/research/papers/2016a.pdf},
  note={\doiurl{10.1090/proc/12880}}
}

@article{Mathew,
  author = {Akhil Mathew},
  title = {{The {Galois} group of a stable homotopy theory}},
  journal = {Advances in Mathematics},
  volume = {291},
  year = {2016},
  pages = {403--541},

  doi = {10.1016/j.aim.2015.12.017},
  url = {https://www.sas.rochester.edu/mth/sites/doug-ravenel/otherpapers/Mathew-Galois.pdf},
  note={\doiurl{10.1016/j.aim.2015.12.017}}
}

@misc{Meyer,
 author={Meyer, Ralf},title={On a representation of the idele class group related to primes and zeros of {$L$}-functions},
 year={2005},eprint={math/0311468v3},archivePrefix={arXiv},
 url={https://arxiv.org/abs/math/0311468v3},
 note={\arx{math/0311468v3}, 16 March}}

@misc{Poonen,
  author = {Bjorn Poonen},
  title = {{Tate's thesis}},
  year = {2015},
  note = {MIT 18.786 Number Theory II lecture notes, Spring 2015. \url{https://math.mit.edu/~poonen/786/notes.pdf}},
  url = {https://math.mit.edu/~poonen/786/notes.pdf}
}

@misc{Stacks,
  author = {{The Stacks Project Authors}},
  title = {{The Stacks Project}},
  note = {Tags \href{https://stacks.math.columbia.edu/tag/03QR}{03QR}, \href{https://stacks.math.columbia.edu/tag/01EB}{01EB}, \href{https://stacks.math.columbia.edu/tag/08BX}{08BX}, \href{https://stacks.math.columbia.edu/tag/0G72}{0G72}, \href{https://stacks.math.columbia.edu/tag/0FKU}{0FKU}, \href{https://stacks.math.columbia.edu/tag/09V2}{09V2}, \href{https://stacks.math.columbia.edu/tag/09V6}{09V6}},
  url = {https://stacks.math.columbia.edu/tag/03QR}
}

@misc{finPT2026,
  author={Pascadi, Alexandru and Thorner, Jesse},
  title={Large sieves for {$\mathrm{GL}_n$} and applications},
  year={2026},
  eprint={2508.14888v3},
  archivePrefix={arXiv},
  note={Accepted for publication in Proceedings of the London Mathematical Society. \href{https://arxiv.org/abs/2508.14888v3}{arXiv:2508.14888v3}, 6 December 2026},
  url={https://arxiv.org/abs/2508.14888v3}
}

@misc{SuthCM,
 author={Sutherland, Andrew V.},
 title={18.783 {E}lliptic {C}urves, {L}ecture 22},
 year={2013},
 note={{MIT}, Spring 2013, 2 May, \S22.1, \href{https://math.mit.edu/classes/18.783/2013/LectureNotes22.pdf}{The Hilbert class polynomial}},
 url={https://math.mit.edu/classes/18.783/2013/LectureNotes22.pdf}
}

@article{Gilbert,
  author={Gilbert, John E.},
  title={On the ideal structure of some algebras of analytic functions},
  journal={Pacific Journal of Mathematics},
  volume={35}, number={3}, pages={625--634}, year={1970},
  doi={10.2140/pjm.1970.35.625},
  note={\doiurl{10.2140/pjm.1970.35.625}}
}
\end{document}